\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=6.58in,height=8.95in,headheight=14pt,headsep=19pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array}
\usepackage{xcolor,microtype,fancyhdr,needspace}
\definecolor{ink}{HTML}{163F56}
\definecolor{cite}{HTML}{115852}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=cite,urlcolor=cite,bookmarksnumbered=true,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Spatial Discretization Error Bounds for Real-Time Thermal Correlations in Kogut--Susskind Lattice Gauge Theory},
 pdfauthor={Yu Tong},
 pdfsubject={The SU(2) Kogut--Susskind Hamiltonian in two spatial dimensions}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\Hol}{\operatorname{Hol}}
\newcommand{\grad}{\operatorname{grad}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\allowdisplaybreaks[2]
\renewcommand{\sectionmark}[1]{\markboth{Section~\thesection}{}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005C}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007C}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketrightBig}{005C}
  \pdfglyphtounicode{braceleftBig}{007B}
  \pdfglyphtounicode{bracerightBig}{007C}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{bracketleftbigg}{005B}
  \pdfglyphtounicode{bracketrightbigg}{005C}
  \pdfglyphtounicode{braceleftbigg}{007B}
  \pdfglyphtounicode{bracerightbigg}{007C}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{bracketleftBigg}{005B}
  \pdfglyphtounicode{bracketrightBigg}{005C}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{bracerightBigg}{007C}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{circlemultiplytext}{2297}
  \pdfglyphtounicode{circlemultiplydisplay}{2297}
  \pdfglyphtounicode{intersectiontext}{2229}
  \pdfglyphtounicode{intersectiondisplay}{2229}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{radicalBig}{221A}
  \pdfglyphtounicode{vextendsingle}{23D0}
  \pdfglyphtounicode{vextenddouble}{2016}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{hatwide}{02C6}
  \pdfglyphtounicode{tildewide}{02DC}
  \pdfglyphtounicode{mapsto}{007C}
  \pdfglyphtounicode{tfm:msbm10/C}{2102}
  \pdfglyphtounicode{tfm:msbm10/E}{1D53C}
  \pdfglyphtounicode{tfm:msbm10/N}{2115}
  \pdfglyphtounicode{tfm:msbm10/P}{2119}
  \pdfglyphtounicode{tfm:msbm10/R}{211D}
  \pdfglyphtounicode{tfm:msbm10/Z}{2124}
\fi

\begin{document}
\thispagestyle{empty}

\begin{center}
  {\LARGE\bfseries Spatial Discretization Error Bounds for\\[2pt]
    Real-Time Thermal Correlations in\\[2pt]
    Kogut--Susskind Lattice Gauge Theory\par}
  \vspace{.5em}
  {\large Pure \(\SU(2)\) theory in two spatial dimensions\par}
  \vspace{.65em}
  \renewcommand{\thefootnote}{\fnsymbol{footnote}}
  {\large Yu Tong\footnote{All work was done by GPT-6.3.}\par}
  {\small\url{https://github.com/YuTong94/LatticeDiscretizationLGT}\par}
\end{center}
\begin{abstract}
We prove convergence of thermal correlations of \(m\) rectangular Wilson loops on a periodic square of side \(L\). The operator order is fixed, and the real times may coincide or occur in any order. We halve the lattice spacing at fixed volume, coupling, inverse temperature, contours and positive spatial flow times. Uniformly on each bounded time box, the complex correlation at spacing \(a\) differs from that at every finer dyadic spacing and from its continuous limit by at most
\(C\exp[-c\{\log^{\circ(1+\lfloor m/2\rfloor)}(L/a)\}^{\kappa}]\),
where \(\kappa=10^{-11}\) and the superscript counts successive logarithms. At equal times one logarithm suffices for every \(m\). The proof compares Euclidean products on a common grid and controls the change of a loop between nearby slices. These estimates allow us to continue both ends of the ordered product to real time together.
\end{abstract}
\begingroup
\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\vfill
\noindent\small
\hyperref[thm:main]{Theorem~\ref*{thm:main} (equal times)}\hfill
\hyperref[thm:real-time]{Theorem~\ref*{thm:real-time} (arbitrary real times)}\hfill
\hyperref[where-to-check-the-argument]{Verification in Lean}
\normalsize
\clearpage

\section{The model and the refinement theorems}\label{the-result-and-the-two-comparisons}

The Yang--Mills existence and mass gap problem has two parts. For each compact simple gauge group, Jaffe and Witten~\cite{JW} ask for a construction of a nontrivial quantum Yang--Mills theory in four spacetime dimensions and a proof that its energy spectrum has a positive gap above the vacuum. OpenAI recently addressed the existence question with a construction formalized in Lean~\cite{YM}, starting from Wilson's four-dimensional lattice gauge theory~\cite{Wilson}.

This progress motivates us to study the accuracy of quantum simulations of interacting gauge theories. Suppose a quantum computer gives us the exact value of a correlation function on a spatial lattice. Does the correlation function converge as we refine the lattice? If so, how fast?

The local Hamiltonian of Kogut and Susskind~\cite{KS} is well suited to quantum simulation~\cite{Davoudi}. Space is discrete and time is continuous. Link variables describe parallel transport, and Gauss's law selects the physical states. The electric energy acts on individual links. The magnetic energy depends on the ordered product of link variables around each elementary square, or plaquette.

We prove a quantitative bound on the spatial discretization error for Wilson loop correlations in pure \(\SU(2)\) theory in two spatial dimensions at arbitrary fixed physical coupling. The squared Yang--Mills coupling \(G=g_3^2>0\) has units of inverse length. The subscript counts the three spacetime dimensions. As the spacing \(a\) decreases, the dimensionless bare coupling \(g_a^2=Ga\) tends to zero. At the scale \(L\) of the box, the dimensionless coupling \(GL\) stays fixed and can be arbitrarily large.

In one spatial dimension, Brothier and Stottmeister~\cite{BS} constructed scaling limits of Kogut--Susskind Gibbs states by varying the coupling and temperature with the lattice spacing. In this case there are no spatial plaquettes, so the pure gauge Hamiltonian contains only the electric term.

The step from one to two spatial dimensions introduces the magnetic interaction. Each plaquette term couples four links and mixes states of different electric flux. Its coefficient grows as the inverse square of the spacing, while the electric coefficient stays fixed.

Several Euclidean results concern the joint refinement of space and time. For \(\mathrm{U}(1)\), Gross~\cite{Gross} proved convergence to the free electromagnetic field in three dimensions for the Villain action. In four dimensions Driver~\cite{Driver} obtained a renormalized free-field limit for current observables under suitable conditions on the coupling.

The closest result at arbitrary fixed coupling gives no quantitative bound on the discretization error. The manuscripts~\cite[Part~IV, Theorem~29.28 and Remark~29.29]{AL} report convergence of the joint distributions of smoothed Wilson loops along certain refinement sequences. This convergence result does not apply directly to the Kogut--Susskind Hamiltonian. It concerns the Wilson measure on a three-dimensional Euclidean \(\SU(2)\) lattice, where space and time are refined together and Wilson flow~\cite{Luscher} smooths the field in all three directions. In the Kogut--Susskind formulation time is continuous from the outset, and each loop is smoothed in space on its own time slice.

Our observables are rectangular Wilson loops on a periodic square. We can smooth each loop for a different positive flow time and measure it at a different real time. For example, a three-loop correlation may have the operator order \(A_1(t)A_2(0)A_3(t)\). Moving the last factor next to the first would change the question. We keep the prescribed order throughout the proof.

We first treat equal times, when the product acts by multiplication on a single spatial configuration. To our knowledge, even convergence of these equal-time correlations under spatial refinement was previously open. We then prove convergence of the full complex correlation, uniformly as the real times vary in a bounded interval. In both cases one estimate bounds the error relative to every finer dyadic lattice and to the limit. The rates are asymptotic and give no practical estimate of the resources needed for a prescribed accuracy.

\subsection{Defining the thermal state at fixed physical parameters}\label{sec:hamiltonian}

To isolate spatial discretization error, we keep the physical volume, temperature and coupling fixed throughout the refinement. We work on a square torus of side \(L>0\) with inverse temperature \(\beta>0\), coupling \(G=g_3^2>0\) and initial spacing \(a_0>0\) satisfying \(N_0=L/a_0\in\mathbb N\). At level \(n\ge0\) put
\[
   a=a_n=a_0\,2^{-n},\qquad N_a=L/a=N_0\,2^n,
   \qquad \Lambda_a=(\mathbb Z/N_a\mathbb Z)^2.
\]

The lattice records both the position and orientation of each link. A vertex \(x\) represents the physical point \(ax\) modulo \(L\). We use the positive links \((x,i)\) from \(x\) to \(x+\hat\imath\), \(i=1,2\), and one positively oriented elementary square, or plaquette, based at each vertex. Denote these sets by \(\mathcal L_a\) and \(\mathcal P_a\). A link retains its direction and base point even when the period is one or two. Passing along it backwards uses the inverse matrix.

A link matrix describes parallel transport between the color frames at its endpoints. A configuration \(U\in\mathcal U_a=\SU(2)^{\mathcal L_a}\) assigns a matrix \(U_e\) to every positive link. Products along a path are ordered from its initial vertex to its final vertex. Write \(U_p\) for the product around \(p\).

Before imposing Gauss's law, we quantize each link independently. We use product probability Haar measure \(dU\), the full kinematic space
\[
   \mathcal H_a=L^2(\mathcal U_a,dU)
       \simeq\bigotimes_{e\in\mathcal L_a} L^2(\SU(2)),
\]
and multiplication operators \(M_f\psi=f\psi\).

The electric energy measures how rapidly a wave function varies under rotations of a single link. For the Pauli matrices \(\sigma_\alpha\), let \(T_\alpha=-i\sigma_\alpha/2\).
With \(U^{e,\alpha}(t)\) obtained from \(U\) by replacing \(U_e\) by \(e^{tT_\alpha}U_e\), set
\[
   D_{e,\alpha} f(U)=\left.\frac{d}{dt} f(U^{e,\alpha}(t))\right|_{t=0},
   \qquad C_e=-\sum_{\alpha=1}^3D_{e,\alpha}^2 .
\]
The Casimir \(C_e\) acts by \(3/4\) on the fundamental matrix coefficients of link \(e\). We impose no spin cutoff.

The magnetic energy measures how far the parallel transport around each plaquette departs from the identity. The trace \(\tr_2\) is the ordinary two-dimensional matrix trace. In formulas involving group elements only, we also write \(\Tr\) for this trace. Define
\[
   q(u)=1-\tfrac12\tr_2 u,\qquad W_a(U)=\sum_{p\in\mathcal P_a} q(U_p).
\]

The Kogut--Susskind Hamiltonian~\cite{KS} combines these two energies with coefficients set by the lattice spacing and the coupling. Its dimensionless bare coupling is \(g_a^2=Ga\), and it acts by
\begin{equation}\tag{H}\label{eq:hamiltonian}
\begin{aligned}
 H_a&=\frac{g_a^2}{2a}\sum_{e\in\mathcal L_a} C_e+
       \frac{2}{g_a^2a}\sum_{p\in\mathcal P_a}M_{2-\tr_2 U_p}\\
    &=\frac G2\sum_{e\in\mathcal L_a} C_e + \frac4{Ga^2}M_{W_a}.
\end{aligned}
\end{equation}
The electric coefficient stays fixed, while the magnetic coefficient grows as \(a^{-2}\). Thus the same departure of a plaquette product from the identity costs more magnetic energy on a finer grid.

Gauss's law in the absence of charges requires physical wave functions to be invariant under independent changes of color frame at every vertex. A vertex gauge transformation \(g=(g_x)_{x\in\Lambda_a}\) sends \(U_{xy}\) to \(g_xU_{xy}g_y^{-1}\). Write \(\mathcal H_a^{\rm phys}\) for the closed subspace of \(\psi\) such that \(\psi(g\cdot U)=\psi(U)\) in \(L^2\) for every \(g\). Both terms of \eqref{eq:hamiltonian} commute with this action. We use the self-adjoint realization on that subspace. At fixed \(a\) the Gibbs operator is trace class and its trace is positive. We prove these facts in \secref{exact-spacetime-representation} before seeking estimates uniform in \(a\).

The thermal average therefore counts only physical states. For bounded measurable gauge-invariant \(f\), the physical expectation is
\[
   \langle M_f\rangle_{\beta,a}
    =\frac{\Tr_{\mathcal H_a^{\rm phys}}(e^{-\beta H_a}M_f)}
            {\Tr_{\mathcal H_a^{\rm phys}}(e^{-\beta H_a})}.
\]
Comparing these scalars requires no identification of physical Hilbert spaces at different cutoffs.

\subsection{Measuring the same smoothed loops on every lattice}\label{spatial-flow-observable}

Spatial Wilson flow lets us hold the resolution of the measurement fixed as the grid becomes finer. It smooths short-distance fluctuations within one spatial slice by decreasing the plaquette energy. The flow time sets the smoothing scale, so its normalization must be consistent across lattices.

We normalize the gradient using the same generators as in the electric energy. Equip the Lie algebra with the inner product
\(\langle X,Y\rangle_{\rm Cas}=-2\tr_2(XY)\).
The three \(T_\alpha\) are orthonormal. Extend the metric by translation to the group and take the product metric on \(\mathcal U_a\). It is bi-invariant on each factor. With respect to this metric the spatial Wilson flow is the solution \(V(s)=\Phi_s^a(U)\) of
\begin{equation}\tag{W}\label{eq:flow}
\begin{aligned}
 V(0)&=U,\qquad
 \dot V_e(s)=-\frac4{a^2}\grad_e W_a(V(s)),\\
 \grad_e W_a(V)&=\sum_{\alpha=1}^3
        (D_{e,\alpha}W_a)(V)\,T_\alpha V_e .
\end{aligned}
\end{equation}
The smooth vector field on the compact product of groups gives a unique global flow, continuous in its initial data. Pairing the velocity with the gradient gives the energy dissipation identity
\[
 \frac{d}{ds}W_a(V(s))=-\frac4{a^2}
   \sum_{e\in\mathcal L_a}\|\grad_e W_a(V(s))\|_{\rm Cas}^2 .
\]

Smoothing commutes with changes of color frame. Gauge transformations are isometries preserving \(W_a\), so uniqueness gives \(\Phi_s^a(g\cdot U)=g\cdot\Phi_s^a(U)\).

\paragraph{Flow time in lattice units.}\label{sec:normalization}
The quaternion description makes the conversion from physical flow time to lattice units explicit. Identify a unit quaternion \(q_0+q_1\mathbf i+q_2\mathbf j+q_3\mathbf k\) with
\[
 \begin{pmatrix}
 q_0+iq_1 & q_2+iq_3\\
 -q_2+iq_3 & q_0-iq_1
 \end{pmatrix}.
\]
Its half trace is \(q_0\). The imaginary axes correspond, in order, to \(i\sigma_3,i\sigma_2,i\sigma_1\). Thus the three rotations of half angle about those axes give the Pauli rotations with their order reversed and the parameter negated. Each sign occurs twice in \(C_e\). Each \(T_\alpha\) has length \(1/2\) in the unit round metric, so the Casimir metric is four times the round metric. The gradient in \eqref{eq:flow} is one quarter of the round gradient. In round coordinates the equation is consequently negative gradient flow at lattice time \(s/a^2\).

Halving the spacing therefore quadruples the flow time in lattice units for the same physical measurement. This is the scaling of diffusion, for which the smoothing distance grows as the square root of time. The comparison in \secref{a-deterministic-comparison-for-the-original-spatial-wilson-flow} treats the full nonlinear flow.

\paragraph{Fixed contours and equal-time insertions.}\label{sec:insertion}
Refinement subdivides each side of a loop without moving the physical contour. Fix a finite list of closed rectangular contours \(\gamma_i\) on the initial grid and flow times \(s_i>0\). At level \(n\), multiply the integer base coordinates and the two side lengths in initial grid units by \(2^n\). One can start at the lower left and traverse the bottom and right sides, followed by the top and left in reverse. Cyclic reordering and reversal preserve the trace. The contours may overlap, and entries of the list may repeat.

The Wilson loop records the normalized color trace of transport around the contour after smoothing. For the ordered product \(\Hol_\gamma\) along a contour set
\[
 \mathcal W_{\gamma,s}^a(U)=\tfrac12\tr_2\Hol_\gamma(\Phi_s^a(U)),
 \qquad F_a(U)=\prod_{i=1}^m\mathcal W_{\gamma_i,s_i}^a(U).
\]
Under a gauge transformation the changes of frame at successive vertices cancel, leaving only conjugation at the base point. Each loop is real, gauge invariant and bounded in absolute value by one.

The thermal correlation averages the product of the loops evaluated on a single configuration. The flowed link operator on \(\mathcal H_a\otimes\mathbb C^2\) multiplies a vector-valued wave function by \([\Phi_s^a(U)]_e\). Taking the indicated products and traces gives scalar multipliers on \(\mathcal H_a^{\rm phys}\). Our observable is
\begin{equation}\tag{C}\label{eq:correlation}
 C_a=\langle M_{F_a}\rangle_{\beta,a}
   =\frac{\Tr_{\mathcal H_a^{\rm phys}}\!
       \left(e^{-\beta H_a}\prod_{i=1}^m M_{\mathcal W^a_{\gamma_i,s_i}}\right)}
      {\Tr_{\mathcal H_a^{\rm phys}}(e^{-\beta H_a})}.
\end{equation}
The \(s_i\) are spatial smoothing times. Different choices probe the same field at different resolutions, so the correlation remains equal-time even when they differ.

\Needspace{15\baselineskip}
\subsection{Main result}\label{spatial-convergence}

We now state our main result.

\begin{theorem}[Spatial refinement]\label{thm:main}
{\upshape
\emph{Consider the \(2+1\)-dimensional pure \(SU(2)\) Kogut--Susskind theory and the equal-time thermal correlation \(C_a\) defined above. Fix \(G,L,\beta,a_0\), the finite collection of rectangular contours \(\gamma_i\) aligned with the initial grid, and the flow times \(s_i>0\). There exist constants \(C,c,\kappa>0\) and an integer \(n_0\), independent of the refinement levels, such that for all \(n'\ge n\ge n_0\), with \(a=a_n\) and \(h=a_{n'}\),}
\[
 \boxed{\displaystyle
 \lvert C_a-C_h\rvert
 \le C\exp\!\left[-c\{\log(L/a)\}^{\kappa}\right].}
 \tag{P}\label{eq:P}
\]
}
The correlations converge to a real number \(C_\infty\), with
\begin{equation}\tag{P$'$}\label{eq:Plimit}
 |C_{a_n}-C_\infty|\le C\exp\!\left[-c\{\log(L/a_n)\}^{\kappa}\right]
 \qquad(n\ge n_0).
\end{equation}
One may take \(\kappa=10^{-11}\).
\end{theorem}

The important point in \eqref{eq:P} is that the same bound holds for all \(n'\ge n\). Once we fix the coarser lattice, we may halve the spacing once or arbitrarily many times without changing the estimate. Since \(\log(L/a_n)=\log N_0+n\log 2\) tends to infinity, the correlations form a Cauchy sequence. Letting \(n'\to\infty\) at fixed \(n\) gives \eqref{eq:Plimit} with the same constants. The proof gives no numerical threshold for a prescribed error.

\paragraph{Measurements at different real times.}\label{sec:real-statement}
Write \(f_{j,a}=\mathcal W_{\gamma_j,s_j}^a\) and \(A_{j,a}=M_{f_{j,a}}\) on the physical space. Each \(A_{j,a}\) is a self-adjoint contraction. The flow time \(s_j>0\) specifies the observable. Its real time \(t_j\in\mathbb R\) specifies the Heisenberg evolution under \eqref{eq:hamiltonian}. With \(Z_a=\Tr(e^{-\beta H_a})\), define
\begin{equation}\tag{CT}\label{eq:CT}
\begin{aligned}
 A_{j,a}(t_j)&=e^{i t_jH_a}A_{j,a}e^{-i t_jH_a},\\
 \mathcal C_a(\mathbf t)&=Z_a^{-1}\Tr\!\left(e^{-\beta H_a}
               A_{1,a}(t_1)\cdots A_{m,a}(t_m)\right).
\end{aligned}
\end{equation}
Both traces are over \(\mathcal H_a^{\rm phys}\). The indices prescribe the product order. There is no sorting by time or averaging over a time interval.

\begin{theorem}[Real-time spatial refinement]\label{thm:real-time}
Fix the physical data of Theorem~\ref{thm:main} and an ordered list of \(m\) loops, including their positive spatial flow times. At every level and every \(\mathbf t\in\mathbb R^m\), the two diagonal sums in \eqref{eq:CT} converge in independently chosen orthonormal bases, with basis-independent values and \(Z_a>0\).

There is a continuous function \(\mathcal C_\infty:\mathbb R^m\to\mathbb C\) with \(|\mathcal C_\infty|\le1\). For each \(H\ge0\) there exist \(C,c>0\) and \(n_0\) such that for every \(n'\ge n\ge n_0\), with \(a=a_n\), \(h=a_{n'}\), \(q=\lfloor m/2\rfloor\) and \(\kappa=10^{-11}\),
\begin{equation}\tag{RT}\label{eq:RT}
 \boxed{\displaystyle
 \sup_{\mathbf t\in[-H,H]^m}
 \max\big\{|\mathcal C_a(\mathbf t)-\mathcal C_h(\mathbf t)|,\,
             |\mathcal C_a(\mathbf t)-\mathcal C_\infty(\mathbf t)|\big\}
 \le C\exp\!\left[-c\{\log^{\circ(1+q)}(L/a)\}^{\kappa}\right].}
\end{equation}
Here \(\log^{\circ k}\) means \(k\) successive natural logarithms. The constants and threshold are independent of both levels, all four bases and the time tuple. The times can coincide and need satisfy no ordering condition.
\end{theorem}

The estimate gives uniform convergence on every bounded time box to the same function. Two or three insertions give \(\log\log(L/a)\), and four or five give three logarithms. A common translation of all real times conjugates the product by a unitary commuting with the Gibbs operator. Thus \(\mathcal C_a\) is stationary, and so is its limit. On the whole diagonal,
\[
 \mathcal C_a(t,\ldots,t)=C_a,\qquad
 \mathcal C_\infty(t,\ldots,t)=C_\infty .
\]
Consequently \eqref{eq:P} and \eqref{eq:Plimit} give the stronger single-logarithm bounds there, even for arbitrarily large common times. A single insertion is stationary and the empty product has correlation one.

The equal-time estimate alone gives no control on how rapidly the loops change in time. In \secref{sec:euclidean-times} we use the full spacetime law to compare products on different slices and derive a uniform bound on short Euclidean increments. In \secref{sec:real-products} this bound controls the error in reaching the boundary of a strip of analyticity. Approximating two ends of the product in one step accounts for the integer \(q\) in \eqref{eq:RT}.

These are limits of scalar correlations along the specified dyadic sequence. We leave open the construction of a continuum Hamiltonian or Gibbs operator, independence of the regulator or refinement sequence, and the case of zero spatial flow time.

\subsection{The physical trace and its Euclidean representation}\label{exact-spacetime-representation}

At fixed lattice spacing \(r\), the thermal trace over physical states is well defined and admits an exact Euclidean representation. For \eqref{eq:correlation} we average over gauge fields on a sequence of time slices and evaluate all the loops on a single slice. We can choose the number of slices freely without changing this correlation. We will retain several slices in \secref{sec:euclidean-times}.

The first issue is convergence of the trace. Even a single link admits infinitely many electric excitations. Write \(H_r=E+V\), with \(E\) electric and \(V\) the magnetic multiplication operator. We use the growth of the electric energy to prove summability of the Gibbs weights and to construct the heat kernel of the interacting Hamiltonian. The constants in this subsection may depend on the number of links.

The second issue is how to impose Gauss's law in the Euclidean representation. The heat kernel describes evolution on the full space of link wave functions, whereas only gauge-invariant states enter the physical trace. We will see that averaging over the relative color frames of successive slices projects onto precisely these states.

\begin{proposition}[Fixed lattice]\label{prop:fixed}
The closure of \eqref{eq:hamiltonian} on polynomials in the real quaternion coordinates is nonnegative and self-adjoint. The gauge-invariant subspace reduces this operator. For \(t>0\) its full heat operator has a continuous, symmetric, strictly positive kernel \(K_r(t;U,U')\) with respect to probability Haar measure. Its full Gibbs weights are summable.
\end{proposition}

\begin{proof}
We organize the states by polynomial degree so that we can compare their number with their electric energy. Put \(D=4|\mathcal L_r|\). Let \(P_d\) project orthogonally onto the space \(\mathcal F_d\) of polynomials of total degree at most \(d\) on the product of spheres. The union is uniformly dense in the continuous functions, since the coordinates separate points and the algebra is closed under conjugation. Counting monomials gives \(\dim\mathcal F_d\le(1+d)^D\).

\paragraph{Electric energy at high degree.}\label{sec:electric-spectrum}
The minimum electric energy of the states added at each degree grows at least linearly in that degree. The link derivatives preserve degree and are skew-symmetric by Haar invariance. The electric energy can therefore be diagonalized on each difference \(\mathcal F_d\ominus\mathcal F_{d-1}\). For a real linear coordinate \(X_v(u)=v\cdot u\) of one quaternion, the tangent frame gives
\[
 C_e X_v=\tfrac34 X_v,\qquad
 \sum_\alpha D_{e,\alpha} X_v\,D_{e,\alpha} X_w
    =\tfrac14(v\cdot w-X_vX_w).
\]
In a monomial \(m\) with \(n_e\) factors on link \(e\), the first identity contributes \(3n_e/4\) to the leading coefficient of \(C_e\). Each pair of those factors contributes \(1/2\) by the second identity and the product rule. Thus, for \(d=\sum_e n_e>0\),
\[
 E m=\frac G8\sum_e n_e(n_e+2)m\pmod{\mathcal F_{d-1}} .
\]
To read off the energy, pair an eigenvector in the degree \(d\) difference with a degree \(d\) monomial for which the pairing is nonzero. By symmetry of the electric operator and orthogonality to the lower-degree terms, the eigenvalue equals the displayed leading coefficient. It lies between \(Gd/8\) and \(Gd(d+2)/8\). Constants have eigenvalue zero. In particular,
\[
 \operatorname{Re}\langle u,Eu\rangle\ge(Gd/8)\|u\|_2^2
 \qquad(u\text{ polynomial},\ u\perp\mathcal F_d).
\]

\paragraph{Self-adjointness and the physical subspace.}\label{sec:resolvent}
We construct the resolvent to identify the self-adjoint Hamiltonian determined by the polynomial domain. Let \(A=1+E+V\) on this domain. The multiplier \(V\) is bounded, nonnegative and raises degree by at most four because a plaquette contains four link factors. Thus \(\|Au\|_2\ge\|u\|_2\). To see that the range is dense, let \(x\) be orthogonal to it and test against \(A P_d x\). Only \(V\) can cross the degree cutoff, so
\[
 \|P_d x\|_2^2\le\|V\|\|x\|_2\|(1-P_d)x\|_2 .
\]
Letting \(d\to\infty\) gives \(x=0\).

The inverse on this dense range determines the closure of the Hamiltonian. It extends to a symmetric contraction \(R\) with \(\|Rx\|_2^2\le\operatorname{Re}\langle Rx,x\rangle\). Its range contains the polynomials, so it is injective. The closure of the polynomial graph is
\[
 \{(u,v):R(u+v)=u\}.
\]
Indeed the relation is closed and holds on polynomials. Conversely, \(Ap_j\to u+v\) implies \(p_j\to u\) and \(H_r p_j\to v\). The resulting operator \(R^{-1}-1\) is nonnegative and symmetric. Testing any adjoint pair \((u,v)\) against \((Ry,y-Ry)\) for all \(y\) gives \(R(u+v)=u\), proving self-adjointness.

The electric lower bound makes the resolvent compact by suppressing its high-degree part. Put \(Q_d=1-P_d\). Testing \((1+E)Rx=x-VRx\) above degree \(d\), first for \(x\) in the range of \(A\) and then by continuity, yields
\[
 (1+Gd/8)\|Q_dRx\|_2\le \|Q_d(x-VRx)\|_2 .
\]
Hence \(P_dR\to R\) in operator norm.

Gauge symmetry allows us to restrict this construction to physical states. Vertex gauge transformations preserve the polynomial domain and commute with both terms of \(H_r\), so they commute with \(R\). The compact symmetric operator \(R\) preserves the physical space and its orthogonal complement. Its restriction gives the physical Hamiltonian by the same inverse construction. In each space we have a complete orthonormal basis of energy eigenvectors.

\paragraph{Summability of the Gibbs weights.}\label{sec:spectral-sum}
The resolvent estimate controls the high-degree tail of each eigenstate in terms of its energy. For a normalized eigenpair \((\lambda,\psi)\) put \(u_d=\|Q_d\psi\|_2\). Apply the preceding estimate with \(x=(1+\lambda)\psi\). Since \(Q_d V P_{d-4}=0\),
\[
 (1+Gd/8)u_d\le(1+\lambda+\|V\|)u_{d-4},\qquad d\ge4 .
\]
For each integer \(k\ge0\), iteration gives \(u_d\le C_k(1+\lambda)^k(1+d)^{-k}\), using \(u_d\le1\) at small \(d\).

The dimension of each polynomial space now limits how many orthogonal states can have substantial weight there. Take the full eigenbasis \(\psi_j\) with energies \(\lambda_j\). The case \(k=1\) gives each state a cutoff \(d_j\) such that \(1+d_j\le C(1+\lambda_j)\) and \(4\|P_{d_j}\psi_j\|_2^2\ge1\). By Parseval, \(\sum_j\|P_d\psi_j\|_2^2=\dim\mathcal F_d\). Summing the nonnegative terms over all cutoffs gives
\[
 \sum_j(1+\lambda_j)^{-D-2}
 \le 4 C^{D+2}\sum_{d\ge0}\frac{\dim\mathcal F_d}{(1+d)^{D+2}}<\infty .
\]
Thus the full Gibbs weights are summable even after multiplication by any fixed power of \(1+\lambda_j\). The sum over the physical sector is finite as well, since we can complete its energy basis with one from the orthogonal complement. The constant wave function is a nonzero physical state, so at least one strictly positive Gibbs weight enters the physical trace.

\paragraph{A continuous heat kernel.}\label{sec:heat-series}
To evaluate the thermal trace on the diagonal of a kernel, we need pointwise control of the eigenfunctions. On \(\mathcal F_d\), point evaluation has squared norm at most \(\dim\mathcal F_d\). Indeed, independent link translations preserve this space and its \(L^2\) norm, so the sum of squares of an orthonormal basis is constant and equals its integral. Each link derivative preserves degree and has \(L^2\) operator norm at most \(1+d\) by the electric upper bound. In the expansion of \(\psi\) by successive differences \(P_{d+1}\psi-P_d\psi\), each difference has \(L^2\) norm at most \(u_d\). Taking \(k\) large therefore gives uniform convergence of the polynomial approximations, also after one or two derivatives along any one link generator. This supplies continuous representatives satisfying the Hamiltonian equation pointwise, with \(\|\psi\|_\infty\le C(1+\lambda)^{D+2}\).

The heat kernel is the integral kernel for evolution in imaginary time under the interacting Hamiltonian. We call it the \emph{transfer kernel} because it gives the weight coupling two successive time slices. Exponential suppression of high energies dominates the polynomial growth above. Hence, for \(t>0\) the series
\[
 K_r(t;U,U')=\sum_j e^{-t\lambda_j}\psi_j(U)\overline{\psi_j(U')}
\]
converges absolutely and uniformly in the two configurations. Its entries are analytic in positive time by the same majorant on each closed right half-plane \(\operatorname{Re}t\ge\epsilon>0\). The heat operator commutes with vertex gauge transformations, so its continuous kernel is invariant under simultaneous transformations of both arguments.

\paragraph{Nonnegative weights for Euclidean evolution.}\label{sec:heat-max}
To use the heat kernel as a probability weight, we must show that it is pointwise nonnegative. We first approximate continuous initial data uniformly by finite sums of eigenfunctions. For polynomial data the coefficients against \(\psi_j\) decay as \(O_k((1+\lambda_j)^{-k})\) for every \(k\), by applying \(A^k\) to the polynomial. Hence its eigenfunction expansion converges uniformly. The uniform density of polynomials gives the desired approximation.

The minimum principle gives positivity preservation and contraction for these finite sums, which solve the heat equation pointwise. Since \(V\ge0\), any nonpositive lower bound on the real part persists. Applying this statement after a constant phase rotation gives contraction in the supremum norm. Both bounds extend by uniform density to all continuous data. The contraction and continuity in time on finite combinations give strong continuity at zero. Testing the continuous kernel against continuous functions now gives reality and nonnegativity everywhere, using full support of Haar measure. Hermitian symmetry becomes symmetry.

\paragraph{Strict positivity.}\label{sec:strict-heat}
Connectedness of the configuration space extends strict positivity from the diagonal to every pair of configurations. At each point some eigenfunction is nonzero, since the constant function has a uniformly convergent eigenfunction expansion. The diagonal is therefore positive. If \(K_r(t;U,U')=0\), composition and diagonal positivity at \(U'\) force \(K_r(s;U,U')=0\) for \(0<s<t\). Indeed a positive value would give a positive integrand on a neighborhood of \(U'\). Analyticity then gives a zero at \(2t\) as well. Consequently positivity at time \(t\) is transitive, since two positive entries through a common intermediate point give a positive entry at \(2t\). It defines an equivalence relation with open classes. The product of spheres is connected, so there is just one class.
\end{proof}

\paragraph{From the color trace to a physical observable.}\label{sec:color-trace}
The two traces in the correlation serve different purposes. The color trace turns parallel transport into a scalar function of the links. The Hilbert space trace averages this function over physical states with their thermal weights.

The passage from quaternion coordinates to matrices preserves the link measure. The quaternion representation in \secref{spatial-flow-observable} is a continuous multiplicative bijection from a compact space to a Hausdorff space. Its inverse is continuous. It carries Haar probability to Haar probability, since translation invariance and mass one are preserved in both directions.

We take the color trace at each fixed configuration before averaging over the field. For a path \(\gamma\), let \(\widehat U_\gamma(s)\) act on two-component \(L^2\) functions by multiplication by the flowed holonomy. The matrix preserves the pointwise norm. Joining paths composes these bounded operators in path order, and reversal gives the inverse. With \(\iota_j f=f e_j\) and \(\pi_j\) the \(j\)-th coordinate projection in the standard basis of \(\mathbb C^2\), a closed path gives
\[
 \frac12\sum_{j=1}^2\pi_j\widehat U_\gamma(s)\iota_j f
 =\mathcal W_{\gamma,s}^{r} f .
\]
Each term takes one diagonal entry at the same \(U\). Gauge invariance of their sum gives the physical multiplier. Taking this normalized trace for each loop and composing the resulting multipliers gives the insertion in \eqref{eq:correlation}.

\paragraph{Imposing Gauss's law between time slices.}\label{sec:temporal-projection}
For the Hilbert space trace we divide the Euclidean time circle into slabs and average over the relative color frames of neighboring slices. Let \(T\) be any positive integer and \(t=\beta/T\). Take spatial configurations \(U_\ell\) on the slices and one temporal link \(v_{\ell,x}\) per vertex in each slab, with cyclic indices. Each temporal link relates the frames at the same spatial vertex on successive slices. The cyclic identification closes the evolution into a trace. The \emph{Euclidean Gibbs measure} is the joint probability distribution of the spatial and temporal links. With Haar probability on each link, it is given by
\begin{equation}\label{eq:slab-law}
 d\mathbb P_{r,T}
 =\frac1{Z_r}\prod_{\ell=0}^{T-1}
  K_r(t;U_\ell,v_\ell\cdot U_{\ell+1})\,dU_\ell\,dv_\ell,
 \qquad Z_r=\Tr_{\mathcal H_r^{\rm phys}}e^{-\beta H_r}.
\end{equation}

Integration over the temporal links projects the heat operator onto gauge-invariant states. Each \(v_\ell\) occurs just once, so integration replaces its factor by
\[
 J_t(U,V)=\int K_r(t;U,g\cdot V)\,\dd g.
\]
The Haar average fixes every invariant function and has invariant range. The gauge action is unitary and Haar measure is invariant under inversion, so this projection is orthogonal. Since the heat operator commutes with gauge transformations, the projected kernel is symmetric and invariant in each argument separately. On a physical energy eigenfunction \(\phi_j\) of energy \(E_j\) it acts by \(e^{-tE_j}\). Integrating the remaining spatial variables except \(U_0\) gives the diagonal of the \(T\)-fold composition of \(J_t\).

\paragraph{Evaluating the trace on the diagonal.}\label{sec:half-heat}
Splitting the evolution into two equal halves expresses the diagonal as a squared norm. This step requires care because equality almost everywhere on the product space alone would leave the diagonal undetermined. For almost every \(U\), the rows of \(J_t^T\) and \(J_{\beta/2}^2\) at \(U\) have identical coefficients in the countable physical basis, since both compositions multiply each eigenfunction by the same Gibbs weight. Invariance makes them equal in \(L^2\). Continuity and full support give equality at \emph{every} endpoint, in particular at \(U\). By symmetry and Parseval, for almost every \(U\),
\[
 J_t^T(U,U)
 =\int |J_{\beta/2}(U,V)|^2\,\dd V
 =\sum_j e^{-\beta E_j}|\phi_j(U)|^2 .
\]
Thus the unnormalized time-zero measure is a sum of positive measures, independent of \(T\). Its total mass is finite and positive by continuity and strict positivity of the kernels. Integrating the sum gives \(Z_r=\sum_j e^{-\beta E_j}\), which verifies the normalization of the Euclidean Gibbs measure.

Absolute convergence makes the thermal average independent of the basis used to take the trace. For a bounded insertion \(M\) and any physical orthonormal basis \((e_i)\), Parseval gives
\[
 \sum_i |\langle e_i,\phi_j\rangle\langle M^*\phi_j,e_i\rangle|
 \le \sum_i\bigl(|\langle e_i,\phi_j\rangle|^2+
                  |\langle M^*\phi_j,e_i\rangle|^2\bigr)
 \le 1+\|M^*\|^2.
\]
Multiplying by \(e^{-\beta E_j}\) and summing in \(j\) justifies interchanging the sums in the trace of \(e^{-\beta H_r}M\). This proves the trace assertions in Theorem~\ref{thm:real-time} since the product in \eqref{eq:CT} is contractive. With \(M=M_{F_r}\) the resulting sum integrates the loop product against the time-zero density above. Dividing by the partition function gives \(C_r=\E_{r,T} F_r(U_0)\), independently of the bases in \eqref{eq:correlation}.

\subsection{Comparing the Gibbs measures and the Wilson loops}\label{why-a-common-intermediate-scale-helps}

The two Gibbs measures are defined on different sets of links, so we compare the distributions they induce on a common coarser grid. A coarse link summarizes parallel transport along nearby fine paths with the same endpoints. This averaging discards information that may affect the subsequent Wilson flow. We therefore also have to compare the values of the loops before and after coarse graining.

The exact trace formula lets us choose the slab width in proportion to the spatial spacing. For \(r=a,h\), take \(T=\beta/(c_0r)\). Choose \(c_0>0\) small with \(\beta/(c_0a_0)\) integral. Write \(\E_r\) for the resulting expectation and \(K_r(U,U')=K_r(c_0r;U,U')\) for the slab kernel. Each slab uses the exact interacting heat kernel, so \eqref{eq:slab-law} introduces no time discretization error.

We use the loop product on the common lattice to compare the two distributions. Choose an aligned intermediate spacing \(b\) with \(h\le a\ll b\ll L\). Write \(B_{r,b}\) for the map to this lattice obtained by composing the gauge-covariant blocking maps in \secref{compatible-blocking-and-gauge-conventions}, and \(\mu_{r,b}\) for the law of the resulting links. Let \(F_b(B_{r,b})\) denote the flowed insertion on their spatial slice at Euclidean time zero. Inserting the two coarse expectations between \(C_a\) and \(C_h\) gives
\begin{equation}\tag{A}\label{eq:A}
\begin{aligned}
 |C_a-C_h| \le {}&2d_{\TV}(\mu_{a,b},\mu_{h,b})\\
   &+\E_a|F_a-F_b(B_{a,b})|+\E_h|F_h-F_b(B_{h,b})| .
\end{aligned}
\end{equation}
Here \(d_{\TV}(\mu,\nu)=\sup_D|\mu(D)-\nu(D)|\) over measurable events. The factor two comes from \(|F_b|\le1\). Each expectation pairs a fine configuration with its own image under the map that defines the corresponding law in the first term.

\paragraph{The change of law.}\label{sec:change-law}
The first term measures how much the fine fluctuations affect the distribution of the retained links. Sections~2--6 compare the effective actions on configurations whose plaquette products are close to the identity. They use finite Taylor coefficients, control the remainders per cell and bound the probability of the first failure of regularity by reflection positivity for the original measure. At the rounded scale \(b/L\asymp(a/L)^{1/64}\) chosen in \eqref{eq:L0}, the total variation error is \(O((a/L)^{1/32})\).

\paragraph{The change of observable.}\label{sec:change-observable}
The last two terms measure how much of the discarded field the loops can still detect after smoothing. Although diffusion damps short wavelengths, the nonlinear flow can mix them into longer wavelengths before they decay. In Sections~7--9 we condition on the links of a coarser mesh \(S\) and reconstruct the fine field one scale at a time. We estimate spatial heat averages of the linear and quadratic terms in this reconstruction. An estimate over a short initial interval followed by stability of the nonlinear flow bounds the error outside an exceptional set. The choice of \(S\) in \secref{the-quantitative-cauchy-bound} balances the stability factor against the probability of this set.

\paragraph{Rescaling Euclidean time and spatial flow time.}\label{sec:length-units}
After the short-time calculation we take \(L\) as the unit of length. Euclidean time scales as a length and spatial flow time as a length squared. Write a prime for the model with side~\(1\), spacing \(r/L\), coupling \(GL\) and inverse temperature \(\beta/L\). The vertices and the link variables are unchanged. On test functions \eqref{eq:hamiltonian} gives \(H'_{r/L}=L H_r\). Thus
\[
 K'_{r/L}(t;U,V)=K_r(Lt;U,V),\qquad
 (\Phi')^{r/L}_{s/L^2}(U)=\Phi_s^r(U)
 \quad(t>0,\ s\ge0).
\]
Indeed the kernel on the right has the primed generator, including the right derivative at zero on test functions. The eigenfunction expansion fixes a continuous kernel uniquely. The second identity follows by the chain rule in \eqref{eq:flow} and uniqueness. At any fixed time count the two slab laws coincide. Keeping the integer contours and replacing \(s_i\) by \(s_i/L^2\) gives the same insertion and hence the same \(C_r\). The aspect ratio, \(Gr\) and \(\log(L/r)\) are unchanged.

We use the following conventions throughout the comparison. Constants may depend on the fixed physical data and the finite list of observables. We identify other dependencies when parameters are chosen. In the slab and Gaussian calculations \(c\) denotes the fixed aspect ratio \(c_0\). Distances are periodic unless lifted to the universal cover for a local expansion.

\section{A local expansion of the exact slab kernel}\label{an-exponentially-local-approximation-for-the-exact-slabs}

A uniform short-time estimate must take account of the number of links. A per-link absolute error gives little information about a product of small densities. Instead we control the logarithm of the ratio to a positive approximation. We need derivatives of the retained coefficients only.

\subsection{The two estimates}\label{statement}

In this section \(h=Ga\) is the dimensionless coupling and \(s\) is Euclidean time in units of the mesh \(a\). Thus the full kernel \(K_{h,s}=K_a(as;\cdot,\cdot)\) has generator
\[
  \frac h2\Delta-\frac1h V,\qquad
  \Delta=\sum_{e,\alpha}D_{e,\alpha}^2,\qquad V=4W_a .
\]
Let \(M=2N_a^2\) be the number of spatial links. For close endpoints \(A,B\) let \(Q(v)\), \(0\le v\le1\), be the short solution of \eqref{eq:short-ode} below. Define its action by
\[
 E_s(A,B)=\frac{2}{s}\int_0^1\sum_e |Q'_e(v)|^2\dd v
                  +s\int_0^1 V(Q(v))\dd v .
\]
Here \(|\cdot|\) is the Euclidean norm in the quaternion coordinates. The factor two in the kinetic term comes from the Casimir metric.

\begin{proposition}[Short slabs]\label{prop:slabs}
Put \(J=4\). There exist \(r,c_0,h_0,C,\gamma>0\), independent of the spatial period, such that for \(0<s\le c_0\), \(0<h\le h_0\) and \(\max_e q(A_e^{-1}B_e)\le r\), the following estimate holds. With the real transport coefficients of \eqref{eq:K4}, set
\begin{equation}\label{eq:parametrix}
 P^{[J]}_{h,s}(A,B)=
 (16\pi^2)^M (2\pi hs)^{-3M/2}
 \exp\left(-\frac{E_s(A,B)}h+\sum_{j=0}^J h^j u_{j,s}(A,B)\right).
\end{equation}
Then
\begin{equation}\tag{K1}\label{eq:K1}
 \left|\log\frac{K_{h,s}(A,B)}{P^{[J]}_{h,s}(A,B)}\right|
 \le CM\left((hs)^{J+1}+e^{-\gamma/(hs)}\right).
\end{equation}

Fix an aspect \(s=c\) in this range. Substitute the two endpoints of each slab of \eqref{eq:slab-law}, including the temporal gauge transform. On a fixed small plaquette neighborhood the six quantities \(E_c,-u_{0,c},\ldots,-u_{4,c}\) are sums of gauge-invariant site contributions \(f_\ell(z,U)\), \(0\le\ell\le5\). These have the following locality property. Suppose the two lifted spacetime fields \(U,\widetilde U\) agree after translation on the outgoing links in the boxes of radius \(R\) about \(z,\tilde z\), in the maximum norm, with \(2R\) less than every period of both lattices. Then for some \(\eta>0\),
\begin{equation}\tag{K2r}\label{eq:K2}
 |f_\ell(z,U)-f_\ell(\tilde z,\widetilde U)|\le C_c e^{-\eta R}.
\end{equation}
For the Taylor expansion, restrict a bounded field of link logarithms on the cover to the centered representatives of a periodic cube. At the origin the resulting \(f_\ell\) have derivatives through order fourteen bounded on a fixed ball in the maximum norm, uniformly in the side of the cube. The bounds may depend on \(c\).
\end{proposition}

With \(s=c\) fixed, \eqref{eq:K1} costs \(O(a^5)\) per cell. Summing over \(M=O(a^{-2})\) links and \(\beta/(as)\) slabs costs \(O(a^2)\) in the logarithm of the entire unnormalized weight. This is the estimate we use on the regular region.

\subsection{The short classical path}\label{construction-and-proof}

\paragraph{A boundary problem in quaternions.}\label{sec:short-path}
Rescale time to \(v=t/s\in[0,1]\). Use unit quaternions \(Q_e\) and write \((\cdot,\cdot)\) for the Euclidean inner product. In these coordinates the squared Casimir speed is four times the squared Euclidean speed. Define the two-link products
\[
    A_x(Q)=Q_{x,1}Q_{x+\hat1,2},\qquad
    B_x(Q)=Q_{x,2}Q_{x+\hat2,1}.
\]
Then \(V/4=\sum_x (1-(A_x,B_x))\) on the group. Write \(Z_e(Q)\) for the negative ambient derivative of this last sum at link \(e\), using the polynomial on the right. It is a sum of two three-link products counting both occurrences even on a one-site torus.

For \(P=Q'\), with primes denoting \(v\)-derivatives, solve link by link
\begin{equation}\label{eq:short-ode}
 Q''=-(P,P)Q-s^2\{(Q,Q)Z-(Z,Q)Q\},
 \qquad Q(0)=A,\quad Q(1)=B .
\end{equation}
The coefficients of the second term and their first derivatives are bounded by \(C\) on any fixed bounded ball, in the maximum over links. Indeed each component contains a bounded number of products of bounded degree.

Given a trial velocity \(P\), substitute \(Q=A+\int_0^v P\) in the right hand side \(R(P)\). The update is
\[
   P_{\rm new}(v)=B-A+\int_0^v R(P)(u)\dd u
         -\int_0^1 (1-u) R(P)(u)\dd u .
\]
This enforces the two endpoints. On \(\|P\|_\infty\le\epsilon\) the Lipschitz constant is at most \(C(\epsilon+s^2)\), and the correction to the chord is bounded by \(C(\epsilon^2+s^2)\). Choose \(\epsilon\) small, then the endpoint radius and \(c_0\) small. The update preserves the ball and has Lipschitz constant at most one half. Thus there is a unique short solution in this ball. The scalar defect \(f=|Q_e|^2-1\) satisfies \(f''=-2|P_e|^2f\) with zero boundary values. Integrating twice as above gives \(\|f\|_\infty\le4\epsilon^2\|f\|_\infty\), so \(Q\) is group-valued.

The same contraction holds on a slightly larger set of real ambient endpoints. The derivative of the update with respect to \(P\) has norm at most \(1/2\), so the linearized fixed point equation has inverse norm at most two. Differentiating successively gives maximum norm bounds at each required finite order, independent of the number of links. Each new right hand side involves only derivatives of the polynomial update, bounded integration operators and previously bounded derivatives.

Write \(Y_e=\log(B_e A_e^{-1})\) in orthonormal Lie algebra coordinates. At \(s=0\) the solution is \(Q^0_e(v)=\exp(vY_e)A_e\). Comparing the fixed points at \(s\) and at zero gives, uniformly in \(v\),
\begin{equation}\tag{K3r}\label{eq:K3}
 \|Q'-(Q^0)'\|_\infty\le Cs^2,\qquad
 \|Q(v)-Q^0(v)\|_\infty\le Cs^2v .
\end{equation}
Indeed the two updates differ by \(O(s^2)\) on the common ball. Shrink the input window so that the whole path has speed below the allowed chord radius. Restrict the solution to \([0,v]\) and rescale it to \([0,1]\). It is the short solution for the data \(p_v=(A,Q(v),vs)\), by uniqueness. Its final velocity is \(vQ'(v)\). In particular \((p_v)_w=p_{vw}\) for \(p=(A,B,s)\).

\subsection{The phase and transport equations}\label{sec:slab-transport}

Varying the terminal point and the duration of the path gives
\[
  d_BE_s[\xi]=\frac4s\sum_e(Q'_e(1),\xi_e),\qquad
  \partial_s E_s=V(B)-\frac2{s^2}\sum_e(Q'_e(1),Q'_e(1)).
\]
Indeed the interior variations cancel by \eqref{eq:short-ode}. For the second identity, differentiate the rescaled action at fixed endpoints and use conservation of \(2\sum_e(Q'_e,Q'_e)-s^2V(Q)\), obtained by pairing the equation with \(Q'\). Thus
\begin{equation}\label{eq:slab-HJ}
  \partial_s E_s+\tfrac12|\nabla_B E_s|^2=V(B),\qquad
  T=\partial_s+\nabla_B E_s\cdot\nabla_B .
\end{equation}
The gradient and Laplacian below use the Casimir metric.

\paragraph{Regular quantities at zero duration.}\label{sec:slab-regular}
Let \(S(s)=sE_s\) for fixed endpoints and set \(\sigma_A(B)=\frac12\sum_e|Y_e|_{\rm Cas}^2\). The free solution gives \(S(0)=\sigma_A(B)\). In the derivative of \(S\) the variation of the path vanishes by stationarity, leaving \(2s\int_0^1 V(Q(v))\dd v\). Denoting the path of duration \(us\) by \(Q_{us}\), we obtain
\[
 E_s=\sigma_A/s+s\,b_s,\qquad
 b_s=2\int_0^1u\int_0^1 V(Q_{us}(v))\dd v\dd u.
\]
Thus \(b_s\) is a smooth sum of plaquette contributions even at zero duration. The scaled terminal momentum \(s\nabla_B E_s\) is smooth there as well, by the first variation formula.

The short solutions are the characteristics of \(T\), by the terminal gradient formula and the restriction property. Integrate in increasing order of \(j\) along a characteristic, with zero incoming values, to define
\begin{equation}\tag{K4}\label{eq:K4}
\begin{aligned}
 T u_{0,s}&=-\tfrac12(\Delta_B E_s-3M/s),\\
 T u_{j,s}&=\tfrac12\left(\Delta_B u_{j-1,s}
       +\sum_{i+k=j-1}\nabla_B u_{i,s}\cdot\nabla_B u_{k,s}\right),
       \quad 1\le j\le J .
\end{aligned}
\end{equation}
To construct the first coefficient let \(F(p)=-s\Delta_BE_s/2\), defined at zero by the divergence of the scaled momentum with the same factor \(-1/2\). At \(p_0=(A,A,0)\) the momentum coordinates are the logarithm coordinates to first order in \(B\). Each link therefore contributes \(3\) to the divergence and \(F(p_0)=-3M/2\). Set
\[
 u_{0,s}=\int_0^1\frac{F(p_v)-F(p_0)}{v}\dd v
   =\int_0^1\!\int_0^1
       \left.\frac{d}{dw}F(p_w)\right|_{w=v\theta}\dd\theta\dd v .
\]
For \(j\ge1\), write \(u_{j,s}=s^j w_j(p)\), \(w_0=u_{0,s}\). Let \(H_j\) be the right hand side of the second line of \eqref{eq:K4} with each \(u_i\) replaced by \(w_i\). Then
\[
     w_j(p)=\int_0^1 v^{j-1} H_j(p_v)\dd v .
\]
Indeed \(sT\) is differentiation along \(p_v\) at \(v=1\). Substituting \((p_v)_w=p_{vw}\) and differentiating the integrals gives \eqref{eq:K4}, including the dimension term in the first equation. These formulas use only smooth integrands on compact intervals, and all \(u_j\) vanish at the initial diagonal.

\subsection{Locality on the real chart}\label{sec:slab-locality}

The Laplacians in \eqref{eq:K4} act on sums over all links. To avoid a volume factor at every order, we estimate a derivative of each such sum with its differentiated link fixed. We give the argument since it also explains why agreement of fields in a box suffices for the later Taylor expansions.

Assign a scalar contribution to a vertex or to one of its two outgoing links. Call it local if its derivatives up to the required finite order are uniformly bounded on a short-path domain, in the maximum norm, and its values on data matching through radius \(R\) differ by \(Ce^{-\eta R}\) at corresponding roots. We compare the data on their periodic lifts at the same duration. For distinct spatial periods take \(2R\) smaller than both. Within one period we can also compare at larger radii. All constants may change at each of the finitely many operations below.

\paragraph{The path and its derivatives.}\label{sec:path-local}
One velocity update uses a spatial neighborhood of radius at most two. Starting the iterations with the same rule, agreement through radius \(R\) implies agreement of the \(k\)th iterates through radius \(R-2k\). Stop at \(k=\lfloor R/4\rfloor\). Contraction bounds the difference of the true velocities on the inner half by \(C2^{-k}\). Integration gives the same comparison for positions, hence for the shortened data \(p_v\) and the velocities that differentiate them, uniformly in \(v\).

All differentiations can be made on successively smaller domains. To see the necessary uniform margin, bound the initial norm, duration and velocity strictly inside the contraction window. Restriction multiplies the velocity by a number in \([0,1]\). The uniform bounds for the first derivatives of the solution then allow a fixed ball of ambient variations between two such domains. We only need finitely many nested domains.

For approximately matching data with error at most \(\delta\) in the box, the comparison for a local function becomes \(C(e^{-\eta R}+\delta)\). Indeed correct the values in one box and use the first derivative bound. The correction is well defined by the period condition, or by translation on the same torus. For large \(\delta\) use the bound on the values. If the variations also match, compare difference quotients with step \(b\). Taylor's formula bounds the difference of the first variations by
\[
      C\left(b+\frac{e^{-\eta R}+\delta}{b}\right).
\]
For exponentially small \(\delta\), take \(b\) of the order of the square root of the numerator. A uniform bound covers the bounded radii for which this step is too large. This proves locality of derivatives in matched directions with a possibly smaller positive rate. In particular the left generators at corresponding links are admissible directions. Their dependence on the endpoint is linear.

\paragraph{Summing with a link fixed.}\label{sec:slab-sum}
Let \(f_x\) be local contributions. Vary just link \(e\) at distance \(d\) from \(x\). If \(d>0\), the changed and unchanged data agree on the box of radius \(d/2\) about \(x\). The difference quotient estimate gives \(|D_e f_x|\le Ce^{-\eta' d}\) for a positive \(\eta'\), with the bound at \(d=0\) supplied by regularity. Here \(D_e\) denotes any of the three left derivatives. The same estimate, with a possible loss of rate, holds for any needed number of further derivatives in arbitrary unit directions. Indeed the preceding estimate holds throughout a larger domain. Apply the difference quotient argument there to the small derivative, using a uniform bound two orders higher for the Taylor error, and iterate.

The exponential is summable uniformly on the torus. Thus \(D_e\sum_x f_x\) and its required derivatives are uniformly bounded. This differentiated sum is local at \(e\). For two matching boxes about \(e\), pair the summands whose roots are within \(R/2\), using the matched derivative estimate at each such root. Their number is at most \(C(1+R)^2\). Bound the remaining sums separately by the exponential tails. This proves the comparison with a smaller positive rate and permits a second derivative at the same link.

The scaled momentum and the integrand for \(b_s\) are local by the path estimate. For the first transport integral use the nonsingular formula with the derivative along the shortened path. Approximate matching of these paths and their velocities gives locality uniformly under the integral. For the next source, the preceding summation argument controls the gradient and the second derivative at the source link. Each product in that source has the same marked link in both factors. Integration against \(v^{j-1}\) preserves the bounds. Induction through \(j=4\) now gives, for \(f=b_s,w_0,\ldots,w_4\),
\begin{equation}\tag{K5r}\label{eq:K5}
    \max_{e,\alpha}\bigl(|D_{e,\alpha}f|+|D_{e,\alpha}^2 f|
             +\operatorname{osc}_e f\bigr)\le C .
\end{equation}
Here the oscillation changes only the terminal variable at \(e\) within the smaller chart. For this last estimate use the ambient first derivative in that variable and the straight segment joining the two values. This is why the construction included nearby nonunit data.

\paragraph{From a slab to spacetime.}\label{sec:site-assignment}
At a vertex assign the kinetic terms of its outgoing links and the magnetic term of its positive square. Assign the contributions to each \(-u_{j,c}\) by the outgoing links in its transport source. These assignments sum exactly to the indicated coefficients. A simultaneous change of vertex frames at both ends of a slab carries the short solution to the short solution of the transformed problem. At each link the left derivative directions rotate by the same orthogonal matrix in both entries of a contraction. This preserves each source and hence the individual assignments. After substitution of the gauged next slice a spacetime gauge change acts in just this way. Forming that endpoint uses three links and reduces the matching radius by at most one. This proves \eqref{eq:K2}.

On the periodic cube, reading a link logarithm has operator norm at most one, including across a seam. The link exponential on a small ball and the three-link endpoint product have bounded derivatives through order fourteen. Composition with the local densities gives the derivative bound. Passing to the cover in \secref{sec:flat-weight} uses the last derivative to control the first thirteen.

\subsection{An estimate of the error in the logarithm}\label{sec:slab-error}

Write \(\mathcal L=h\Delta/2-V/h\) and \(S_v=e^{v\mathcal L}\). We start with the differential error in the interior, then account for the boundary of the coordinate chart.

\paragraph{The residual.}\label{sec:transport-residual}
Write \(P_s=P^{[J]}_{h,s}(A,\cdot)\). Apply the product rule for the exponential to \(\log P_s\). The terms in \(h^{-1}\) cancel by \eqref{eq:slab-HJ}. The time derivative of the Gaussian prefactor contributes \(-3M/(2s)\). Together with \eqref{eq:K4} this leaves
\begin{equation}\tag{K6}\label{eq:K6}
 \frac{(\partial_s-\mathcal L)P_s}{P_s}
 =-\frac{h^{J+1}}2\Delta u_{J,s}
   -\frac12\!\!\sum_{\substack{0\le i,k\le J\\i+k\ge J}}\!
       h^{i+k+1}\nabla u_{i,s}\cdot\nabla u_{k,s}.
\end{equation}
On a fixed smaller chart, \eqref{eq:K5} bounds both \(|\nabla_e u_{j,s}|\) and \(|\Delta_e u_{j,s}|\) by \(C_Js^j\). In the gradient product the two derivatives have the \emph{same} link index. There is just one sum over the volume. The absolute value of \eqref{eq:K6} is therefore at most \(CMh(hs)^J\) for \(hs\le1\).

\paragraph{Exchanging one link with a free copy.}\label{sec:slab-exchange}
Let \(p^{\rm prod}_v\) denote the product kernel with \(V=0\), at the same \(h\). For two configurations \(X,Y\), write \(X^{e\gets Y}\) for \(X\) with its \(e\)th link replaced by \(Y_e\). Let \(X'=X^{e\gets Y}\) and \(Y'=Y^{e\gets X}\). Then
\begin{equation}\label{eq:slab-swap}
 K_{h,v}(B,X)p^{\rm prod}_v(B,Y)
     \le e^{16v/h}K_{h,v}(B,X')p^{\rm prod}_v(B,Y') .
\end{equation}
To prove this, split the interacting kernel into a finite product of alternating free steps and magnetic multipliers joined to its transpose, as in \secref{geometry-and-reflection-positivity}. Subdivide the second, free copy at the same times. Exchange the link at every subdivision time, in both the integrated and the terminal variables. The two initial variables are both \(B\). Haar measure and the product of the two free densities are unchanged, by single-link factorization. At most two plaquettes are affected at each magnetic factor. Since \(0\le4q\le8\), the change in \(V\) is at most \(16\). The step durations sum to \(v\), so the price is at most \(e^{16v/h}\). Uniform convergence of the split kernels at this fixed lattice gives \eqref{eq:slab-swap}. The splitting argument uses only the fixed-lattice results of Section~1.

Let \(\rho>0\) and \(2hv\le\rho\). Under the free copy from \(B\) the mean of \(q(B_e^{-1}Y_e)\) is at most \(hv\) by the single-link Casimir calculation. Thus
\(w(Y)=1-q(B_e^{-1}Y_e)/\rho\)
has mean at least \(1/2\). Suppose \(f,g\) are continuous and nonnegative, \(D_*\ge0\), and \(g(X)\le D_* f(X^{e\gets Y})\) whenever \(q(B_e^{-1}Y_e)\le\rho\). Integrate the product density on the left of \eqref{eq:slab-swap} against \(g(X)w(Y)\). The portion where \(w\le0\) is nonpositive. On the rest, bound \(w\) by one and apply the two comparisons. Dropping the restriction and exchanging the two link variables gives
\begin{equation}\label{eq:slab-repair}
       S_v g(B)\le 2 D_* e^{16v/h} S_v f(B).
\end{equation}
In particular, the cost of moving one link back into the chart is independent of all other links.

\paragraph{The cutoff.}\label{sec:slab-cutoff}
Let \(q_e(X)=q(A_e^{-1}X_e)\). Fix a small \(b>0\) such that \(q_e(X)\le 2b\) for all links stays inside the real chart. Take a smooth function \(\chi_0\) with values in \([0,1]\), equal to one on \([0,b]\) and zero on \([2b,\infty)\). Put
\[
   \chi(X)=\prod_e\chi_0(q_e(X)),\qquad F_v(X)=\chi(X)P_v(X),
\]
extending by zero. Write \(L_v=\log P_v\) in the chart. Besides the interior term in \((\partial_v-\mathcal L)F_v\), the term obtained by differentiating the cutoff at link \(e\) has absolute value
\[
   g_e(X)=\frac h2P_v(X)\left|\Delta_e\chi+
                 2\nabla_e\chi\cdot\nabla_e L_v\right| .
\]
We use this formula inside the chart and zero elsewhere. The derivatives leave the cutoff factors on every other link intact.

Choose \(\rho\) small compared with \(b\), then \(r\) so that \(q_e(B)\le\rho\). A replacement with \(q(B_e^{-1}Y_e)\le\rho\) gives \(q_e(Y)\le4\rho<b\), by the triangle inequality for Euclidean chords. Where \(g_e\) contributes, \(b\le q_e(X)\le2b\). Consequently with \(X'=X^{e\gets Y}\), for some \(\gamma>0\) independent of \(e\) and \(M\),
\[
      \sigma_A(X)-\sigma_A(X')\ge4\gamma .
\]
Indeed the squared logarithm norm of the original link is bounded below away from zero when \(q_e(X)\ge b\), and that of the replacement can be made arbitrarily small by the choice of \(\rho\).

Separate the logarithm into its field-independent normalization, \(-\sigma_A/(hv)\), and a correction \(B_v\). The correction is \(-v b_v/h+\sum_{j=0}^J(hv)^jw_j\), with \(b_v\) the action correction at duration \(v\). The one-link bounds \eqref{eq:K5} and the terminal momentum estimate give, for \(hv\le1\),
\[
  hv\,|B_v(X)-B_v(X')|\le C(v^2+(J+1)hv),\qquad
  |\nabla_e L_v(X)|\le C/(hv).
\]
Choose \(c_0,h_0\) sufficiently small that the first bound is at most \(\gamma\) and \(2hs\le\rho\). Then \(P_v(X)\le e^{-3\gamma/(hv)}P_v(X')\). A factor \(1+(hv)^{-1}\) from the derivatives costs at most \(C e^{\gamma/(hv)}\). Since the new cutoff at \(e\) is one and all other factors agree, we obtain
\[
        g_e(X)\le Ch e^{-2\gamma/(hv)} F_v(X').
\]
This argument never divides by a cutoff. In particular it covers simultaneous vanishing of several factors.

\paragraph{Propagation of the error.}\label{sec:slab-propagate}
For fixed \(s\) and \(0<v\le s\) put \(I(v)=S_{s-v}F_v(B)\). Then \(I(s)=P_s(B)\) and \(I'(v)=S_{s-v}(\partial_v-\mathcal L)F_v(B)\) for \(0<v<s\). By \eqref{eq:K6} and \eqref{eq:slab-repair},
\[
 |I'(v)|\le CMh\left((hs)^J+
            \exp\!\left(\frac{16(s-v)}h-\frac{2\gamma}{hv}\right)\right)I(v)
 \le CMh\bigl((hs)^J+e^{-\gamma/(hs)}\bigr)I(v)
\]
when \(16s^2\le\gamma\).

To identify \(I(0+)\), keep \(M,h\) fixed. In exponential coordinates the Haar probability density at zero is \(1/(16\pi^2)\) on one link. Indeed the Euclidean Jacobian of \((r,Y)\mapsto r\exp Y\) at \((1,0)\) is \(1/8\), since the three generators have Euclidean length \(1/2\). Rotation invariance splits the volume of a sector into its Haar probability and the radial factor \(2\pi^2 r^3\dd r\), obtained by differentiating the four-ball volume \(\pi^2r^4/2\). The ratio gives the stated density. After rescaling the angular variables by \(\sqrt{hv}\), the factors in \eqref{eq:parametrix} therefore give standard normal mass one. The remaining exponent tends to zero on approaching the initial diagonal and is bounded on the cutoff for fixed \(M,h\). Gaussian domination gives \(F_v\dd X\to\delta_A\) weakly. The exact kernel at time \(s-v\) converges uniformly to the kernel at time \(s>0\). By symmetry \(I(0+)=K_{h,s}(A,B)\).

Integrate the differential inequality for \(\log I\), using strict positivity. The result is \(CM((hs)^{J+1}+hs\,e^{-\gamma/(hs)})\), which implies \eqref{eq:K1}. This proves Proposition~\ref{prop:slabs}.

\section{The constrained Gaussian field}\label{the-constrained-gaussian-field}

Repeated integration changes the quadratic energy even for a free field. We need a choice of minimizing representative at every scale for which an arbitrarily long product of linear interpolations has a single bound. The two facts behind this choice are that averaging commutes with the gradient and that the gauge must leave the prescribed averages fixed.

In this section the output spacing is one and the input spacing is \(t=1/N\), with \(N\) a dyadic integer, possibly one. Take \(U_{x,\mu}=\exp(tA_\mu(x))\) in all three directions, with the time aspect \(c\) absorbed into \(A_0\). We use the orthonormal coordinates of the Casimir metric. The three colors decouple at second order, so we write the equations for one real component. The total quadratic energy \(\mathcal E_t\) in output units is \(t^{-1}\) times the sum of the quadratic parts of the phases \(E_c\) on the slabs of \eqref{eq:slab-law}. In particular its Hessian \(K_t\) is defined by
\[
  2\mathcal E_t(A)=\langle A,K_t A\rangle_t,\qquad
  \langle A,B\rangle_t=t^3\sum_{x,\mu}\overline{A_\mu(x)}B_\mu(x).
\]
We use complex fields in Fourier calculations. Bounds are uniform in \(N\) and the periods. They may depend on the fixed \(0<c\le1/16\), chosen sufficiently small as in \secref{an-exponentially-local-approximation-for-the-exact-slabs}.

\subsection{Blocking and gauge conventions}\label{compatible-blocking-and-gauge-conventions}

\paragraph{One dyadic step.}\label{sec:binary-block}
Let \(T_z(\eta)\) transport from the fine vertex \(2z\) to \(2z+\eta\) along the coordinate directions in a fixed order, with the signs of the offsets. The offsets are in \(\{-1,0,1\}^3\) with product weights \(w_\eta\) from \((1,2,1)/4\). Regard \(\SU(2)\) as the unit quaternions. Write \(p(X)=X/(X\bar X)^{1/2}\) for \(X\ne0\).

Use \(J_z(\eta)=T_z(\eta)\) for the actual block map. Its value on the edge from \(z\) in direction \(\mu\) is
\begin{equation}
 p\left(\sum_\eta w_\eta J_z(\eta)
 U_{2z+\eta,\mu}U_{2z+\eta+\hat\mu,\mu}
 J_{z+\hat\mu}(\eta)^{-1}\right).
 \tag{B}\label{eq:B}
\end{equation}
At a zero of the sum use the straight two-edge path from \(2z\). Each summand has the same endpoints. Thus a fine gauge transformation induces the gauge transformation at the anchors \(2z\). A coordinate reflection permutes the offsets and, for an edge whose orientation is reversed, inverts the paths. The fallback has the same properties. The map has finite range, and translating it translates the choice of dyadic sublattice as well.

\paragraph{The differential.}\label{sec:binary-tangent}
The connectors in \eqref{eq:B} contribute an endpoint difference to its derivative. To separate this gradient, use the frame
\[
 W_z=p\left(\sum_\eta w_\eta T_z(\eta)\right),\qquad
 J_z(\eta)=W_z^{-1}T_z(\eta)
\]
near the identity. This changes the output by the vertex transformation \(W_z^{-1}\). The derivative of normalization at one fixes imaginary quaternions, so the weighted sum of connector derivatives in this frame vanishes at both ends. For input angles \(sA\), divide the output logarithm by \(2s\). The differential at zero and the corresponding vertex average are
\begin{align*}
 (L_{s,2s}A)_\mu(z)
   &=\tfrac12\sum_\eta w_\eta[A_\mu(2z+\eta)+A_\mu(2z+\eta+\hat\mu)],\\
 (M_{s,2s}\phi)(z)&=\sum_\eta w_\eta\phi(2z+\eta).
\end{align*}
Write \(d_s\) for the forward difference divided by \(s\) and its exterior extension. Telescoping along an edge gives \(L_{s,2s}d_s=d_{2s}M_{s,2s}\).

Let \(L_t=L_{t,1}\) and \(M_t=M_{t,1}\) be the compositions up to spacing one. Then \(L_t d_t=d_1M_t\). To write the rows explicitly, realize each offset as the difference of two independent uniform binary vectors. The successive digits in each vector form a uniform integer vector in \(\{0,\ldots,N-1\}^3\). Thus \(M_t\phi(z)\) is the average of \(\phi(Nz+a-b)\) over two such vectors \(a,b\). The \(\mu\)-row of \(L_t\) has one additional average over \(0,\ldots,N-1\) along \(\mu\).

\subsection{Uniform ellipticity}\label{uniform-ellipticity}

Take \(P_t\) to be the orthogonal projection onto \(\ker M_t\). Use mesh-volume adjoints, and include in \(H^j_t\) the differences of orders zero through \(j\). We first establish
\begin{equation}
 \|A\|_{H^1_t}^2\le C\bigl(
 \|d_t A\|_2^2+\|P_t d_t^* A\|_2^2+\|L_t A\|_2^2\bigr).
 \tag{G1}\label{eq:G1}
\end{equation}
Here \(d_t A\) is the curl and \(d_t^* A\) is the adjoint of the gradient applied to \(A\).

\paragraph{The Fourier fibers.}\label{sec:alias-rows}
Fix a coarse momentum \(\theta\in[-\pi,\pi]^3\). The fine momenta giving this coarse momentum are \(k=\theta+2\pi m\), with \(0\le m_i<N\), read modulo \(2\pi N\). We call these the aliases. The gradient symbols on this fiber are
\[
 q_i=N(e^{ik_i/N}-1),\qquad D_i=e^{i\theta_i}-1 .
\]
In Fourier series normalized by averages, the sum of squared coefficients is the mean square on each grid. Thus both sides have the same volume factor in Parseval's formula. The rows of \(M_t,L_t^{(\mu)}\) are
\[
 m_t(k)=\prod_i |u_i(k)|^2,\qquad
 l_{t,\mu}(k)=m_t(k)u_\mu(k),\qquad
 u_i(k)=N^{-1}\sum_{j=0}^{N-1}e^{ijk_i/N}.
\]
Orthogonality of the finite characters gives \(\sum_m m_t(k)=1\). Each row therefore contracts the Euclidean norm. On the principal alias \(m=0\), the chord bound on \([-\pi,\pi]\) gives \(|u_i|\ge1/2\). In particular the Gram matrices \(M_tM_t^*\) and \(L_tL_t^*\) are uniformly invertible.

To prove \eqref{eq:G1}, write \(d_t^* A=M_t^* f+g\), where \(g=P_t d_t^* A\). For \(\theta\ne0\), put \(\Delta=d_t^*d_t\) on scalars and let \(A_T\) be the orthogonal projection of \(A\) off the gradients. Then
\[
 L_t A=L_t A_T +D M_t\Delta^{-1}(M_t^*f+g).
\]
On this fiber \(|q|\ge c_1|\theta|\), \(|D|\asymp|\theta|\), and
\(\|A_T\|_2\le C\|d_tA\|_2/|\theta|\) by the curl identity. The principal alias gives \(M_t\Delta^{-1}M_t^*\ge c_2|\theta|^{-2}\), while \(\|\Delta^{-1}\|\le C|\theta|^{-2}\). Solving for the scalar \(f\) gives
\[
 |f|\le C\bigl(|\theta|\,|L_t A|+\|d_tA\|_2+\|g\|_2\bigr).
\]
At zero momentum the principal component of the divergence vanishes, so \(|f|\le\|g\|_2\) directly. Now \(\|\nabla_t A\|_2^2=\|d_t A\|_2^2+\|d_t^* A\|_2^2\) controls all the nonprincipal aliases in \(\ell^2\). The principal component is bounded by these and \(L_t A\). This proves \eqref{eq:G1}, including the harmonic modes.

\paragraph{The slab Hessian.}\label{sec:gaussian-symbol}
To identify the quadratic form, write \(F=d_t A\), \(a=F_{12}\) and \(e=(F_{01},F_{02})\). Denote the spatial curl in lattice units by \(\delta\), without division by \(t\). Pulling back the next slice by the time links gives the linear endpoint displacement \(t^2 e\) in angle units. The next spatial curl divided by \(t^2\) is \(b=a+\delta e\).

Rescale time in a slab to \(v\in[0,1]\). Write \(Jf(v)=\int_0^v f\) and \(\Pi f=Jf-\int_0^1 Jf\). Divide the linearized spatial link velocities and plaquette angles by \(t^2\), calling the results \(E,W\). Taking the first variation of the path equations of Section~2 gives
\[
 W=a+J\delta E,\qquad E=e+c^2\Pi\delta^*W .
\]
Indeed the quadratic magnetic potential is half the squared spatial curl, and the integration constant in the velocity enforces \(\int_0^1 E=e\). These equations determine the bounded solution by contraction. Indeed the spatial curl and its adjoint have component sup norms at most four and two, respectively, and \(\|\Pi\|\le2\). Thus the feedback on \(E\) has norm at most \(16c^2\). The kinetic and magnetic terms and their first derivatives vanish at the trivial field. Their quadratic terms therefore use just these first variations. In particular
\[
 2\mathcal E_t=t^3\sum_x\int_0^1
     \big(c^{-1}|E|^2+c|W|^2\big)(x,v)\dd v .
\]
Here the squared angle contributes \(t^4\), and the action carries \(t^{-1}\). Test stationarity with the displacement \(J(E-e)\), which vanishes at both ends. Since \(J\delta(E-e)=W-[(1-v)a+vb]\), the integral in the sum can be replaced, after summation, by
\[
   c^{-1}|e|^2+c\int_0^1 W(v)\big[(1-v)a+vb\big]\dd v .
\]

For a Fourier mode put
\[
  p_i=e^{ik_i/N},\qquad r=|p_1-1|^2+|p_2-1|^2,\qquad
  u=1-\operatorname{Re}p_0,\qquad x=c^2r .
\]
The spatial operator \(\delta\delta^*\) on the flux has symbol \(r\). In each real component of the mode the flux \(f\) with endpoints \(a,b\) thus satisfies
\[
 f=(1-v)a+vb+xJ\Pi f=a+dv+xJ^2 f,\qquad
 d=b-a-xL,\quad L=\int_0^1(1-v)f(v)\dd v .
\]
For \(S_j(x)=\sum_{n\ge0} x^n/(2n+j)!\), iteration gives
\[
 \int_0^1 f=aS_1+dS_2,\qquad L=aS_2+dS_3 .
\]
Indeed \(J^j1=v^j/j!\) and the remainder tends to zero since \(x\le8c^2<1\). Using \(S_1=1+xS_3\) and \(S_1^2=2S_2+xS_2^2\) (the hyperbolic identity, with the series values at zero), one obtains
\[
 S_1 L=a S_2+(b-a)S_3,\qquad
 S_1\int_0^1 v f(v)\dd v=b S_2+(a-b)S_3 .
\]
Each temporal vertex receives the left moment of its outgoing slab and the right moment of the preceding slab. Its two neighbors sum to \(2(1-u)a\). Adding the moments and using Parseval gives the Hessian form per unit volume, with \(F_{ij}=q_iA_j-q_jA_i\),
\begin{equation}\label{eq:gaussian-weight}
 \frac1c\sum_{i=1}^2 |F_{0i}|^2 + b_c(r,u)|F_{12}|^2,\qquad
 b_c(r,u)=2c\,\frac{S_2(c^2r)-uS_3(c^2r)}{S_1(c^2r)}.
\end{equation}
This also holds at zero spatial momentum. Termwise comparison gives \(S_2-2S_3\ge1/6\) and \(S_2\le S_1\) on \([0,\infty)\). Thus
\[
 \frac{c}{3S_1(8c^2)}\le b_c(r,u)\le 2c.
\]
In particular \(K_td_t=0\), and \(K_t+d_t d_t^*\) is comparable to \(|q|^2 I\) on every mode.

\paragraph{A fixed gauge for the minimum.}\label{sec:minimizing-gauge}
Consider the saddle operator
\begin{equation}
 \mathcal D_t=\begin{pmatrix}
 K_t+d_t P_t d_t^*&L_t^*\\ L_t&0
 \end{pmatrix}.
 \tag{G2}\label{eq:G2}
\end{equation}
Write \(H=K_t+d_t P_t d_t^*\). The principal alias gives a right inverse \(R\) to \(L_t\) with \(\|RB\|_{H^1_t}\le C\|B\|_2\), since \(|q|\) is bounded there. Given \(\mathcal D_t(A,\lambda)=(f,B)\), test the first row with \(A+\epsilon R\lambda\). The cross term from \(H\) costs at most half of \(\langle A,HA\rangle_t+\epsilon^2\langle R\lambda,HR\lambda\rangle_t\) by positivity. As the second term is \(O(\epsilon^2)\|\lambda\|_2^2\), a fixed small \(\epsilon>0\) gives
\[
 \langle A,HA\rangle_t+\epsilon\|\lambda\|_2^2
 \le C\big((\|A\|_{H^1_t}+\|\lambda\|_2)\|f\|_2+\|B\|_2\|\lambda\|_2\big).
\]
By \eqref{eq:G1}, \(\|A\|_{H^1_t}^2\le C(\langle A,HA\rangle_t+\|B\|_2^2)\). Absorption gives an inverse bound in \(H^1_t\times\ell^2\), and injectivity gives bijectivity on the finite fiber.

For the second derivative observe that
\[
 d_t(I-P_t)d_t^*=(d_tM_t^*)(M_tM_t^*)^{-1}(d_tM_t^*)^* .
\]
Since \(q_i u_i=D_i\), we have \(|q|^2m_t\le12\) and \(\sum_m |q|^2 m_t^2\le12\). Thus the correction is bounded on \(\ell^2\). Moving it and \(L_t^*\lambda\) to the right leaves the diagonal elliptic operator \(K_t+d_t d_t^*\). Its lower bound gives
\[
 \|A\|_{H^2_t}+\|\lambda\|_2\le C(\|f\|_2+\|B\|_2).
\]

For \(f=0\) write \(A=T_{t,1}B\). Set \(\phi=P_t d_t^*A\) and test the first equation with \(d_t\phi\). The constraint term disappears since \(M_t\phi=0\), and the remaining identity is \(\|d_t\phi\|_2^2=0\). Hence \(\|\phi\|_2^2=\langle d_t\phi,A\rangle_t=0\). For any \(V\in\ker L_t\) we therefore have
\[
 \mathcal E_t(A+V)=\mathcal E_t(A)+\mathcal E_t(V).
\]
All minimizers have the same curl, and \eqref{eq:G1} gives uniqueness with this gauge. In particular the lift reproduces constant fields.

\paragraph{Size of the effective quadratic form.}\label{sec:effective-curl}
The curl on a coarse face is the average of the fine curls with row \(m_t(k)u_i(k)u_j(k)\). This follows either by telescoping or from \(q_i u_i=D_i\). The average is a contraction since \(\sum_m m_t=1\). In the other direction, the competitor \(RB\) uses only the principal alias. The same face row there has modulus at least \(2^{-8}\). Thus
\[
 c_3\|d_1 B\|_2^2\le 2\mathcal E_t(T_{t,1}B)
 \le 2\mathcal E_t(RB)\le C_3\|d_1 B\|_2^2 .
\]
The bounds apply on each complex fiber and hence to the real periodic field by summation.

\paragraph{Localization and first differences.}\label{sec:gaussian-locality}
For bounded data on the cover, let the cell at \(z\) consist of its unit cube and a collar of fixed width. Measure distances in the output units and use forward physical differences for \(\nabla_t\). There are \(C,\alpha>0\) such that
\begin{equation}
 \|T_{t,1} B\|_{\infty,\mathrm{cell}\ z}
 +\|\nabla_t T_{t,1}B\|_{C^{1/2}_t,\mathrm{cell}\ z}
 \le C\sum_y e^{-\alpha d(z,y)}|B_y|.
 \tag{G3}\label{eq:G3}
\end{equation}
Here \(d\) is the maximum coordinate distance on the cover and \(C^{1/2}_t\) includes the sup norm. A periodic input is extended periodically in the sum. Only \(C\) depends on the width of the collar.

Continue the coarse momentum into a complex neighborhood of the real box, replacing adjoints by transposes at the opposite frequency. Keep the norms at the real momentum \(\theta\). For each alias put
\[
 s_m=1+|q|,\qquad w_m=\prod_i(1+|q_i|)^{-2}.
\]
The continued box in direction \(i\) is bounded by \(C/(1+|q_i|)\). For small \(|q_i|\) use the bounded average of the exponentials. Otherwise use the geometric sum and the fact that a sufficiently small change of coarse momentum changes \(q_i\) by less than \(1/2\). The continued tent thus has size \(Cw_m\). The chord bound controls \(\min(m_i,N-m_i)\) by \(C(1+|q_i|)\), so
\[
 \sum_m s_m^{1/2}w_m\le C,\qquad
 \sum_m s_m^2w_m^2\le C.
\]
For the first bound use \(s_m\le\prod_i(1+|q_i|)\) and three convergent series with power \(3/2\). The second follows with power two.

In particular the continued vertex and link columns have bounded \(H^1_t\) norm. The scalar Gram denominator is bounded above and bounded away from zero on a smaller neighborhood. Indeed it has a uniform positive real lower bound, and the Schwarz estimate on a complex line bounds the change of a bounded holomorphic function by a constant times the displacement in half the disk. The same argument applies to \(S_1(c^2r)\) in \eqref{eq:gaussian-weight}. Each difference symbol has size \(O(s_m)\). The elliptic part \(K_t+d_t d_t^*\) is therefore bounded by \(Cs_m^2\) on the alias, and the formula for the projection correction gives
\[
 \|\mathcal D_t(A,\lambda)\|_{\ell^2\times\ell^2}
 \le C(\|A\|_{H^2_t}+\|\lambda\|_2).
\]
Apply the same Schwarz estimate to the operator on each fixed pair. Shrinking the neighborhood once more, the change is less than half the real lower bound in these norms. The inverse is holomorphic there and has a uniform bound.

For \(f=0\), move the projection correction to the right. The forcing of the elliptic part is \(-L_t^*\lambda+d_tM_t^*g\), with \(|\lambda|+|g|\le C|B(\theta)|\) by the inverse and Gram estimates. On \(|q|\ge1\), the real elliptic lower bound is at least a fixed multiple of \(s_m^2\) and persists on a smaller neighborhood by the same argument. For \(|q|<1\), \(w_m\) is bounded below and we can use the full inverse. Consequently
\begin{equation}\label{eq:alias-moment}
 s_m |A(k)|\le C w_m |B(\theta)|,\qquad
 \sum_m s_m^{3/2}|A(k)|\le C |B(\theta)|.
\end{equation}

Reconstruct at a fine offset in the unit cube. A displacement of physical length \(h\le1\) changes a plane wave by at most \(C\min(1,hs_m)\), by the size bound and telescoping. Since \(\min(1,hs_m)\le\sqrt{hs_m}\), \eqref{eq:alias-moment} bounds the half-Hölder quotient of the gradient. A period shift in the real coarse momentum permutes the aliases. We can thus shift the Fourier contour in a coordinate of largest separation, with the vertical sides canceling. This proves exponential decay for the field, gradient and gradient differences of a unit source. Absolute summation gives \eqref{eq:G3} for bounded inputs. Moving the center by a bounded number of cells changes the exponential by a bounded factor, and for pairs more than a unit apart the gradient bound suffices.

\paragraph{Exact composition.}\label{sec:lift-composition}
For \(t\le u\le v\le1\), use the same microscopic energy and express all fields in the same physical units. Set
\[
 \mathcal T_{u,v}=L_{t,u}T_{t,v}.
\]
Split the fine modes according to their momentum at spacing \(v\). In each group the vertex and link rows factor into the rows for the two successive ratios, by splitting the box sums into consecutive blocks. If \(K=1/v\), changing the length unit to \(v\) divides the divergence symbol by \(K\) and the Hessian by \(K^2\). Thus \(K_t A+L_t^*\lambda=0\) and \(d_t^*A=M_t^*g\) restrict to the same equations in the group. The multiplier is multiplied by the conjugate outer link symbol and divided by \(K^2\), and \(g\) is multiplied by the outer vertex symbol and divided by \(K\). Uniqueness at the prescribed group average gives \(T_{t,v}L_{t,v}T_{t,1}=T_{t,1}\). Fourier inversion and absolute summability therefore give, also on bounded inputs,
\begin{equation}
 \mathcal T_{u,v}\mathcal T_{v,1}=\mathcal T_{u,1}.
 \tag{G4}\label{eq:G4}
\end{equation}
Bound \eqref{eq:G3} passes to \(\mathcal T_{u,1}\) by averaging and telescoping first differences. Thus neither a field estimate nor a first-difference estimate on a product incurs a factor per intermediate mesh.

\subsection{Comparison of two Gaussian cutoffs}\label{a-quantitative-gaussian-comparison}

We need a rate for the energy assigned to a particular cell. A comparison of total minima alone would allow an uncontrolled redistribution of energy between cells. First we compare the minimizing fields in a weak norm. We then use the extra moments in \eqref{eq:alias-moment} to compare the densities.

\paragraph{The magnetic weight.}\label{sec:magnetic-weight}
The constant weights of the quadratic Wilson action are \(1/c\) on time-space faces and \(c\) on spatial faces. In \eqref{eq:gaussian-weight} only the second weight changes. Termwise comparison in the series gives
\begin{equation}
 |b_c(r,u)-c|\le c(3c^2r+2u)\le Ct|q|.
 \tag{G5r}\label{eq:G5}
\end{equation}
Indeed \(S_1=1+xS_3\) and \(2S_2=1+2xS_4\) at \(x=c^2r\), with \(0\le S_3,S_4\le S_1\). For the last inequality use \(2u=|p_0-1|^2\) and \(|p_i-1|\le2\).

\paragraph{Transfer between two grids.}\label{sec:transfer-grids}
Write \(h=t/2\), \(Y=T_{h,1}B\), \(X=L_{h,t}Y\), and let \(I\) restrict to the common vertices. Thus \(L_t X=B\). Work on one coarse fiber. Each \(t\)-alias \(m\) with momentum \(k\) collects eight \(h\)-aliases \(\alpha\) with momenta \(k^\alpha=k+2\pi N l\), \(l\in\{0,1\}^3\). Denote their difference symbols by \(Q_\alpha\), and set
\[
 b_{\alpha i}=\frac{1+e^{ihk_i^\alpha}}2,\quad
 D_\alpha=\operatorname{diag}(b_{\alpha i}),\quad
 v_\alpha=\prod_i|b_{\alpha i}|^2,\quad s_\alpha=1+|Q_\alpha|.
\]
In this paragraph sums on \(\alpha\) run over the group of eight. Splitting each box into even and odd terms gives
\[
 m_h(k^\alpha)=m_t(k)v_\alpha,\quad
 l_{h,i}(k^\alpha)=l_{t,i}(k)v_\alpha b_{\alpha i},\quad
 X_m=\sum_\alpha v_\alpha D_\alpha Y_\alpha,\quad
 (IY)_m=\sum_\alpha Y_\alpha .
\]
The elementary relations \(q_i=b_{\alpha i}Q_{\alpha i}\) and \(\sum_\alpha v_\alpha=1\) give
\[
 v_\alpha s_\alpha\le s_m\le s_\alpha,\qquad
 |1-b_{\alpha i}|+|1-v_\alpha|\le Ct s_\alpha,\qquad
 |q-Q_\alpha|\le Ct s_\alpha^2 .
\]
For the first inequality use \(v_\alpha\le |b_{\alpha i}|\) in each coordinate. Put \(A_m=\sum_\alpha s_\alpha^2|Y_\alpha|\). Cauchy--Schwarz in each group gives \(\|A\|_2\le C\|Y\|_{H^2_h}\). The preceding relations imply
\[
 s_m|X_m-(IY)_m|+|(d_t^*X-I d_h^*Y)_m|\le Ct A_m.
\]
Moreover \(d_h^*Y=M_h^*g\) for some \(g\), and \(I M_h^*=M_t^*\) by the sum of the \(v_\alpha\). This proves
\[
 \|X-IY\|_{H^1_t}+\|P_t d_t^*X\|_2\le Ct\|Y\|_{H^2_h}.
\]

For the Euler equation take the sum with weights \(v_\alpha\) of \(K_hY+L_h^*\lambda=0\). Each entry of a Hessian symbol is a sum of face weights times two difference symbols. By \eqref{eq:G5} the weights on the two grids differ by at most \(Ct s_\alpha\). Replacing the factors one at a time gives
\[
 \|K_t(m)D_\alpha-K_h(\alpha)\|\le Ct s_\alpha^3.
\]
The factor \(v_\alpha\) reduces the right hand side to \(Ct s_m s_\alpha^2\). For the multiplier term the factorization of \(l_{h,i}\) and
\(\sum_\alpha v_\alpha|1-v_\alpha\overline b_{\alpha i}|\le Ct\sum_\alpha v_\alpha s_\alpha\le 8Ct s_m\)
give
\[
 |(K_tX+L_t^*\lambda)_m|\le Ct s_m\big(A_m+m_t(k)|\lambda|\big).
\]
In particular the estimate also holds when \(q=0\). Pair with \(V\) and use Cauchy--Schwarz, \(\sum_m m_t(k)^2\le1\) and the inverse bound on \(Y,\lambda\). This yields
\[
 |\langle V,K_t X+L_t^*\lambda\rangle_t|\le Ct\|B\|_2\|V\|_{H^1_t}.
\]
Now test with \(V=X-T_{t,1}B\). Its constraint is zero. The coarse minimizing field is stationary on this space and its projected divergence vanishes. The two residual bounds and \eqref{eq:G1} give \(\|V\|_{H^1_t}^2\le Ct\|B\|_2\|V\|_{H^1_t}\). Replacing \(X\) by \(IY\) proves
\begin{equation}
 \|T_{t,1}B-I T_{t/2,1}B\|_{H^1_t}\le Ct\|B\|_2 .
 \tag{G6}\label{eq:G6}
\end{equation}

\paragraph{Pointwise comparison.}\label{sec:pointwise-gaussian}
The preceding estimates hold on each coarse fiber, with the norm of \(B\) on that fiber. To reconstruct on the common sites, add the eight fine aliases over each \(t\)-alias. A folded frequency at mesh \(t\) is bounded by the corresponding frequency at mesh \(h\), since \(q_{t,i}=q_{h,i}(1+e^{ihk_i})/2\). Here and below the frequency size is \(1+|q|\). Put \(R=\sqrt N\). There are at most \(CR^3\) aliases of size at most \(R\). On these, Cauchy--Schwarz and \eqref{eq:G6} bound the sum of the field and first-difference errors by \(CR^{3/2}t|B(\theta)|\). On the remaining aliases use \eqref{eq:alias-moment} on both grids, at cost \(CR^{-1/2}|B(\theta)|\). Both bounds are \(O(t^{1/4})|B(\theta)|\). The extra cost of replacing the symbol \(q_i\) on a restricted field by \(Q_{\alpha i}\) is \(O(t^{1/2})|B(\theta)|\), since
\[
 |q_i-Q_{\alpha i}|
 \le C\min(s_\alpha,t s_\alpha^2)
 \le C\sqrt{t}\,s_\alpha^{3/2}.
\]
Fourier inversion therefore gives \(O(t^{1/4})\) for the field and gradient errors at common sites on the cover, for each unit coarse source. Moving the fine gradient to any of the eight children costs \(O(t^{1/2})\) by \eqref{eq:G3}. At \(N=1\) the separate size bounds suffice.

\paragraph{The assigned positive density.}\label{sec:assigned-density}
For coarse unit sources on links \(a,b\) write \(E^a,W^a\) and \(E^b,W^b\) for the velocities and fluxes of the lifted fields. To the half-open cube at \(z\) assign the coefficient
\[
 Q_{t,z}(a,b)=t^3\sum_{x\ \mathrm{in\ cube}\ z}\int_0^1
 \left(\frac{E^a\cdot E^b}{2c}+\frac c2 W^a W^b\right)(x,v)\dd v .
\]
The factor \(1/2\) is included in this symmetric bilinear form. It uses the two outgoing spatial links and the outgoing spatial plaquette at each site. This is the original integral of squares, before the summation by parts used to compute the symbol. In particular the assignment is positive. It is compatible with \eqref{eq:G4} because the microscopic field stays the same and the children partition each half-open cube.

To compare the integrands, return to the slab equations, using \(a_0,e_0\) for the spatial and time-space curls at the start of the slab. For a single source at \(a\), take the supremum over sites and time with the weight \(e^{\rho d(z,a)}\), where \(z\) is the output cell of the site and link distances use initial vertices. Choose \(0<\rho\le\alpha\) small enough that one microscopic shift costs at most three. By \eqref{eq:G3}, \(a_0,e_0\) have bounded weighted norm and \(\delta^* a_0,\delta e_0\) have norm \(O(\sqrt t)\). The equation for \(E-e_0\) has source
\(c^2\Pi\delta^*(a_0+J\delta e_0)\)
and linear part \(c^2\Pi\delta^*J\delta\). The weighted norms of \(\delta,\delta^*\) are at most eight and four. Hence the linear part has norm at most \(64c^2\le1/2\), giving
\[
 \|E-e_0\|+\|W-a_0\|\le C\sqrt t.
\]
The pointwise comparison now bounds the change in each integrand between a parent and each child by \(Ct^{1/4}\). The children have total volume \(t^3\). Summing within the output cube gives
\[
 \begin{aligned}
 |Q_{t,z}(a,b)-Q_{t/2,z}(a,b)|&\le Ct^{1/4},\\
 |Q_{t,z}(a,b)|&\le C e^{-\rho(d(z,a)+d(z,b))}.
 \end{aligned}
\]

Let \(s\) be a dyadic grouping factor and \(m,i,j\) be nonnegative integers. For \(t_i=2^{-i}s^{-m}\), sum the adjacent errors between \(t_i\) and \(t_j\). The resulting geometric sum is at most \(Cs^{-m/4}\) independently of both preliminary depths. Raise this bound to power \(3/4\) and the exponential bound on the difference to power \(1/4\). Summing the product over all pairs gives, for \(0<\mu<\rho/4\),
\begin{equation}\label{eq:assigned-rate}
 \sum_{a,b} e^{\mu\max(d(z,a),d(z,b))}
 |Q_{t_i,z}(a,b)-Q_{t_j,z}(a,b)|\le C_\mu s^{-3m/16}.
\end{equation}
The bound is independent of the root. The cover coefficients act on periodic fields by absolute summation.

\paragraph{Returning to the actual constraint.}\label{sec:raw-gaussian}
Use angle units for a group of ratio \(s\). The centered differential is \(sL_{1/s,1}\) on fine angles. It differs from the raw differential by a coarse gradient, since at each step the connectors contribute an endpoint difference and the raw map sends gradients to the gradients of the anchor values. To restore the raw endpoint of a centered lift, add its discrepancy on cube walls, with zero correction on internal edges. This is the gradient of the coarse potential extended constantly to each cube. Then set the links on the coordinate tree from each anchor to zero by a gauge change fixing every anchor. These operations preserve the fine curl, hence all assigned energies.

Conversely a raw competitor has centered output with the prescribed coarse curl. Its assigned energy bounds from below the centered minimum for that output, which depends only on the coarse curl. Thus the corrected lift attains the raw minimum. In angle units the new assigned energy is \(s\) times the sum of the old assigned energies on the lifted children, the factor \(s\) accounting for the change of coupling. On the periodic tree coordinates the energy excess of any feasible field equals the quadratic energy of its difference from this lift. We give the uniform gap on that space in Section~4.

\section{Conditional comparison by finite Taylor expansion}\label{finite-taylor-expansions-for-conditional-spatial-comparison}

We integrate out the scales between a microscopic spacing and a prescribed output spacing, retaining a small-plaquette condition at every step. There are two sources of volume dependence. Even at one step the logarithm of the density is extensive. Over many steps an estimate that loses a constant factor at each interpolation would also depend on the microscopic cutoff. We control the error in the logarithm per vertex and take the norm of a string of linear interpolations only after composing them. Sections~\ref{coercivity-on-the-entire-regular-set} and~\ref{a-mixed-scale-chessboard-estimate-for-exact-ks-slabs} remove the conditions.

\subsection{Scales and Gaussian inputs}\label{parameters-and-gaussian-inputs}

Return to physical spacings. At spacing \(r\) let \(n_r=L/r\) and write
\[
  t=Gr,\qquad \mathcal N(r)=n_r^2\beta/(cr),\qquad
  \delta_r=\sqrt{2\alpha}\,n_r^{-49/100}.
\]
Here \(\mathcal N(r)\) counts spacetime vertices and \(\alpha>0\) is fixed. With \(|u-1|\) the Euclidean quaternion chord, regularity means
\[
  q(U_p)<\alpha n_r^{-49/50}
  \quad\text{or equivalently}\quad |U_p-1|<\delta_r
  \quad\text{for every plaquette }p .
\]
We use the strict cutoff throughout. In particular \(\delta_r\) is a fixed multiple of \(t^{1/2-\epsilon}\) with \(\epsilon=1/100\). Distances of group elements below are chord distances.

First choose the initial time count \(T_0\) sufficiently large, so the aspect is \(c=\beta/(T_0a_0)\). Choose a dyadic grouping \(s=2^J\) as large as required below. Each group consists of \(J\) applications of the raw map \eqref{eq:B} in all three directions. Given microscopic spacings \(h\le a\), write \(a/h=d s^j\) with \(d\) dyadic and \(1\le d<s\). If \(d>1\), start from \(h\) with a step of ratio \(d\). At this input alone replace \(\alpha\) by \(\alpha_0\ge\alpha\). A single \(\alpha_0\) works for all the preliminary ratios. Then take \(j\) full steps to \(a\). From \(a\) onwards the two histories use the same steps and thresholds.

\begin{proposition}[Comparison on regular histories]\label{prop:regular-comparison}
Let \(b=s^m a\) be sufficiently small. Condition the law \eqref{eq:slab-law} at \(h\) on regularity at every tested level through \(b\) and denote the output law by \(\nu_{h,b}\). Uniformly for all finer dyadic \(h\le a\),
\[
 d_{\rm TV}(\nu_{a,b},\nu_{h,b})\le C\bigl(b^2+b^{-4}(a/b)^{1/8}\bigr).
\]
The constant and the upper bound on \(b\) are independent of both \(m\) and \(a/h\).
\end{proposition}

The grouping and both cutoffs are fixed before either microscopic spacing. They also serve in Proposition~\ref{prop:removal}. We first compare unnormalized restricted measures. Section~6 needs only the unnormalized comparison from this section. Its first-failure estimate gives positive mass to the conditioning events, as required for the normalization in \secref{closing-the-finite-system-over-arbitrarily-many-scales}.

\paragraph{Quadratic energy in angle units.}\label{sec:angle-energy}
A \emph{root} is the vertex to which we assign a term of a sum. At spacing \(r\) assign to each root the sum of the microscopic quadratic slab densities in its half-open cube at spacing \(h\), evaluated at the constrained minimum, times \(r/h\). The factor follows by extracting \(1/(Gr)\) from an action at coupling \(Gh\). The total Hessian on angle cochains is comparable to the squared lattice curl, by \secref{sec:effective-curl}. Its null directions include periodic gradients and constants. By \eqref{eq:assigned-rate}, the assigned coefficients at common spacing \(r\ge a\) differ by \(O((a/r)^{3/16})\) in the norm \eqref{eq:3} for a sufficiently small positive weight. The half-open convention makes this assignment exact under grouping.

\paragraph{Transport of a circulation.}\label{sec:row-transport}
For \(R=nr\), let \(T^h_{r,R}\) lift angles from \(R\) to \(r\) with the quadratic energy induced from \(h\). Use the composing representatives of \eqref{eq:G4} before taking a circulation. Write \(d\) on cochains for the unscaled circulation. In distances \(d(x,E)\) we count lattice units from \(x\) to the initial site of \(E\) on the cover, using the maximum norm. For a plaquette \(f\) with its base in the coarse cell \(X(f)\), there is a \(\gamma>0\) such that
\begin{equation}
 \sum_E e^{\gamma d(X(f),E)}
 \bigl\|(dT^{h}_{r,R})_{fE}\bigr\| \le C n^{-2}.
 \tag{1}\label{eq:1}
\end{equation}
Indeed conversion of \eqref{eq:G3} to angles gives \(n^{-1}\), and taking an unscaled difference gives another \(n^{-1}\). Sum with \(\gamma\) below the decay rate there. The bound precedes the choice of \(s\), and also applies to the preliminary step.

Each circulation row annihilates gradients of point masses, by the gradient identity of the composing lift. For bounded \(A\), subtract the gradient of its path sum along the coordinate tree rooted at \(X(f)\). This leaves the row evaluation unchanged. Indeed the path sum grows at most linearly with distance, so the vertex cancellations can be summed absolutely by \eqref{eq:1}. Commute the extra step of an edge through the later coordinate segments of the path. The two resulting strips contain at most \(2D\) faces for an edge based at distance \(D\). Its value in tree gauge is therefore at most \(2D\|dA\|_\infty\). Absorbing \(D\) in the exponential gives
\[
 \|dT^h_{r,R}A\|_\infty\le C' n^{-2}\|dA\|_\infty .
\]

\subsection{The retained coefficients}\label{a-fixed-set-of-coefficients}

\paragraph{Coordinates based at one root.}\label{sec:axial-coordinates}
Use the universal cover even when evaluating a periodic field. Let \(P_{x,u}\) be the path from \(x\) to \(u\) in the fixed coordinate order. These paths form a tree. For \(e=(u,v)\) put
\[
 \chi_{x,e}(U)=\log\!\left(U(P_{x,u})U_e U(P_{x,v})^{-1}\right).
\]
Use a smooth radial cutoff equal to one near the identity and supported inside the logarithm chart. A change of gauge conjugates the loop by the gauge at \(x\), so its logarithm transforms in the adjoint representation there. The coordinate vanishes on tree edges. Commuting the final edge through the later segments now gives a product of conjugated plaquettes or their inverses. By invariance and the triangle inequality for the chord, the distance to one is at most \(2d(x,e)\delta_r\). Hence
\[
 |\chi_{x,e}(U)|\le C d(x,e)\delta_r .
\]
Here and below links on a periodic field are indexed on the cover. Different lifts of the same link retain their distances on the cover. Derivatives of each required order grow at most polynomially in the path length by the product rule and unitarity.

\paragraph{A finite set of degrees.}\label{sec:retained-degrees}
Up to a field-independent constant, the trial negative log density has the form
\begin{equation}
 S_r(U)=\sum_x\sum_{\ell=0}^{5}t^{\ell-1}
       \sum_{k=2}^{12-2\ell}
       F_{\ell,k,x}[\chi_x(U)^{\otimes k}].
 \tag{2}\label{eq:2}
\end{equation}
We store one symmetric tensor per degree and translate the root. A slot on a tree edge has zero coefficient. The density of each degree is invariant under simultaneous color rotation and thus under changes of gauge. We include \(1/k!\) in the Taylor coefficient. Only the pair \((\ell,k)\) ranges over a finite list. Each tensor may use links arbitrarily far from its root. We measure it by
\begin{equation}
 \|F\|_\mu=\sup_x\sum_{e_1,\ldots,e_k}
   e^{\mu D}\|F_{x;e_1\ldots e_k}\|,\qquad D=\max_i d(x,e_i).
 \tag{3}\label{eq:3}
\end{equation}
The sum includes all color indices, with absolute values of the scalar components. There is no invariant linear functional on the adjoint representation. Equivalently, summing the identity and the three half turns about the coordinate axes gives zero in that representation. Thus the linear term vanishes at each root. The constant term will be kept in the normalization of the density. The entry \((0,2)\) is the assigned quadratic form above, expressed in the independent tree coordinates.

\paragraph{Taylor expansion without a global small-link gauge.}\label{sec:taylor-cut}
Here is the estimate we will use at each step. An assigned density at order \(\ell\) has an infinite-volume value on small link fields, defined by comparison on boxes. We need two bounds. Agreement on a box of radius \(R\) gives error at most \(Ce^{-\nu R}\), and along rays from zero the derivative of order \(13-2\ell\) is bounded by \(C\) times the corresponding power of the link sup norm. The retained coefficients at zero have finite norm \eqref{eq:3}. We establish these properties below for the shell contributions. For the initial six densities the bounds are those of Section~2.

For \(0<t\le1\) choose \(R=6(1+|\log t|)/\min(\mu,\nu)\). The box of radius \(R+1\) embeds in the torus for sufficiently small \(r\). Use tree gauge there and keep the logarithms of just the edges whose \emph{initial} vertices lie in the box of radius \(R\). Set the other entries to zero. The resulting field \(X\) on the cover vanishes on the tree. It satisfies
\[
 \|X\|_\infty\le CR\delta_r\le C(1+|\log t|)^2 t^{49/100}.
\]
In particular it is in the small logarithm chart. The periodic density differs from the value on this field by at most \(Ce^{-\nu R}\). This uses invariance at the root, with the gauge fixed on the larger box. The retained Taylor polynomial on the ray \(uX\), \(0\le u\le1\), is exactly the part of the full tensor sum with all initial sites inside the smaller box. The remaining entries cost at most \(Ce^{-\mu R}\) since the extended logarithm is bounded.

Both errors are at most \(Ct^6\) before multiplication by \(t^{\ell-1}\). Taylor's formula on the ray, with \(0\le\ell\le5\), bounds the remaining error by
\begin{equation}
 C t^{\ell-1}\left[(1+|\log t|)^2 t^{49/100}\right]^{13-2\ell}
 \le C' t^5.
 \tag{4}\label{eq:4}
\end{equation}
Indeed \(1+|\log t|\le100t^{-1/100}\), and
\(\ell-1+(47/100)(13-2\ell)\ge5\). This proves the fifth-order estimate per root, apart from the value at zero.

For the initial step use the six assignments of \secref{sec:slab-locality}. The phase gives order zero in \eqref{eq:2}, and \(-u_j\) gives order \(\ell=j+1\). The calculation of \secref{sec:gaussian-symbol} identifies the quadratic term of the phase at each root. Together \eqref{eq:K1}, \eqref{eq:K2} and \eqref{eq:4} give logarithmic error \(O(\mathcal N(r)t^5)\) in the initial density, after extracting a field-independent constant.

\subsection{The hard constraint in local coordinates}\label{the-hard-constraint-in-local-coordinates}

Fix a ratio \(s\) for one step. We describe the estimates for a family of incoming tensors with the prescribed Gaussian entry and a common bound in \eqref{eq:3}. We will construct that family one degree at a time in \secref{closing-the-finite-system-over-arbitrarily-many-scales}. The single-step radii and constants below can depend on this bound and on \(s\). They are independent of both periods and the microscopic ratio.

\paragraph{Remove the internal gauges.}\label{sec:internal-gauges}
Write \(Q\) for the raw composite. In each half-open \(s\)-cube use the ordered tree from its corner, the anchor. Change gauge to make the tree links equal to one, leaving the frame at the anchor unchanged. Given the tree links, each other link is now multiplied on the left and right by fixed group elements. Product probability Haar measure therefore splits into the original tree variables and independent Haar variables on the remaining links. The output \(Q\) is unchanged, as is any gauge-invariant weight. The tree integral is one.

For prescribed output \(B\), define the reference field \(U^B\) by taking all internal links equal to one and each link crossing a cube wall equal to the corresponding \(B_E\). Write the free links as \(U_e(z)=\exp(z_e)U^B_e\). If a regular fine field has output \(B\), its tree representative satisfies
\[
 \max_e |z_e|\le C_s\delta_r,\qquad
 \max_p d(B_p,I)\le C_s\delta_r.
\]
Indeed every path in the first average differs from the straight path by a loop with a bounded plaquette filling. In a sufficiently small ball about any unit quaternion the normalized average is Lipschitz, so the same comparison holds for its output. Iterate for the fixed number of steps, comparing each time to the product of the straight paths. The resulting bound applies to the four sides of an output face. It also compares an internal fine link, joined to the tree, to the identity, and a crossing link to the path between its two anchors. This proves both assertions. All normalization denominators are separated from zero along this construction. Conversely \(U^B\) has only trivial plaquettes and copies of coarse plaquettes. The same comparison gives a defect of order \(C_s\max_p d(B_p,I)\) on blocking \(U^B\), since its straight anchor path is \(B_E\).

\paragraph{A local right inverse at the identity.}\label{sec:flat-section}
In the free coordinates set
\[
 C_B(z)=\log(Q(U(z))B^{-1}),\qquad L_B=C'_B(0)
\]
edge by edge. All matrices in these coordinates use the Euclidean inner product. We give a finite-range right inverse of \(L_I\). Before tree fixing, the differential of one raw dyadic step in angle units is
\[
 A\longmapsto P A-dWA,
\]
where \(P\) averages the sums along the two straight edges and \(WA\) averages the connector integrals from each anchor. On a gradient this is \(d\) of the potential restricted to the anchors.

First invert \(P\) componentwise. Use fine lines with even transverse coordinates and put zero on all other lines. For a coarse line with successive values \(a_j\), put on the two fine edges in interval \(j\)
\[
 x_j=3a_j-a_{j-1},\qquad y_j=3a_j-a_{j+1}.
\]
The transverse factor is \(1/4\). The longitudinal tent gives the remaining factor and the identity
\[
 y_{j-1}+3x_j+3y_j+x_{j+1}=16a_j .
\]
Call this lift \(J\). Add the gradient of a potential equal to \(WJa\) at the anchors, extended constantly in each cube. This corrects the connector term exactly. Iterate the resulting right inverse and finally fix the \(s\)-cube trees by a gradient vanishing at the anchors. Both row and column sums are bounded at fixed \(s\), independently of the periods. In particular \(L_I L_I^*\) has a uniform positive lower bound.

\paragraph{The constraint at small curvature.}\label{sec:patch-gap}
We will use the following matrix estimates repeatedly. Index a free link by its coarse cell, and a coarse link by its initial vertex. Use periodic cell distances. By an exponential row bound at rate \(\eta\) we mean
\[
 \sup_i \sum_j e^{\eta d(i,j)}|A_{ij}|\le C .
\]
When needed we take the same bound for the transpose. These bounds multiply under matrix multiplication. If a symmetric matrix \(A\) has this bound and \(A\ge gI\), \(g>0\), its resolvents \((A+\lambda I)^{-1}\) have row bound \(C'/(g+\lambda)\) at a smaller positive rate, simultaneously for \(\lambda\ge0\). Indeed fix a column \(j\) and conjugate by \(e^{q\eta d(i,j)}\), where \(0<q\le1\). The change is bounded by \(qC\) in absolute row and column sums by convexity of the exponential. Choose \(qC\le g/2\). Testing on the weighted inverse column bounds its Euclidean norm by \(2/(g+\lambda)\). Summing the entrywise estimate at rate \(q\eta/2\) costs a fixed factor by cubic lattice growth.

To apply this to the constraint, transport each coarse input of the finite section to the cell of its fine output along ordered paths in \(B\). Apply the scalar formula in that frame, separately in each color. Denote the resulting section by \(S_B\). At zero plaquette curvature a tree frame trivializes \(B\) on the cover. In that frame the constraint differential and section reduce to the flat formulas. Thus \(L_BS_B=I\) even in the presence of holonomy.

At small curvature each finite dependency box has its own tree frame in which the link deviations from one are uniformly small. This keeps the quaternion denominators away from zero. The differentiated equation depends continuously on the links and the free coordinates in this box. Compactness at fixed range therefore gives
\[
 \|C'_B(z)S_B-I\|_{2\to2}\le1/2
\]
uniformly for small \(\max_p d(B_p,I)\) and \(\|z\|_\infty\). Indeed the entries tend uniformly to their flat values in the local frames. There are boundedly many terms in each row and column, counting with multiplicity on a torus. We can thus make both sums of absolute errors at most \(1/2\). Since \(S_B\) has bounded row and column sums, testing the adjoint on a coarse vector gives \(C'_B(z)C'_B(z)^*\ge gI\) for a common \(g>0\).

\paragraph{The level coordinates.}\label{sec:level-coordinates}
With \(G_B=L_BL_B^*\), put
\[
 R_B=L_B^*G_B^{-1},\qquad P_B=R_BL_B,\qquad K_B=I-P_B .
\]
Here \(P_B,K_B\) are complementary orthogonal projections. All three matrices and their transposes have exponential row bounds. The map
\(\zeta(z)=K_B z+R_B C_B(z)\)
has derivative \(I\) at zero and \(L_B\zeta(z)=C_B(z)\). On the level \(C_B(z)=0\), set \(\zeta(z)=K_B y\) and solve
\begin{equation}
 z=K_By-R_B\bigl(C_B(z)-L_Bz\bigr).
 \tag{5}\label{eq:5}
\end{equation}
Write \(\Delta=\max_p d(B_p,I)\). The constant forcing is \(O_s(\Delta)\) by the reference comparison. On a fixed small box, \(R_B(C'_B(z)-L_B)\) and its transpose have exponential row bounds at most \(1/2\), by finite range, continuity and the inverse estimates. Contraction gives a unique small solution \(z=z_B(K_By)\) with
\(\|z\|_\infty\le C_s(\|K_By\|_\infty+\Delta)\).
Every retained input lies in this chart at small enough \(r\), since its \(z\) and hence \(K_Bz\) are small.

\paragraph{Density on a moving level set.}\label{sec:coarea-moving}
Let \(j\) be the one-link probability Haar density in exponential coordinates, \(j(0)=(16\pi^2)^{-1}\). The field-dependent factor in the measure on the level is
\begin{equation}
 \mathcal J_B(z)=
 \frac{\prod_{e\ \mathrm{free}} j(z_e)}
 {\sqrt{\det G_B}\,\det[I+R_B(C'_B(z)-L_B)]}.
 \tag{6}\label{eq:6}
\end{equation}
The last determinant is positive by the contraction bound. The relevant level varies with the output, so we detail how to evaluate a density there.

First freeze the reference field \(U^B\). Change variables from \(z\) to \(\zeta(z)\). The splitting into tangential and normal directions uses
\[
 (u,a)\longmapsto (K_Bu+R_Ba,L_Bu).
\]
This is an involution, hence preserves product Lebesgue measure. Integrate with an auxiliary normal of variance \(t\) in each of the \(p\) scalar constraint coordinates. The auxiliary coordinate is \(G_B^{-1/2} L_By\), of squared norm \(\|P_By\|_2^2\). Its linear change contributes \((\det G_B)^{-1/2}\). In particular for a continuous nonnegative input weight \(V\) supported in the inner part of the chart on the free links, the density at output logarithm \(a\), relative to Lebesgue measure, is represented by
\[
 (2\pi t)^{-p/2}\!
 \int_{\{y\,:\,K_By+R_Ba\in\operatorname{im}\zeta\}}
 e^{-\|P_By\|_2^2/(2t)}\,\mathcal J_B(z_a)V(U(z_a))\dd y,
 \qquad z_a=\zeta^{-1}(K_By+R_Ba).
\]
Here the image is taken on the input chart. The formula initially holds after integration in \(a\). To get a continuous representative, include the missing Gaussian in \(K_By\) and compensate in the integrand by \(e^{\|K_Bz_a\|_2^2/(2t)}\). The resulting function of \(\zeta(z_a)\) extends continuously by zero and is bounded at fixed volume. Integration against the fixed full Gaussian now gives continuity in \(a\).

Divide by the output Haar density. On overlapping patches the continuous representatives agree everywhere since Haar measure is positive on open sets. At the center \(a=0\) the division costs \(j(0)^{-1}\) per coarse link, independent of \(B\). Every retained input with output close to \(B\) belongs to the inner chart by the reference estimate and continuity of the reference. A countable cover and monotone approximation inside the open input event therefore give the pushforward restricted to the strict output event. This argument also gives a measurable fiber integral. At \(a=0\) the normal term adds \(\|P_By\|_2^2/2\) to the classical energy, while \(-\log\mathcal J_B(z)\) enters at order \(\ell=1\).

\paragraph{The classical minimum.}\label{sec:classical-gap}
Write \(F_B(z)\) for the sum of the classical terms of the incoming action before division by \(t\). Put
\[
 H_B=F_B''(0),\qquad E(y)=F_B(z_B(K_By))+\tfrac12\|P_By\|_2^2 .
\]
At identity the free Hessian \(H_I\) is the Gaussian Hessian. Every higher classical term vanishes to order at least three, and the first variation of the tree coordinates is their linear tree projection. By the curl bound of Section~5, \(H_I\) dominates the squared fine curl. On \(\ker L_I\) this controls the squared field norm. Indeed subtract from a tree-fixed field the reference copy of its raw average. This difference kills gradients. Subtracting a path gradient based at a nearby anchor expresses each entry of the difference through a bounded number of plaquettes, by the strip filling. On the kernel the difference is the field itself. Summation gives a uniform bound since the stencil is fixed at this ratio. The term \(P_I\) supplies a unit gap on the normal space.

\paragraph{The Hessian at small curvature.}\label{sec:penalized-hessian}
To localize the gap use the free matrix
\[
 A_B=H_B+\omega L_B^*L_B.
\]
At identity \(H_I\) is positive semidefinite. Thus
\[
 \langle K_Iv,H_IK_Iv\rangle
 \le 2\langle v,H_Iv\rangle+2\|H_I\|\|P_Iv\|_2^2,\qquad
 \|P_Iv\|_2\le\|R_I\|\|L_Iv\|_2 .
\]
Choosing \(\omega\) large gives \(A_I\ge e I\) for a fixed \(e>0\). The same bound holds at every periodic gauge transform of the identity by the orthogonal color rotations.

For clarity, take windows \(\varphi_j\) obtained by normalizing the translates of \((M-d(i,j))_+\) to have \(\sum_j\varphi_j(i)^2=1\) at each cell \(i\). The number of cells in a ball of radius \(M\) is at most a fixed multiple of that in a ball of radius \(M/2\) on any rectangular torus. This and the Lipschitz bound on the tents give
\[
 \sum_j(\varphi_j(i)-\varphi_j(k))^2\le C d(i,k)^2/M^2 .
\]
Expanding the localized quadratic forms gives
\[
 \sum_j\langle\varphi_j v,A_B\varphi_j v\rangle-\langle v,A_Bv\rangle
 =-\tfrac12\sum_{i,k} (A_B)_{ik} v_i v_k\sum_j(\varphi_j(i)-\varphi_j(k))^2 .
\]
The absolute error is at most \(C_sM^{-2}\|v\|_2^2\) by the exponential row bound. Choose \(M\) to make it at most \(e\|v\|_2^2/4\). For the entries in each window the error of replacing \(B\) by a pure gauge has row sum at most \(e/4\) once \(B\) is sufficiently close to that gauge on a larger fixed box. This follows from finite range for the constraint and the local estimates of \secref{locality-and-bounds-for-the-one-step-map} for \(H_B\). For large periods extend a coordinate tree frame on that box to a periodic frame. The chord error is at most twice the box radius times \(\Delta\), by the same strip estimate. Each window may use its own frame. We obtain \(A_B\ge (e/2)I\) uniformly. For smaller periods repeat the field and variation on a larger torus. Both the quadratic form and squared norm acquire the same multiplicity since the root sums use the cover. Restricting to \(\ker L_B\) gives a common gap for \(K_B^*H_BK_B+P_B\).

The actual energy uses \(z_B(K_By)\). If \(D=D_yz\), \(W=(D_z\zeta)^{-1}R_B\) and \(\lambda=W^*\nabla F_B(z)\), differentiating \eqref{eq:5} twice gives
\[
 E''(y)=D^*\left(F_B''(z)-\sum_i\lambda_i C''_{B,i}(z)\right)D+P_B .
\]
The reference has plaquette chords at most \(\Delta\). Since every classical monomial has degree at least two, one undifferentiated tree coordinate in its gradient gives \(\|\nabla F_B(0)\|_\infty\le C_s\Delta\), by the exponential weights. The derivative rows of \secref{locality-and-bounds-for-the-one-step-map} therefore bound the change from the reference Hessian by \(C_s(\Delta+\|y\|_\infty)\). A fixed neighborhood retains a positive gap. Iterating the gradient equation with the Hessian frozen at zero is a contraction there after reducing the radius, since the inverse has bounded row sums. The unique critical point \(m\) is the minimum in this box and satisfies
\[
 \|m\|_\infty\le C_s\Delta,\qquad P_Bm=0 .
\]
Only the auxiliary normal energy depends on \(P_By\). In the free coordinates the same solution satisfies \(C_B(z)=0\), \(\nabla F_B(z)=C'_B(z)^*p\) with \(\|z\|_\infty+\|p\|_\infty\le C_s\Delta\).

\paragraph{A margin inside the fine cutoff.}\label{sec:nonlinear-margin}
We need a leading coefficient independent of the ratio. For every \(\tau>0\), if \(\Delta\) is sufficiently small at fixed \(s,\tau\), then
\begin{equation}
 \max_f d(U(z_B(K_Bm))_f,I)\le (C s^{-2}+\tau)\Delta .
 \tag{7r}\label{eq:7}
\end{equation}
We give the comparison because applying a single global logarithm to \(B\) could lose uniformity.

Near one face choose a tree frame on the coarse box of radius \(4K\). Links there have chord at most \(8K\Delta\). Multiply their logarithms by
\(\min(1,(2-D/K)_+)\) at distance \(D\) from the center, taking zero beyond the box. Call the tapered angles \(a\) and the corresponding field \(V\). For sufficiently small \(\Delta\) at fixed \(K\),
\[
 \|a\|_\infty\le C K\Delta,\qquad \|da\|_\infty\le C\Delta .
\]
Indeed the derivative of the taper costs \(1/K\), canceling the factor \(K\) on an angle. The error in replacing the four-link product by a sum is \(O(K^2\Delta^2)\). Both constants in the displayed bounds are independent of \(K,s\).

Transport the equilibrium to this frame. Form the absolute fine angles \(X\) using its free displacement and the reference for \(V\). Let \(\mathcal G a\) be the periodic tree-fixed Gaussian minimum with raw average \(a\). Write \(d_0=C_s K\Delta\) for a bound on the angles, displacement and multiplier. In the interior of the patch, for any tolerance \(\sigma>0\), the linearized equations satisfy
\[
 |L_I X-a|\le\sigma d_0,\qquad
 |H_I X-L_I^*p|\le(\sigma+C_s e^{-\eta_s R})d_0
\]
when the backgrounds agree out to \(9+2R\) cells and \(d_0\) is sufficiently small. The first estimate uses the fixed range of the blocking. For the second, compare the gradients using the exponential tail of the differentiated root sum and Taylor expand in absolute coordinates. The derivative of the change from translated coordinates to absolute angles is linkwise and tends to the identity. The tail is proportional to \(d_0\) because a first derivative of a classical term still contains a tree coordinate.

The flat constrained inverse gives \(X-\mathcal G a\) as a sum of two exponentially decaying matrices applied to these residuals. Indeed the normal part is obtained by \(R_I\) on the first residual. Applying \(K_I\) to the second removes the multiplier, and the tangential part follows by inverting \(K_I^*H_IK_I+P_I\). Outside the interior the residuals are bounded by \(C_s d_0\). Thus agreement out to \(9+3R\) gives a central error at most \(C_s(\sigma+e^{-\eta'_s R})d_0\). Take \(K=4R\) with integer \(R\ge10\). First choose \(R\) so the exponential times \(K\) is small, next \(\sigma\) so \(K\sigma\) is small, and finally \(\Delta\) small enough to meet the Taylor tolerances and absorb the quadratic four-link error. By \eqref{eq:1} and the bound on \(da\), the remaining Gaussian curl costs \(Cs^{-2}\Delta\). This proves \eqref{eq:7}. As above, the comparison can be made on a repeated torus. The equilibrium equations persist under repetition by summing the translates of a test variation.

For a full step choose \(s\) so \(Cs^{-2}\le1/(4s^{49/100})\) and take \(\tau=1/(4s^{49/100})\). Since \(\Delta\le\delta_{sr}=s^{49/100}\delta_r\), the minimum has fine chords at most \(\delta_r/2\). For a preliminary ratio \(d<s\), the rough bound \(C_d\delta_{dr}\) suffices after enlarging the input threshold once. Uniform Lipschitz bounds place a box \(\|y-m\|_\infty<c_s\delta_r\) inside the retained domain in either case.

\subsection{Integrating one shell}\label{conditional-integration-with-a-volume-independent-remainder-per-cell}

At fixed output \(B\) we now integrate the \(y\) variables of \eqref{eq:5}, including the normal Gaussian. We need an error \(O_s(t^5)\) per input site, even when the total perturbation is large. The calculation has three parts. We first make the term of order \(t^{-1}\) exactly quadratic, then compare the true domain with a smooth extension, and finally compute the coefficients by repeated integration by parts.

\paragraph{An exact quadratic change of variables.}\label{sec:morse-coordinates}
Set \(z'=y-m\), a displacement in the unconstrained variables, and define
\begin{equation}
 H(y)=2\int_0^1(1-v) E''(m+vz')\dd v,\qquad
 w=H(y)^{1/2}z'.
 \tag{8}\label{eq:8}
\end{equation}
Taylor's formula gives \(E(y)=E(m)+\|w\|_2^2/2\) exactly. Write \(S(y)=H(y)^{1/2}\). At the minimum the derivative of the map is \(S(m)\). On a small product ball about \(m\) it differs from \(S(m)\) by \(O_s(\|z'\|_\infty)\) in absolute row and column sums. The bounds on matrix functions and their derivatives are proved in \secref{locality-and-bounds-for-the-one-step-map}. Since \(S(m)^{-1}\) has bounded row sums, solving for \(y\) by freezing the derivative at \(m\) gives an inverse on a smaller product ball, both radii independent of the volume.

The negative log density acquires the \emph{positive} logarithm of the forward Jacobian. Indeed
\[
 D_yw=S(y)(I+J(y)),\qquad
 J(y)v=S(y)^{-1}\bigl(DS(y)[v]\bigr)z',
\]
so that this logarithm equals \(\tfrac12\Tr\log H(y)+\Tr\log(I+J(y))\). The second logarithm is defined by the integral along the segment from the identity, as in \secref{sec:matrix-functions}. The traces can be assigned by diagonal entries, with each color block traced as a whole.

\paragraph{A smooth extension.}\label{sec:smooth-extension}
Include the negative logarithm of \eqref{eq:6} and the logarithm of the forward Jacobian in the first correction. The remaining negative log weight after the quadratic change has the form
\[
 V(w)=\sum_{j=1}^5t^{j-1} V_j(w).
\]
The \(V_j\) contain the terms of \eqref{eq:2} evaluated at the inverse changes of variables. To extend them to all \(w\), first apply the same smooth scalar cutoff to every coordinate of \(w\). It is the identity on a fixed box around zero and maps into the inverse chart. Only the values near zero will enter the coefficients. In particular no rotation symmetry of the cutoff is required.

Write \(I\) for the set of scalar free coordinates. There are common constants such that for \(0<t\le1\),
\[
 \sup_w |V_j(w)|\le C_s|I|,\quad
 \sup_{w,i}|\partial_i V(w)|\le D,\quad
 \sup_{i_1}\sum_{i_2,\ldots,i_q}
 \sup_w|\partial_{i_1}\cdots\partial_{i_q} V_j(w)|\le C_s
 \quad(1\le q\le10).
\]
We prove these estimates in the next subsection. The supremum in the last bound is taken inside the sum.

\paragraph{A conditional Gaussian comparison.}\label{sec:tilted-comparison}
Write \(\E_u\) for expectation in the normalized law with density proportional to
\(\exp(-\|w\|_2^2/(2t)-uV(w))\), \(0\le u\le1\). The weight relative to the Gaussian changes by a factor at most \(e^{D|x-y|}\) when one coordinate is changed from \(x\) to \(y\). Integrating out any of the other coordinates preserves this bound. Given the preceding coordinates in a fixed order, the ratio of the next conditional density to the \(N(Dt,t)\) density is decreasing in the weak sense. Its ratio to the \(N(-Dt,t)\) density is increasing. Indeed shifting the Gaussian mean multiplies the density by a constant times \(e^{\pm Dx}\). Comparing the masses of the half-lines on either side of any cut puts the conditional distribution between the two translates. The densities are positive and the distribution functions continuous and strictly increasing. Using the conditional quantiles successively gives a measurable draw from independent standard normals \(Z_i\) with
\begin{equation}
 \max_i|w_i-\sqrt t Z_i|\le Dt .
 \tag{9}\label{eq:9}
\end{equation}
In particular, for each fixed \(n\) the expectation of the absolute value of a product of \(n\) coordinates, allowing repetitions, is at most \(C_n t^{n/2}\).

\paragraph{The domain of integration.}\label{sec:shell-overlap}
Restrict the auxiliary variable to \(\|P_By\|_\infty\le r_0\) for a small fixed \(r_0>0\). This retains exactly the fraction
\(p_0=\Prob(\|P_B\sqrt t Z\|_\infty\le r_0)\)
of the fiber integral, also with any event on the reconstructed free links. Indeed the normal and tangential coordinates separate. Equivalently, exchange the normal components of \(y\) and an independent Gaussian by the volume-preserving involution
\((y,z)\mapsto(K_By+P_Bz,K_Bz+P_By)\).
On the retained inputs \(K_By=K_Bz_B(K_By)=O_s(\delta_r)\), so this window lies inside the quadratic chart and its image \(D_B\) lies where the extension is exact. Conversely \eqref{eq:7} and the uniform inverse bound put the box \(\|w\|_\infty<c_s t^{49/100}\) in \(D_B\).

After removing the minimum and the field-independent normalization factors, let \(M_B\) be the remaining fiber mass. The change of variables gives
\[
  M_B p_0 = (\E_{\rm G} e^{-V})\Prob_1(D_B),
\]
where the subscript \({\rm G}\) denotes product Gaussian measure of variance \(t\), and \(\Prob_1\) uses the tilt at \(u=1\). By \eqref{eq:9} and the row bound on \(P_B\), both probabilities on the two sides dominate the probability that all \(|Z_i|<c'_s t^{-1/100}\), for fixed small \(c'_s>0\) and sufficiently small \(t\). Put \(a=2\exp(-(c'_s)^2t^{-1/50}/2)\). For \(a\le1/2\), this common lower bound is at least
\((1-a)^{|I|}\ge e^{-2a|I|}\).
Thus both masses are positive, and replacing the restricted mass by the full tilted integral costs at most \(2a|I|\le C_s\mathcal N(r)t^5\) in the logarithm, uniformly in the dimension.

\paragraph{Expansion of the logarithm.}\label{sec:tilted-log}
With \(\E_{\rm G}\) denoting normalized Gaussian expectation at variance \(t\), differentiation in \(u\) gives
\begin{equation}
 -\log\E_{\rm G}e^{-V}=\int_0^1\E_u V(w)\dd u .
 \tag{10}\label{eq:10}
\end{equation}
We compute the right side using the exact integration by parts identity
\begin{equation}
 \E_u(w_i f)=t\E_u(\partial_i f)-tu\E_u(f\,\partial_i V).
 \tag{11}\label{eq:11}
\end{equation}
There are two issues in using \eqref{eq:11}. The remainder must be linear in the volume. The coefficients must also be assigned to individual cells for the next step.

\paragraph{A uniform remainder.}\label{sec:uniform-moments}
For \(p=0,\ldots,5\), expand the expectation of a product of \(n\) coordinates through powers strictly below \(t^p\), with error \(C_{p,n}t^p\). The coefficients and the error constants are bounded independently of the coordinate choices and of \(|I|\), uniformly for \(0\le u\le1\). The coefficients are continuous in \(u\). At \(p=0\) the product bound after \eqref{eq:9} suffices.

Suppose this assertion holds at \(p\). We can then insert a function \(F\) with bounded absolute derivative sums through \(2p\), at a cost proportional to that bound. Indeed expand \(F\) at zero along \(vw\), \(0\le v\le1\). For each term the newly exposed coordinates multiply the original product, and their coefficients sum absolutely by the derivative bound. The integral remainder has \(2p\) extra coordinates. Taking the supremum of each derivative before summing and applying the product bound gives the factor \(t^p\). At \(p=0\) use the bound on \(F\) itself.

For the step to \(p+1\), remove the first coordinate \(w_i\) of a nonempty product by \eqref{eq:11}. Differentiating the remaining product removes one matching coordinate at a time. The other term inserts
\(\partial_i V=\sum_{j=1}^5t^{j-1}\partial_i V_j\).
Since \(i\) is fixed, these insertions have the required derivative sums through \(2p\le8\), uniformly in the volume. Both terms carry the extra factor \(t\). This proves the induction, the empty product having expectation one. Finally insert the \(V_j\) themselves at \(p=5\) into the empty product. Summing also the first derivative index costs \(|I|\), and the zeroth-order bound has the same size. Thus integration in \eqref{eq:10} yields a polynomial through \(t^4\) with error \(C_s|I|t^5\). The domain comparison gives the same error order for the actual integral.

\paragraph{Assignment of the coefficients.}\label{sec:pair-assignment}
For a smooth bounded insertion \(F\) with the required bounded derivatives put \(B_i F(w)=\int_0^1\partial_i F(vw)\dd v\). Since \(F(w)=F(0)+\sum_i w_i B_i F(w)\), \eqref{eq:11} gives
\begin{equation}\label{eq:radial-pair}
 \E_u F=F(0)+t\sum_i\E_u(\partial_i B_i F)
       -u\sum_{j=1}^5 t^j\sum_i\E_u\bigl[(B_iF)\partial_i V_j\bigr].
\end{equation}
The first operation pairs two derivatives within the current expression. The second attaches a new differentiated potential. Record the coordinates and the choices of operations in order. Starting with \(t^{j_0-1} V_{j_0}\), after \(n\) operations including \(q\) attachments of orders \(j_1,\ldots,j_q\), the power and scalar factor after integration at zero are
\[
 d=j_0-1+n+\sum_{i=1}^q(j_i-1),\qquad
 \int_0^1(-u)^q\dd u=\frac{(-1)^q}{q+1}.
\]
Only terms with \(d\le4\) contribute. Indeed after five operations all remaining terms cost \(O(t^5)\) at fixed volume by boundedness of the derivatives through order ten. Uniqueness of the coefficients of an expansion on \(t>0\) now identifies the displayed calculation with the polynomial in the uniform remainder estimate. Assign a nonempty sequence to the coarse cell of its first paired coordinate. The empty sequence contributes \(V_j(0)\) at its own order, with the existing assignment. We next control the dependence of these cell contributions on the background.

\subsection{Locality and bounds for a single step}\label{locality-and-bounds-for-the-one-step-map}

Fix the full grouping \(s=2^J\). Index the input tensors \(F^{[i]}\) by the incoming ratio \(r/h=2^i\). In this construction a family is controlled at exponent \(p\) if it has the prescribed quadratic entries, is bounded at a common positive weight in \eqref{eq:3}, and at each degree satisfies
\begin{equation}\label{eq:trajectory-rate}
 \|F^{[i+Jn]}-F^{[j+Jn]}\|_\mu\le C s^{-pn}
 \qquad(i,j,n\ge0).
\end{equation}
We use families controlled at least at \(p=1/8\), with the symmetry and tree convention of \eqref{eq:2}. We construct them in \secref{closing-the-finite-system-over-arbitrarily-many-scales}. The single step below can also have any of the finitely many preliminary ratios.

We need two estimates. For integration we sum absolute derivatives in the Gaussian variables, uniformly over all periods. For the new Taylor coefficients we compare the value at one root on two different tori. In this second calculation we can afford powers of the side length when taking derivatives in the background. Constants below may depend on the grouping and the input bounds. A positive decay exponent may decrease a finite number of times within this calculation.

\paragraph{Implicit maps and matrix functions.}\label{sec:matrix-functions}
Measure distances in output cells. Every exponential \(e^{-\eta d(i,j)}\), \(\eta>0\), has a uniformly bounded sum over \(j\), including the internal labels. The sum over \(j\) of a product of two such kernels from \(i\) to \(j\) and \(j\) to \(k\) is bounded by \(C_\eta e^{-\eta d(i,k)/2}\), by the triangle inequality. We will apply this also on pairs of sites with the sum distance.

For a single incoming term in \eqref{eq:2} of radius \(D\), each fixed number of derivatives costs at most a polynomial in \(1+D\). A derivative at a given link vanishes unless a path reaches it. Thus summing with \eqref{eq:3} gives exponential decay from a differentiated link to the root. This remains true on a torus since the path must reach some lift of the link. For two links split the decay between them and sum over roots. This gives exponential entry bounds for the free Hessian, also after any fixed number of derivatives in directions of sup norm at most one. The constraint has finite range and the same derivative bounds. For the constrained field the first derivative is
\[
 D_y z=[I+R_B(C'_B(z)-L_B)]^{-1} K_B .
\]
Use the contraction bound and differentiate the identity \(A A^{-1}=I\). At each order the new terms are products of known factors, since \(D(A^{-1})[V]=-A^{-1}VA^{-1}\). This gives the derivative bounds successively for the solution and its Jacobian. In the second variation of \(E\), the extra term is
\(\sum_l(\partial_l F_B)(z)\partial_i\partial_j z_l\).
The first factor is bounded. By symmetry the second has decay from \(l\) to either \(i\) or \(j\). Taking the geometric mean allows summation over \(l\), also after further differentiations. This also gives exponential entry bounds for \(E''\) and hence for the average in \eqref{eq:8}.

If a symmetric matrix \(H\) has these bounds and gap \(g>0\), the conjugation estimate of \secref{sec:patch-gap} bounds the exponential rows of \((H+v^2 I)^{-1}\) by \(C/(g/2+v^2)\). Integrating rows and diagonalizing gives
\[
 H^{-1/2}=\frac1\pi\int_{\mathbb R}(H+v^2 I)^{-1}\dd v,\qquad
 H^{1/2}=H H^{-1/2}.
\]
To differentiate \(S=H^{1/2}\), solve \(SX+XS=DH\) for \(X=DS\). The operator on the left has a uniform gap on matrices, since both factors have a positive lower bound. It has exponential rows on pairs of sites. Its inverse therefore does too. At higher orders the right side acquires products of lower derivatives, by differentiating \(S^2=H\). The same inverse works at every order. For the derivative of \(S(y)(y-m)\), the term involving \(DS\) gains decay from the varied coordinate by symmetry of the third derivative of \(E\) and the same inverse on pairs. Higher derivatives retain decay on a smaller ball by the difference quotient estimate below. This gives the estimate on the Jacobian in \eqref{eq:8}. Inverting that Jacobian on a smaller ball and differentiating the inverse equation gives sup norm bounds on all the required derivatives of \(y(w)\).

For the positive matrices and the two factors close to the identity use
\[
 \log A=\int_0^1(A-I)P_v^{-1}\dd v,\qquad P_v=I+v(A-I).
\]
The inverse has uniform exponential rows along the segment, by the positive gap or the contraction bound. The determinant stays positive. Integrating its logarithmic derivative gives \(\Tr\log A=\log\det A\), including for the nonsymmetric factors. Differentiating the integrand with respect to \(A\) gives \(P_v^{-1}(DA)P_v^{-1}\).

\paragraph{Derivative sums with a coordinate fixed.}\label{sec:connected-estimates}
Separate the Gram term, which is constant in \(w\). Each \(V_j\) is then a sum of scalar terms \(f_z\) at sites \(z\), with bounded multiplicity. These are incoming densities, one-link Haar terms and diagonal logarithms. Each term is bounded, as are its derivatives through order eleven, in the sup norm on increments. The same bounds hold after the coordinatewise cutoff. The number of terms is at most \(C_s|I|\), giving the value bound in \secref{sec:smooth-extension}.

We also have \(|\partial_i f_z|\le A e^{-\eta d(i,z)}\). For the incoming densities and the Haar terms, use the decaying Jacobians of the reconstructed field and the diagonal derivative of the cutoff. For a matrix depending on the field we need decay from a varied coordinate to the output row. For a Jacobian interchange the two differentiations, using decay in the column index of its derivative. For the Hessian use symmetry of the three derivatives of the energy, and integrate for the average. The inverse and Sylvester equations preserve this estimate, by summing their decaying rows. For the last factor in \eqref{eq:8} differentiate \(S(I+J)=D_yw\). Finally use the derivative of the logarithm integrand above. Left multiplication sums exponential rows and right multiplication uses bounded column sums. This proves the first derivative estimate for the diagonal terms.

To retain decay through order ten, suppose a partial derivative is bounded everywhere by \(A e^{-\eta d(i,z)}\) and its second derivative in another coordinate by \(B\). A difference quotient of step \(e^{-\eta d(i,z)/2}\) bounds its first derivative in that coordinate by
\((2A+B)e^{-\eta d(i,z)/2}\).
Iterate and use symmetry. For any two participating coordinates split the decay between them and sum over \(z\). This bounds the derivative of \(V_j\) by \(C e^{-\theta d(i,i')}\) for every such pair. Fix \(i\) and distribute the exponent among the other at most nine coordinates. Summing the resulting separate exponential factors proves the derivative rows in \secref{sec:smooth-extension}, with the supremum inside the sum.

There is a related bound on the nonempty sequences in \eqref{eq:radial-pair}. Keep the first paired coordinate fixed. At zero the derivatives on each potential have decay in every other coordinate relative to any one of them, by the preceding argument. In a pairing internal to the expression the new coordinate occurs on the current factors. In an attachment the new potential shares that coordinate with a current factor. Thus each new location can be connected to the first by successive factors. Split the available exponents along these connections and use the triangle inequality. With at most four pairs this leaves a positive exponent from the first location to each of the others. The radial integrals have weights bounded by one. Absolute summation gives a uniform bound, and retaining only pairs within distance \(R\) of the first site costs \(Ce^{-\eta R}\) for some \(\eta>0\).

\paragraph{Changing the exterior.}\label{sec:matching-boxes}
Suppose two backgrounds of sufficiently small curvature agree in a box of radius \(R\) about the root on the cover. Require all periods to exceed \(2R\). We show that a rooted output changes by at most \(C e^{-\nu R}\), uniformly in the two volumes. We first use the direct assignment, collecting the fine roots in each output cell. We will also use the change of assignment in \eqref{eq:14}.

Copy coordinates between the boxes at matching offsets, using zero outside. Let \(b(i)\) be the distance to the edge of the box, zero outside. Control discrepancies in row \(i\) by \(Ce^{-\eta b(i)}\). When multiplying a discrepancy by an exponentially decaying matrix, use \(b(i)\le d(i,j)+b(j)\) and take \(\eta\) small enough. For a matrix the discrepancy is the absolute row sum of \(A Q-Q' \widetilde A\), with \(Q,Q'\) the partial copies on the domain and range. These differences telescope in products. For inverses multiply the difference on the two sides by the inverses and change sign, reversing the roles of \(Q,Q'\). This treats different matrix sizes. The same argument in the integral for the logarithm compares the Gram diagonals.

The constraint stencils at matching arguments agree away from the boundary. For the incoming densities remove the paths long enough to leave the box. Their values and first derivatives have exponential tails by \eqref{eq:3}. The remaining functions agree for matching arguments. In summing first derivatives over roots split the exponential between the distance to the differentiated coordinate and the distance to the boundary. Changing either argument by an interior discrepancy of the above size is allowed by the decaying derivative estimates. For \eqref{eq:5} copy the solution from the second lattice and estimate its residual on the first. The contraction with exponential rows gives the same type of estimate for the difference of solutions. Apply the Jacobian formula, also in transpose, to compare the two constrained gradients.

In particular the copy of the second minimum has an exponentially small gradient in the interior of the first box. It lies in the chart for sufficiently small curvature. To convert this into a displacement estimate let \(v\) be its difference from the first minimum \(m\). Differentiating the exact quadratic identity gives
\[
 \nabla E(m+v)=D_yw(m+v)^* S(m+v)v .
\]
Both factors have inverses with exponential rows. This compares the minima, and hence the classical densities at the center.

To compare Hessians, take a difference quotient of each component of the gradient in matching directions of sup norm one. Choose the signs of the direction to read the absolute row sum on the matched coordinates. The unmatched tail already decays. The step \(e^{-\eta b(i)/2}\) times a small constant stays in the chart on a smaller ball and retains half the exponent. Integrate to compare the averages in \eqref{eq:8}. Their square roots satisfy the rectangular equation
\[
 S X+X\widetilde S=H Q-Q\widetilde H,\qquad X=S Q-Q\widetilde S .
\]
The inverse on pairs has the same exponential estimate as above, now for two possibly different tori. It transfers the interior estimate by summing first over the output column. We obtain the comparison for the forward change, then for the trimmed inverse by the inverse bounds, and for its Jacobian by another difference quotient. The logarithm integral and the one-link estimates now compare all scalar terms at matched increments.

For the nonempty sequences keep pairs within \(R/3\) of the root and scalar summands within \(2R/3\). The two tails are exponentially small by the pairing bound and the decay from a differentiated link to its root. On the remaining terms, difference quotients in the matched coordinates transfer the value comparison to the finitely many required mixed derivatives. The number of terms grows only polynomially in \(1+R\), so a positive exponent remains. This proves the asserted comparison at all six orders.

\paragraph{Passing to the cover.}\label{sec:flat-weight}
Start with a bounded field of small logarithms on the cover. Read its centered representatives on successive cubic tori of side \(i+1\). Consecutive values at the root differ by \(O(e^{-\nu' i})\) by the box estimate. The limit agrees up to \(Ce^{-\nu R}\) with any periodic representative matching on a box as above, by comparison with arbitrarily large cubes.

On a common ball the derivatives of each finite approximation through any required fixed order are bounded by \(u_i\), where \(\sum_i u_i e^{-a i}<\infty\) for every \(a>0\). Here one may keep powers of the volume. To see this, differentiate jointly in the background and free field on the finite lattice. Each coordinate read from the cover has operator norm at most one. The constraint and free energy have the required bounds by the path estimates. Differentiate the constraint equation and the stationary equation, solving at each order with the same inverse as at first order. For the averaged Hessian and the maps in \eqref{eq:8} use the matrix derivative estimates at zero displacement, also for mixed derivatives. The logarithms and the radial means use integrals on a compact parameter interval. At each of at most four pairings the number of choices is at most six times the number of scalar coordinates, and three extra derivative orders suffice, including one for differentiation under the integral. This proves the bound for the assigned functions.

Divide the differences of consecutive approximants by \(1+u_i+u_{i+1}\). Their values are exponentially small and the derivatives uniformly bounded. The difference quotient argument on smaller balls transfers exponential smallness to derivatives through order thirteen using bounds through order fourteen. Multiplying back leaves exponential convergence. Summing the differences thus gives the required derivative bounds for the limit.

Test the derivative at zero on a tuple of independent links at maximum radius \(D>0\). The centered cube of side \(D\) does not read the farthest argument. Hence that coefficient is bounded by \(C e^{-\lambda D}\) by the derivative convergence. Use the uniform bound for \(D=0\). For \(0<\mu'<\lambda\), split the remaining exponent \(\lambda-\mu'\) among the \(k\) slots to sum \eqref{eq:3}. Project out tree directions and symmetrize. The resulting tensors give precisely the Taylor coefficients on finitely supported fields vanishing on the tree, and polarization there makes them unique. This proves the bounds used in \secref{sec:taylor-cut}. The output weight \(\mu'\) can be smaller than the input weight. We explain below why only finitely many such reductions are needed.

\paragraph{The finite list of degrees.}\label{sec:degree-budget}
For an order \(\ell\) in \eqref{eq:radial-pair} with \(n\) pairs and potential orders \(j_0,\ldots,j_q\),
\[
 \ell=1+n+\sum_{i=0}^q(j_i-1),\qquad q\le n,\qquad
 n+j_i\le\ell .
\]
In particular a nonempty sequence uses only lower potential orders. Even counting all \(2n\) paired derivatives against one such potential gives \(2j_i+k+2n\le12\) for a retained \(k\). The reason for truncating at \(2\ell+k=12\) is the remainder \eqref{eq:4}. All additional smoothness estimates above apply to the trial polynomials and their coordinate maps. We never differentiate the error of an earlier integration.

\subsection{The assigned functions before Taylor expansion}\label{gauge-invariance-of-the-coefficients-before-the-local-taylor-expansion}

Write \(\mathcal E_r\) and \(R_{r,\ell}\) for the sums of the terms in \eqref{eq:2} at order zero and order \(\ell\ge1\), without the powers of \(t\). Let \(M(B)\) be the minimizing fine field in the cube tree frame. Its normal coordinate is zero. The new coupling is \(st\), so before expansion in \(B\) the new functions are, up to field-independent constants,
\begin{equation}
 \begin{aligned}
 \mathcal E_{sr}(B)&=s\,\mathcal E_r(M(B)),\\
 R_{sr,\ell}(B)&=s^{1-\ell} R_{r,\ell}(M(B))
       +\sum_X H_{\ell,X}(B),\qquad 1\le\ell\le5 .
 \end{aligned}
 \tag{13}\label{eq:13}
\end{equation}
The log error on the outputs with the margin of \eqref{eq:7} is \(O_s(\mathcal N(r)t^5)\). The explicit factors follow by writing \(t^{\ell-1}=s^{1-\ell}(st)^{\ell-1}\). For a preliminary step use its own ratio throughout.

Collect inherited terms from the fine roots in each half-open output cell. For \(\ell=1\), the extra terms are \(-\log\mathcal J_B\) at the minimum and \(\tfrac12\Tr\log E''(m)\), since \(J(m)=0\) in the factorization after \eqref{eq:8}. Use the anchor of each Haar factor and the diagonal site blocks of the logarithms, retaining all colors at a site. For \(\ell>1\), \(H_{\ell,X}\) collects the nonempty sequences of \eqref{eq:radial-pair} with first pair at \(X\), including the factor \(s^{1-\ell}\). The potential orders used in these sequences are strictly below \(\ell\). Only their derivatives near zero matter.

\paragraph{Invariance at a single root.}\label{sec:root-gauge}
Extend a coarse gauge transformation constantly through each fine tree cube. Tree links stay fixed and the reference on each crossing transforms to the reference for the new output. The link and constraint coordinates rotate by the adjoint at their anchors. The constrained solution and the minimum correspond by uniqueness on sufficiently small neighborhoods. The averaged Hessian and its positive square root transform by orthogonal conjugation. Thus the quadratic changes and their inverses correspond near zero. The diagonal color traces and the one-link Haar terms are invariant. Each contraction sums over an orthonormal basis. For the first pair this sum is restricted to one site, whose coordinate subspace is preserved by the rotation. Performing the contractions from the last to the first therefore proves invariance at each output root. The two scalar extensions need only agree after rotation in a neighborhood of zero.

\paragraph{A correction with zero sum.}\label{sec:stationary-assignment}
For the classical term we must exploit stationarity before taking Taylor coefficients at each root. Let \(E_x(y)\) be the incoming classical density at \(x\) evaluated on the constrained field, without the normal penalty. Use as reference \(E_{2,x}(y)\) the same density retaining only the prescribed degree-two tensor in the tree logarithms. The reference still uses the nonlinear constraint. Denote the two minimizing coordinates by \(m,m_2\), including the same normal penalty in both minimizations. Assign to the output root \(X\)
\begin{equation}
 s\sum_{x\ {\rm in}\ X}
 \left\{ E_x(m)-D E_{2,x}(m_2)[m-m_2]\right\}.
 \tag{14}\label{eq:14}
\end{equation}
The differentiated term sums to zero by stationarity of the total reference energy, since its normal derivative also vanishes at \(m_2\). The total in \eqref{eq:13} is unchanged. No individual density is required to be stationary.

The first variation in \eqref{eq:14} is invariant by the same rotations. To compare it on two boxes, evaluate the reference density on \(m_2+v(m-m_2)\). For sufficiently small curvature the segment stays in the common reference chart. Each pair of centers has the interior estimate of \secref{sec:matching-boxes}, so the same holds along the segment. A difference quotient at \(v=0\) with exponentially small step gives exponential accuracy for the first variation. Derivatives on cubic tori satisfy the bounds of \secref{sec:flat-weight} by one more differentiation of the reference density. We may therefore use the cover construction and the Taylor estimate \eqref{eq:4} for these assignments at every order.

\subsection{Closing the coefficient recursion}\label{closing-the-finite-system-over-arbitrarily-many-scales}

We construct all incoming tensors at once as functions of the ratio \(2^i\). Three facts are needed. The dependence on the current Taylor degree is linear once earlier degrees have been fixed. The product of these linear maps over many scales has a direct bound. Finally the nonlinear output on any already controlled family retains a comparison exponent as close as desired to the input exponent.

\paragraph{Response at a single degree.}\label{sec:degree-response}
Order the retained degrees by \(\ell\) and then \(k\). Compare two inputs agreeing at all earlier degrees, allowing different weights for the same tensor. We first work on a fixed cubic torus, on a ray of small background logarithms of size \(\rho\). All estimates of orders of vanishing in this paragraph may depend on the period. Near zero the two hard equations have the same solution by uniqueness. The derivative at zero of the minimizing field in absolute logarithms is the Gaussian lift, separately in each color. Indeed the linearized stationary system is the flat constrained Hessian system. Equivalently, apply the comparison in \secref{sec:nonlinear-margin} to a globally small background, for which the comparison radius can be arbitrarily large. A tree coordinate on the minimizing field consequently has as first variation the linear tree coordinate of this lift. The first-order expansion can be used inside a tensor sum. The remainder divided by \((1+D)^2\) is \(O(\rho^2)\) by the product rule along the two paths, and these polynomial weights are absorbed by \eqref{eq:3}.

At positive loop order the classical energies agree, so the centers and both changes of variables agree near zero. Earlier potential orders also agree there. Thus the terms \(H_{\ell,X}\) of \eqref{eq:13} agree. In the inherited term a change of degree \(k\) enters at degree \(k\) by evaluating the changed tensor on the linear field. Higher degrees have zero contribution there.

For \(\ell=0,\ k\ge3\), the two classical energies in joint background and slice coordinates differ by order \(k\). Their gradients differ by order \(k-1\), by Taylor expansion at zero. At the second minimum this bounds the first gradient. The inverse estimate in \secref{sec:matching-boxes} gives a difference \(O(\rho^{k-1})\) of the two centers. In particular each center differs from \(m_2\) by \(O(\rho^2)\). In subtracting the two expressions in \eqref{eq:14}, first change the tensor at a fixed center. This gives the same linear substitution as above. For the displacement of the center the coefficient of the linear term is
\[
 D E_x(m)-D E_{2,x}(m_2)=O(\rho^2)
\]
at each site, by the cubic order of the nonreference terms and the second-order center displacement from the reference. Hence the linear error is \(O(\rho^{k+1})\), and the quadratic remainder is \(O(\rho^{2(k-1)})\). Both vanish through degree \(k\). At the principal degree \((0,2)\) the correction itself is of order three, since the reference slope vanishes at zero.

Pass to the cover on finitely supported independent directions. In the linear substitution the periodic representatives converge on every fixed tuple and the absolutely summable coefficients dominate the sum. The restored lift has the same circulations and hence the same tree coordinates. At the principal degree the half-open children partition the cell, and Gaussian nesting in \secref{sec:assigned-density} gives precisely the next quadratic tensor with the factor \(s\). At every other degree polarization gives the following response. Denote the single-step output by \(\Phi_i\), write \(d=(\ell,k)\), and let \(D_{d,i}\) substitute the linearized tree coordinates of the Gaussian lift in every slot, sum over the children, and multiply by \(s^{1-\ell}\). Then
\begin{equation}
 (\Phi_i(\widetilde F)-\Phi_i(F))_d
      =D_{d,i}(\widetilde F^{[i]}_d-F^{[i]}_d)
 \quad\text{if all earlier entries agree at \(i\)} .
 \tag{15}\label{eq:15}
\end{equation}
For preliminary steps we need only equality of the outputs at the degree in question when the inputs agree there as well.

\paragraph{Compose the diagonal maps first.}\label{sec:product-decay}
Take \(n=R/r=s^j\ge2\) and \(0<\mu<\gamma\) as in \eqref{eq:1}. For a fine link \(e\) at distance \(D\) from its root \(x\), the linearized tree loop consists of at most \(C(1+D)^2\) circulations. The coarse cells containing these faces are within \(D/n+C\) of the ancestor \(X\) of \(x\). By \eqref{eq:1},
\begin{equation}
 \sum_E e^{\mu d(X,E)}
  \|D\chi_{x,e}(I)\, T^{h}_{r,R}(\,\cdot\,,E)\|
 \le C n^{-2}(1+D)^2 e^{\mu D/n}.
 \tag{16}\label{eq:16}
\end{equation}
For composition on the cover, fix one column of the second lift. It is bounded. Passing to the tree representative subtracts the gradient of its tree path sums, which grow at most linearly. Each row of the first lift followed by the tree projection annihilates gradients of point masses. The exponential bound in \eqref{eq:16} lets us sum those cancellations against the path sums. Hence the intermediate projection drops out. Using \eqref{eq:G4} now gives \eqref{eq:16} directly at the total ratio along every path of children.

For a tensor take \(D\) to be the largest distance of its input links. In estimating the maximum-radius weight of the new links, use \eqref{eq:16} on just one slot, use the unweighted bound on the other \(k-1\) slots, and sum over the \(k\) choices. The loss is at most \(C_k(1+D)^{2k}e^{\mu D/n}\) beyond \(n^{-2k}\). It is absorbed by the input weight \(e^{\mu D}\), since \(1-1/n\ge1/2\). There are \(n^3\) children of a final root and the product of the coupling factors is \(n^{1-\ell}\). We obtain
\begin{equation}
 \|D_{d,i+(j-1)J}\cdots D_{d,i}\|_{\mu\to\mu}
 \le C_{\ell,k}\, n^{4-\ell-2k}.
 \tag{17}\label{eq:17}
\end{equation}
There is a single constant for the whole product. The exponent is strictly negative except at \((0,2)\). For each other degree it is at most \(-1\).

\paragraph{Comparing single-step outputs.}\label{sec:nonlinear-rate}
Suppose the incoming family satisfies \eqref{eq:trajectory-rate} at \(1/8<p\le3/16\), with the weight small enough for the Gaussian comparisons of Section~3. We claim that for any \(1/8<q<p\) the output arrays obey that estimate at \(q\), at a possibly smaller positive weight, for all grouping lengths through \(J\).

First compare the two assigned functions on the same cube of side \(l\) with the same small logarithmic background. We may lose a factor \(u_l\) subexponential in \(l\) as in \secref{sec:flat-weight}. Write \(\varepsilon=s^{-pn}\). Linearity in the input tensors bounds the changes of the free energy and its required derivatives by \(u_l\varepsilon\). The constraint equation is common and the normal penalties cancel. Evaluating the gradient difference at the second minimum and using the inverse estimate on the quadratic change controls the center difference at this same order. Use this also for the reference centers in \eqref{eq:14}. It gives the value comparison for that assignment. For the positive orders compare the Hessians at a common displacement, using the third derivative to account for the change of center. Integration, the equation for the two square roots and the inverse bounds then compare the two inverse images of a common Gaussian coordinate.

In comparing the forward Jacobians we need to pass from values to derivatives while retaining nearly all the exponent. Here is the interpolation argument. On a smaller ball a value bound \(O(\varepsilon)\) and bounded derivatives through \(a+1\) give a first derivative bound \(O(\varepsilon^{b_a})\), where \(b_a=a/(a+2)\). Start at \(a=0\). Applying the preceding bound twice controls the second derivative at exponent \(b_a^2\) when one extra derivative is available. A difference quotient of step a small constant times \(\varepsilon^{1-b_{a+1}}\) works since \(2b_{a+1}\le1+b_a^2\). This proves the claim by induction. Divide by the common derivative majorant first, then restore it. Iterating for any fixed number of derivatives permits every strictly smaller positive exponent.

Apply this first to the Jacobian, compare the logarithms by their integral formulas, and then apply it to the derivatives in the Gaussian coordinates at zero. The Gram term cancels. The remaining terms have the required bounds by the preceding comparisons and the derivative estimates on the cube. For the paired sums join the two potentials by an affine segment, using the bound on their difference through thirteen derivatives. After rescaling the parameter interval to length \(s^{-q_1 n}\) at an available exponent \(q_1<p\), its derivative costs only a subexponential factor. The estimate for one background derivative of the contracted sum in \secref{sec:flat-weight} and the mean value theorem give the same rate for the sum.

There are only finitely many applications of interpolation at each retained degree. Choose intermediate exponents strictly between \(q\) and \(p\), including for the final background derivatives. Pass to the cover with side \(l=1+Kn\). The exponential approximation error is small enough for large fixed \(K\), and the subexponential factor costs an arbitrarily small further loss. Thus each coefficient difference is bounded by \(C s^{-q_2 n}\) for some \(q_2>q\), and also by \(C e^{-\lambda D}\) in its maximum radius. Take the geometric mean with powers \(q/q_2\) and \(1-q/q_2\) and sum at a sufficiently small positive weight. This proves the claim. The finitely many degrees and preliminary lengths admit common choices.

\paragraph{Solving for one degree at all ratios.}\label{sec:orbit-induction}
Begin with the entire microscopic list at \(i=0\) and just the prescribed Gaussian tensor at \(i>0\). By \eqref{eq:assigned-rate} this family satisfies \eqref{eq:trajectory-rate} at \(p=3/16\) for sufficiently small weight. The microscopic exception affects only \(n=0\). The one-step Gaussian lifts and hence the diagonal maps obey the same comparison on bounded tensors, by telescoping over the slots in their linear substitutions. The weight may be decreased throughout. This leaves all entries and their evaluations unchanged.

Induct in the degree order above, skipping the Gaussian entry. Earlier degrees already match their single-step outputs and all unfilled entries are zero at \(i>0\). For the current \(d\), compute \(A_i=(\Phi_i(F))_d\) using the present family. Choose \(1/8<q<p\) and a common weight as in \secref{sec:nonlinear-rate}. Define a correction \(Y_i\) to this one degree by
\[
 Y_0=0,\qquad
 Y_j=(\text{output of the step of ratio }2^j\text{ at }i=0)_d
 \quad (0<j<J),\qquad
 Y_{i+J}=D_{d,i}Y_i+A_i .
\]
The short steps supply all remaining initial values. Equation \eqref{eq:15} gives the new matching identity for every full step and preserves the earlier ones. In particular the complete microscopic input has stayed fixed. The corrections are symmetric and vanish on tree directions. The filled entry has color symmetry by induction on \(i\) using the matching identity, invariance of the assigned function and uniqueness on independent fields.

To bound the corrections, expand the recurrence on each residue class. The product bound \eqref{eq:17} gives a summable geometric series of norms, proving boundedness. Compare the recurrences starting at arbitrary \(i,j\) and propagated for \(n\) full steps. The difference at step \(a\) has forcing bounded by \(C s^{-qa}\), from the difference of the \(A\)'s and that of the diagonal maps applied to a bounded entry. If \(\sigma=\ell+2k-4\ge1\), the total difference is bounded by
\[
 C s^{-\sigma n}
   +C\sum_{a=0}^{n-1}s^{-\sigma(n-1-a)}s^{-qa}
 \le C' s^{-qn}.
\]
Thus the filled family is controlled at \(q\). This decreases the exponent and possibly the spatial weight just once per retained degree. After the finite induction the weight is still positive and the comparison exponent still exceeds \(1/8\), independently of the number of refinements. Fix the chart thresholds for this completed family and use the rate \(1/8\) from now on.

\begin{proof}[Proof of Proposition~\ref{prop:regular-comparison}]
At the microscopic level the trial log density on the regular set agrees with the true one up to a constant and an error \(C\mathcal N(h)(Gh)^5\). Retain all previous regularity indicators when pushing forward. A two-sided multiplicative bound is preserved by positive integration over the same restricted fiber. The new errors from \eqref{eq:4} and the shell calculation cost at most \(C\mathcal N(r)(Gr)^5\) in the logarithm per step. The geometric sum through \(b\) is \(O(b^2)\) since \(\mathcal N(r)=O(r^{-3})\). This proves the required comparison for the unnormalized restricted measures. By Section~6 both have positive mass for sufficiently small \(b\).

At \(b=s^m a\) the incoming indices are \(Jm\) and \(\log_2(a/h)+Jm\). By \eqref{eq:trajectory-rate} and boundedness of the extended logarithm, the terminal trial actions on the common regular set differ by at most
\[
 C\mathcal N(b)\bigl(1+(Gb)^{-1}\bigr)(a/b)^{1/8}
\]
after removing field-independent constants. If the ratio of two densities after scalar adjustment lies between \(e^{-x}\) and \(e^x\), normalization gives the bounds \(e^{-2x}\) and \(e^{2x}\). Total variation is at most \(\min(1,e^{2x}-1)\le4x\). Adding the two error bounds and the terminal discrepancy gives
\begin{equation}
 d_{\rm TV}(\nu_{a,b},\nu_{h,b})
 \le C\left(b^2+b^{-4}(a/b)^{1/8}\right).
 \tag{18}\label{eq:18}
\end{equation}
Removing the conditioning costs at most the two probabilities of first failure.
\end{proof}

\subsection{Conditional reconstruction on regular histories}\label{comparing-conditional-reconstructions-on-regular-histories}

For the observable estimates the terminal mesh \(S\) will be coarser than the comparison mesh \(b\). We keep the exact terminal law conditioned on the whole regular history. Starting there, sample backwards using the conditional distributions of the trial measures under the actual block maps. We call the resulting law the trial history. We first compare measures on the finest field, which determines all its coarser fields.

\paragraph{The law of a backward step.}\label{sec:reverse-history}
At spacing \(r\) let \(\mu_r\) be the physical measure pushed forward with all the regularity tests through \(r\), and let \(\lambda_r\) be the trial measure restricted to the same current cutoff. Before normalization the induction for \eqref{eq:18} gives
\[
 e^{-x_r}c_r\lambda_r\le\mu_r\le e^{x_r}c_r\lambda_r,
 \qquad x_r\le Cr^2,\qquad c_r>0 .
\]
Write \(Q\) for the next raw block map and \(K\) for a regular conditional distribution of the input given \(Q\) under \(\lambda_r\). All later tests define an event \(A\) in the output. For a measure \(\lambda\), let \(\lambda^A\) be its restriction to \(Q^{-1}A\). Disintegration gives
\[
 K(Q_*\lambda_r^A)=\lambda_r^A .
\]
The two inequalities still hold after restriction, pushforward and application of \(K\). Comparing through \(c_r\lambda_r^A\) shows that \(\mu_r^A\) and \(K(Q_*\mu_r^A)\) each dominate the other up to \(e^{2x_r}\). No version of a pointwise ratio of conditional densities is needed.

Apply this argument from the terminal level backwards. The errors add in the exponent because every kernel is positive. Since \(\sum_{r<S} r^2\le C S^2\), dividing by the common retained mass gives, for every measurable event \(D\) of the fine field,
\begin{equation}\label{eq:history-ratio}
 e^{-C'S^2}\Prob_{\rm trial}(D)
 \le\Prob_{\rm reg}(D)\le e^{C'S^2}\Prob_{\rm trial}(D).
\end{equation}
Here \(\Prob_{\rm reg}\) is the physical law conditioned on all tests. In particular the trial history is retained almost surely. Each reverse marginal is absolutely continuous with respect to the corresponding forward trial output. Disintegration therefore also gives consistency under \(Q\) and preserves the terminal law.

For the draw at a given step, fix the internal fine trees. Applying the moving-level calculation of \secref{sec:coarea-moving} with an additional open set of free links identifies the conditional law of these links with the normalized restricted integral. Indeed the internal tree average preserves the test of the free links, and testing against output events gives the disintegration identity. Take finite intersections from a countable topological basis first. Agreement on these sets outside a single null set gives agreement on all Borel events. Positivity follows from the box in \secref{sec:shell-overlap}. The equality holds almost everywhere under the backward marginal as well. A change of output gauge transports this normalized integral by the constant extension on each fine cube. The coordinate rotation has absolute determinant one. Thus we may use any such frame on the same set of full measure.

\paragraph{A sharper displacement estimate.}\label{sec:shrinking-box}
Suppose in the chosen frame each output link has chord distance at most \(d\) from one, with \(d\) sufficiently small. For \(R\) fitting in the output torus,
\[
 \max_i|\partial_i V(0)|\le C_s(d+e^{-\eta R}).
\]
To see this, at the trivial background the first variation vanishes by the three half turns as in \secref{a-fixed-set-of-coefficients}. A single Gaussian derivative at zero satisfies the box comparison of \secref{sec:matching-boxes}. Sum the scalar terms near its coordinate by interior comparison and the tail by derivative decay. On cubic tori the derivative of this quantity in the background is uniformly bounded on a smaller ball. Indeed the comparison to the preceding cube and subexponential bounds on higher derivatives give summable derivative differences by the interpolation in \secref{sec:flat-weight}. Integrate from zero on the cube, then compare with a centered copy of the given logarithms. This proves the estimate. On the physical grids one can take \(R\) proportional to the smaller output period, so \(e^{-\eta R}\le t^{49/100}\) at sufficiently fine spacings.

For sampling only, clip each scalar coordinate to the closed interval of radius \(z t^{49/100}\), with fixed small \(z>0\) chosen inside the overlap. By the second derivative row bound the slope in this box is at most \(C_s(d+t^{49/100})\). Clipping is nonexpansive in each coordinate, so the same bound gives the weight ratio for the successive quantiles in \eqref{eq:9}. For each fixed output and frame there is a measurable function \(w=F(\xi)\) of independent standard real normals such that
\begin{equation}\label{eq:sharp-draw}
 \|w-\sqrt{t}\,\xi\|_\infty\le C_s(d+t^{49/100})t,\qquad t=Gr .
\end{equation}
Whenever \(\|\xi\|_\infty<(z/2)t^{-1/100}\), this draw lies in the overlap box for small enough \(t\). The smooth reconstruction applied to \(F(\xi)\) differs in law from the actual trial draw of the tree-fixed links by at most
\[
 4|I|\exp\bigl(-(z^2/8)t^{-1/50}\bigr)
\]
in total variation. Indeed the clipped and original tilts agree on the inner box. Of their normalized laws the one with larger partition function has smaller density there. Its restriction to the box, decoded in the chart, is dominated by both laws, using the normal-window identity for the restricted integral. The Gaussian exit estimates of \secref{sec:shell-overlap} and \eqref{eq:9} bound the missing mass by the displayed amount.

This is a conditional estimate for every admissible frame at almost every retained output. In Section~8 we compare conditional probabilities of failure, so the one-step choices of \(F\) need only be measurable in the fresh normals for each fixed past.

\section{Coercivity on the entire regular set}\label{coercivity-on-the-entire-regular-set}

The Gaussian bound on a linear field uses the same field at every root. In the trial action each site has its own tree logarithms. We compare these locally, with an error small relative to the total plaquette cost. This permits arbitrary winding holonomies.

Let \(W(U)=\sum_p q(U_p)\) over spacetime plaquettes, once per unoriented face, so that \(2q(U_p)=|U_p-1|^2\). Suppose \(|U_p-1|\le\delta\) for every \(p\). We use a fixed sufficiently small \(\delta>0\) and take the tested spacings fine enough that all regular fields satisfy this condition.

\paragraph{The positive assignment.}\label{sec:positive-assignment}
Write \(n=r/h\). For a bounded linear coarse field \(A\) let \(\pi_y A\) denote its linear tree coordinates at \(y\). Each coordinate is the circulation along the corresponding tree loop. In \secref{sec:assigned-density} the lifted velocities and fluxes are unchanged by passing to this representative. Thus the positive quadratic energy assigned to the cell at \(y\) is \(F_y(\pi_y A,\pi_y A)\), where \(F_y=F_{0,2,y}\) and all three colors are included. With \(\chi_y=\chi_y(U)\) we will prove, uniformly in \(n\) and the periods,
\begin{equation}
 W(U)\le C\sum_y F_y(\chi_y,\chi_y).
 \tag{D}\label{eq:D}
\end{equation}

\paragraph{Recovering a coarse curl.}\label{sec:surface-average}
Measure length in coarse lattice units for this calculation. The fine spacing is \(1/n\). For the linear lift in physical units let \(b_{ij}(z)\) be its fine curl with the factor \(n\) on each difference. At a coarse plaquette \(P=(x,i,j)\) the exact formula is
\[
 (dA)_P=\frac{1}{n^8}
 \sum_{u,v\in\{0,\ldots,n-1\}^3}
 \ \sum_{k,l=0}^{n-1}
 b_{ij}(nx+u-v+k e_i+l e_j).
\]
Indeed the centered block averages over the two offsets \(u,v\) and the steps along a link. Telescoping the two in-plane differences gives the four sides. The gradient in the raw linear block drops out of the curl. Squaring costs at most the same average of the squares.

Write \(P_z\) for the contribution of the two velocities and spatial flux in the integral of \secref{sec:assigned-density}, before multiplication by \(n^{-3}\). A time-space curl is the unit-interval average of its velocity, so its square is bounded by \(C_c P_z\). For a spatial curl the flux at time \(v\) equals its initial value plus the integral up to \(v\) of the two spatial differences of velocities in the slab equations. Subtract that integral and use Cauchy--Schwarz on the unit interval. The squared initial value is bounded by
\(C_c(P_z+P_{z+e_1}+P_{z+e_2})\),
where \(1,2\) are the spatial directions.

For fixed \(v,k,l\) and each of these three shifts the sum over \(u\) reads a translate of one fine cube without repetitions on the cover. All its sites belong to cells with \(\|y-x\|_\infty\le4\). The other \(n^5\) choices leave the factor \(n^{-3}\) of the assigned energy. Summing also over colors gives
\begin{equation}
 |(dA)_P|^2\le C_c\sum_{\|y-x\|_\infty\le4}
 F_y(\pi_y A,\pi_y A).
 \tag{E}\label{eq:E}
\end{equation}

\paragraph{Changing the root.}\label{sec:tree-mismatch}
At a plaquette based at \(x\) take \(A=\chi_x\), the extended logarithms of the field in the \(x\)-tree gauge. Three sides are tree edges. The fourth has chord distance \(|U_P-1|\) from one. On the small chart this gives \(2q(U_P)\le |(d\chi_x)_P|^2\). Write \(O_{xy}\) for the rotation induced at \(y\) by the \(x\)-tree gauge. For an edge \(e\) of radius \(D\) about \(y\) define
\[
 J_{xy,e}=(\pi_y\chi_x)_e-O_{xy}\chi_{y,e},
 \qquad W_{x,D}=\sum_{\|z-x\|_\infty\le D+5}\ \sum_{p\ {\rm based\ at}\ z} q(U_p).
\]
In \(W_{x,D}\) use lifted offsets, including multiplicities. For \(\|x-y\|_\infty\le4\) we claim
\begin{equation}
 |J_{xy,e}|\le C(1+D)^4\delta\sqrt{2W_{x,D}} .
 \tag{F}\label{eq:F}
\end{equation}

Put \(m=\min(\delta,\sqrt{2W_{x,D}})\). The ordered tree strips in \secref{sec:axial-coordinates} bound each link on the \(y\)-loop in the \(x\)-frame by \(2(D+5)m\) in chord distance. There are at most \(6(D+1)+1\) links. For a quaternion \(g\) write \(a(g)=2\operatorname{Im}g\) in the chosen basis. Then
\[
 |a(gg')-a(g)-a(g')|\le 2|g-1|\,|g'-1|,\qquad
 |a(g)-\log g|\le C|g-1|^2 .
\]
The first estimate uses \((g-1)(g'-1)\), and the second uses the smooth extended logarithm with its first derivative at one. Since the chord length of a product is at most the sum of the lengths, induction bounds the difference between the sum of signed logarithms and the logarithm of the loop by \(C\) times the square of the total length. The loop is conjugated by the frame at \(y\). This proves \eqref{eq:F} since \(m^2\le\delta\sqrt{2W_{x,D}}\).

\paragraph{Summing the error.}\label{sec:relative-charge}
For any \(\eta>0\), the sum over one period of
\(B_x=\sum_{D\ge0} e^{-\eta D}2W_{x,D}\)
is at most \(C_\eta W(U)\). Each offset translates the period bijectively and there are \((2D+11)^3\) offsets. With \(\eta>0\) sufficiently small the exponential decay of the assigned quadratic form absorbs the polynomial in \eqref{eq:F}. More explicitly, \(2W_{x,D}\le e^{\eta D} B_x\), so both error slots of the form can be summed with \eqref{eq:3}, giving \(F_y(J_{xy},J_{xy})\le C\delta^2 B_x\). Positivity and color invariance give
\[
 F_y(\pi_y\chi_x,\pi_y\chi_x)
 \le 2F_y(\chi_y,\chi_y)+2F_y(J_{xy},J_{xy}).
\]
Sum \eqref{eq:E} over the plaquettes and absorb \(C\delta^2 W(U)\). This proves \eqref{eq:D}.

For a degree \(k\ge2\) and maximum radius \(D\) at root \(x\), the tree bound in each slot gives a product of size at most
\[
 C_k(1+D)^k\delta^{k-2}\,2W_{x,D}.
\]
Again absorb the polynomial and \(e^{\eta D}\) in \eqref{eq:3}. The contribution of degree \((\ell,k)\) to \(t S_r\) is bounded in absolute value by \(C t^\ell\delta^{k-2} W(U)\). For \(0<t=Gr\le\delta\le1\), every factor \(t^\ell\delta^{k-2}\) except the principal one is at most \(\delta\). Reducing the fixed \(\delta\) once more proves
\begin{equation}\label{eq:trial-bounds}
 c_1 W(U)\le t S_r(U)\le C W(U),
\end{equation}
where \(S_r\) has exactly the terms in \eqref{eq:2}.

\paragraph{Normalization and the exponential moment.}\label{sec:trial-moment}
Let \(n_r=L/r\). Restrict each link to chord distance at most \(2/n_r\) from one. All plaquettes then have chord distance at most \(8/n_r\), strictly inside the regular set at sufficiently large \(n_r\). Thus \(W\le96\mathcal N(r)/n_r^2\) and \(S_r\le C\mathcal N(r)\). The Haar mass of one such ball is at least \((2n_r+1)^{-4}\). Indeed partition the four quaternion coordinates in \([-1,1]\) into intervals of length at most \(1/n_r\), with at most \(2n_r+1\) choices per coordinate. A cell of maximal mass lies in a ball of radius \(2/n_r\) about any one of its points, and Haar invariance moves its center to one. The product lower bound therefore gives a restricted trial partition function of at least \(\exp[-C\mathcal N(r)\log(2+n_r)]\).

Let \(\mu_r\) be the physical subprobability measure retained through \(r\), as in \secref{sec:reverse-history}. For a fixed \(\lambda>0\),
\begin{equation}
 \int e^{\lambda n_r W(V)}\,\mu_r(\dd V)
 \le \exp[C\mathcal N(r)\log(2+n_r)] .
 \tag{R}\label{eq:R}
\end{equation}
Indeed take \(\lambda=c_1/(GL)\). The lower bound in \eqref{eq:trial-bounds} makes the weighted trial numerator at most one. If the retained mass is positive, normalizing the comparison in \secref{sec:reverse-history} costs at most \(e^{2Cr^2}\). Multiply the resulting bound by the retained mass, which is at most one. For zero mass the left side vanishes. In particular \eqref{eq:R} is available before estimating the first failure.

\section{Removing the regularity restrictions by reflection}\label{a-mixed-scale-chessboard-estimate-for-exact-ks-slabs}

A regular history gives a moment bound at its last scale. A bound for the probability of leaving that history must also deal with fields for which the conditional calculation has already stopped. The key estimate below is \eqref{eq:R3}. When a tile fails at an earlier scale, we can keep all but eight factors of the chessboard estimate at the present scale. Both reflections are taken in the \emph{original} measure.

Use the slab law \eqref{eq:slab-law} at spacing \(h\) with time step \(ch\). List the spacings tested in \secref{parameters-and-gaussian-inputs} as \(h=r_0<\cdots<r_{j_*}\), allowing \(j_*=0\). Write
\[
  n_j=L/r_j,\qquad
  \mathcal N_j=\mathcal N(r_j)=n_j^2\beta/(cr_j),\qquad
  \xi=1/50 .
\]
Thus \(2\le n_j/n_{j+1}\le s\). The counts in each direction are divisible by \(32\) as soon as the terminal level has at least five dyadic refinements. Write \(V_j\) for the corresponding raw iterate of \eqref{eq:B} and set
\[
 G_j=\bigcap_{0\le i\le j}\left\{\max_p q((V_i)_p)<d_i\right\},
 \qquad G_{-1}=\Omega .
\]
Use \(d_i=\alpha n_i^{-1+\xi}\), replacing \(\alpha\) by the same \(\alpha_0\) as in Proposition~\ref{prop:regular-comparison} only at the input of a shorter preliminary step. Equality at a threshold counts as failure.

\begin{proposition}[Uniform removal of the restrictions]\label{prop:removal}
There are constants \(q_*>0\) and \(n_*\) independent of the number of levels and both endpoint meshes such that, for \(n_{j_*}\ge n_*\),
\[
  \Prob(G_{j_*}^c)\le \exp\!\left(-q_* n_{j_*}^\xi\right).
\]
This event includes failure at any tested level. The constants may depend on the physical data, the aspect ratio, the grouping ratio and the two cutoff coefficients.
\end{proposition}

\subsection{Geometry and reflection positivity}\label{geometry-and-reflection-positivity}

\paragraph{The exact law.}\label{sec:reflection-law}
Reflect in a coordinate vertex plane and its opposite. Denote the reflection by \(\theta\), with inversion on reversed links. For every bounded measurable function \(f\) of the links in one closed half, including the links in its two boundary planes,
\begin{equation}\label{eq:reflection}
 \E\big[\overline{f(U)}f(\theta U)\big]\ \ge\ 0 .
\end{equation}
Indeed, in the time direction the two half products of slab kernels agree upon reflection, by symmetry and simultaneous gauge invariance. Integrating the interiors, with the two boundary slices fixed, gives the squared modulus of one half integral times a positive measure on the boundary.

\paragraph{Splitting a slab for spatial reflection.}\label{sec:split-reflection}
Let \(P_u\) and \(S_u\) denote the free and interacting semigroups at this fixed spacing and write \(V\) for the potential. Put \(D_u=e^{-uV}P_u\). For a slab of time \(t>0\) use the kernel of \(D_{t/(2m)}^m\) composed with its transpose. Every magnetic plaquette belongs to one closed half, as does each free single-link kernel. Inversion of a normal link preserves the latter kernel when both endpoints are inverted. Split weights in the boundary planes into equal square roots. Integration over an intermediate configuration preserves the reflected product representation. Indeed, keep its boundary links as common integration variables and integrate the two interiors separately. This applies successively at each step, also to the transposed half. Substitution of the gauged final slice respects the same reflection. Hence the approximating weights give nonnegative Gram matrices for any finite family of half-space events.

Here is the limit argument, which will also be useful for the initial moment. On a finite sum \(f\) of free eigenfunctions, differentiate
\[
   e^{(v-u)V(X)}\big(S_v P_{u-v}f\big)(X),\qquad 0\le v\le u .
\]
The free generators cancel. The absolute derivative is at most
\(\|f\|_\infty(S_v|V(X)-V(\cdot)|)(X)\).
The rows \(|V(X)-V(\cdot)|\) form a compact set of continuous functions and vanish at their respective starting points. Strong continuity and contraction give a bound \(o(1)\|f\|_\infty\), uniform in \(X\) and \(v\le u\) as \(u\downarrow0\). Density gives \(\|S_u-D_u\|_{\infty\to\infty}=o(u)\). Telescoping now gives convergence of the half-slab operators in this norm.

To pass to kernels, write the composition as the integral of two half-slab rows. Replace one row at a time by its limit. In each difference the other row is an admissible continuous test, bounded uniformly in \(m\) by the supremum of the free half-slab kernel or of the exact half-slab kernel. This gives uniform convergence to the exact kernel. Divide every approximating weight by the same positive \(Z_h\) in \eqref{eq:slab-law}. The entries of each Gram matrix converge by domination by the product of free kernels. Positivity passes to the limit, first for linear combinations of indicators and then by bounded approximation for all bounded measurable \(f\). This proves \eqref{eq:reflection}.

\paragraph{Even numbers of tiles.}\label{sec:even-tiles}
Tile the torus by closed rectangular boxes with integer sides and even counts in all three directions. Copy functions of the links of a reference tile to tile \(D\) by alternating reflections in each coordinate, writing \(\theta_D f\) for the copy. If \(R\) is the number of tiles and \(f_D\) are nonnegative bounded measurable functions on the reference tile, then
\begin{equation}\label{eq:chessboard}
 \E\prod_D \theta_D f_D
   \le \prod_D \left(\E\prod_C \theta_C f_D\right)^{1/R}.
\end{equation}
To see this, give each label \(f\) the positive weight \(w_f=\varepsilon+\E\prod_C\theta_C f\). Among all assignments of the finite set of labels to the tiles, maximize the left side raised to \(R\) and divided by \(\prod_D w_{f_D}\). Among maximizers minimize the number of shared faces with different labels on the two sides.

If there is such a face, cut in its plane and the opposite plane. Copy first one half of the labeling and then the other by reflection. The two new weight products multiply to the square of the old one. By Cauchy--Schwarz for \eqref{eq:reflection}, both new assignments also maximize the ratio. Their mean number of disagreements equals the previous number less all disagreements across the cuts. This contradicts minimality. A constant assignment has ratio at most one. Letting \(\varepsilon\downarrow0\) proves \eqref{eq:chessboard}, even if some constant assignments have expectation zero. In particular, no power-of-two hypothesis on a tile count has entered.

\paragraph{Which links does a tile see?}\label{sec:tile-dependence}
Under a reflection through retained vertices the sign of one offset in \eqref{eq:B} changes. Its weight and the order of the coordinate paths remain unchanged. For a reversed edge the word becomes the inverse of the reflected word. Normalization commutes with quaternionic conjugation, and the straight fallback also transforms correctly. This proves covariance at every depth, including singular averages.

After \(l\) halvings the links needed for one coarse link lie in the box of its straight span enlarged in each direction by at most \(1+2+\cdots+2^{l-1}=2^l-1\) fine units. Indeed each further application adds one layer of the previous lattice. The corresponding enlargement for a plaquette is strictly less than one unit of its own lattice. This leaves room to reflect a tile test without using links outside the tile.

\subsection{Regular action bound and first failures}\label{regular-action-bound-and-first-failures}

\paragraph{Cost of a fixed number of blockings.}\label{sec:blocking-cost}
There is a deterministic estimate valid on every field,
\begin{equation}\tag{R1}\label{eq:R1}
 W(V_j)\le C_s W(V_{j-1}) .
\end{equation}
Here is a direct proof including the singular case. Use the chord \(\|g-1\|=(2q(g))^{1/2}\) and work on the cover. For one dyadic step the four output links around \(z\) use only input links based within sup distance five of \(2z\). Let \(D\) be the largest input plaquette chord there. Take the coordinate tree rooted at \(2z\). Moving one edge past the two other coordinate segments of the tree path requires at most ten elementary squares. Backtracking cancels, so in this gauge each needed input link has chord at most \(10D\).

Each word in \eqref{eq:B} has at most eight factors. Its chord is at most \(80D\), by the product triangle inequality. The same bound holds for the displacement of the weighted average \(X\) from \(1\). When \(X\ne0\), the displacement of \(X/\|X\|\) is at most \(2\|X-1\|\), by the reverse triangle inequality. If \(X=0\), use the bound for the straight word itself. Thus the output plaquette chord is at most \(640D\). This argument requires a tree gauge only for estimating one plaquette at a time.

Square and bound the maximum by the local sum of squares. For each displacement in the box the map \(z\mapsto 2z+\text{displacement}\) is injective from the coarse torus into the fine one. The sum over \(z\) therefore has bounded overlap, also across the periodic seam. Iterating through at most \(\log_2 s\) halvings gives \eqref{eq:R1}.

\paragraph{Tile events.}\label{sec:tile-events}
In level-\(j\) units take closed cubes of side \(H=8\), with the eight offsets in \(\{0,4\}^3\). Let \(A_{j,D}\) be the event that some plaquette entirely contained in the inner cube \(D_{\rm in}\) has cost at least \(d_j\). The inner cube is \([2,6]^3\) relative to the corner. The margin proved in \secref{sec:tile-dependence} confines the dependence of the event to links of the corresponding closed fine cube.

Every plaquette is tested. In each coordinate the interval it spans has integral endpoints and length at most one. It fits into a translate of \([2,6]\) by a multiple of four. In a single tiling the inner cubes are disjoint. Let \(A_j\) denote the intersection of all tile events in a specified tiling, and put
\[
 R_j=\mathcal N_j/8^3,\qquad
 u_j=\max_{\text{eight offsets}}\Prob(A_j)^{1/R_j}.
\]
Each tiling consists of reflected copies of the test. Putting the label \(1\) on the other tiles in \eqref{eq:chessboard} shows that any \(k\) specified distinct tiles of that tiling fail together with probability at most \(u_j^k\).

\paragraph{A test with a gap in the history.}\label{sec:skipped-test}
Fix \(K=200\), so \(2^{K\xi}=16\). Set \(m=\max(0,j-K)\), and let \(B_m=G_m\) if \(m>0\), \(B_0=\Omega\). By \eqref{eq:R} for \(m>0\) and the unconditional estimate \eqref{eq:initial-moment} below for \(m=0\), there is a fixed \(\lambda>0\) such that
\[
 \E\left[{\bf1}_{B_m}e^{\lambda n_m W(V_m)}\right]
 \le e^{C\mathcal N_m\log(2+n_m)} .
\]
For \(m=0\) this also implies the bound with \(G_0\). On \(A_j\) there are \(R_j\) distinct expensive plaquettes. By \eqref{eq:R1},
\(d_jR_j\le W(V_j)\le C_s^K W(V_m)\), including when intervening tests fail. Hence for some fixed \(q_*>0\),
\begin{equation}\tag{R2}\label{eq:R2}
\begin{aligned}
 \Prob(A_j\cap B_m)
 &\le \exp\!\left[-\lambda n_m d_j R_j/C_s^K+
                       C\mathcal N_m\log(2+n_m)\right]\\
 &\le \exp(-4q_* n_j^\xi R_j).
\end{aligned}
\end{equation}
Indeed \(1\le n_m/n_j\le s^K\), \(\mathcal N_m/R_j\le 8^3s^{3K}\), and \(n_m d_j\ge c' n_j^\xi\). The power pays for the logarithm per tile once the smallest side count is sufficiently large. The gap of \(K\) scales in \eqref{eq:R2} is what will pay for the loss of eight tiles below.

\paragraph{One earlier failure.}\label{sec:mixed-tiles}
For \(i<j\), one tile \(D\) at level \(i\), and any choices of the two offsets, we claim
\begin{equation}\tag{R3}\label{eq:R3}
  \Prob(A_j\cap A_{i,D})\le u_j^{R_j-8}u_i .
\end{equation}
Group the level-\(j\) tiles into cubes of \(2\times2\times2\) tiles. Each count of these larger cubes is even. In level-\(j\) units the earlier tile has side \(8r_i/r_j<8\). In each coordinate one of the two choices of grouping, shifted by one tile, contains its whole interval in a single double interval. Thus all links on which \(A_{i,D}\) depends lie in one larger cube.

In this exceptional cube discard the eight level-\(j\) tests and keep the earlier test only. Label each other cube by the intersection of its eight level-\(j\) tests. The enlarged event bounds the left side of \eqref{eq:R3}. Apply \eqref{eq:chessboard} to these \(R_j/8\) cubes. Copying the ordinary label everywhere gives \(A_j\), so the ordinary factors together cost at most \(u_j^{R_j-8}\).

Copying the exceptional label gives \(R_j/8\) distinct earlier tile tests on \emph{one} level-\(i\) tiling. In fact each reflecting plane has coordinate a multiple of four in level-\(i\) units. Reflection preserves the corner class modulo eight for either earlier offset. The image tiles have positive side and lie in distinct larger cubes with disjoint interiors, so no two coincide, even modulo the periods. Covariance of the raw map identifies the events. The subset bound at level \(i\) now gives at most \(u_i^{R_j/8}\) for this copied event. Its \(8/R_j\)-th power is the remaining factor in \eqref{eq:R3}. Neither application uses a conditioned measure.

\paragraph{Closing the induction.}\label{sec:history-induction}
Put \(x_j=q_*n_j^\xi\) and \(M_j=\sum_{i=0}^j8R_i u_i\), with \(M_j=0\) for negative \(j\). Choose a maximizing tiling at level \(j\). Use \eqref{eq:R2} on \(B_m\) and cover \(B_m^c\) by earlier tile events, applying \eqref{eq:R3} to each before summing. This gives
\[
 u_j^{R_j}
 \le e^{-4x_jR_j}+u_j^{R_j-8}M_{j-K}.
\]
For \(j\le K\) the first term alone suffices. In particular the displayed recurrence holds also at \(j=K\).

Increase the lower bound on \(n_{j_*}\) so that \(x_j\ge1\), \(32R_j\le e^{x_j}\), and \(x_{j-1}\ge x_j+1\) for \(j>0\). This is possible since \(R_j=O(n_j^3)\) and \(n_{j-1}\ge2n_j\). We prove simultaneously
\[
 u_j\le e^{-2x_j},\qquad M_j\le\tfrac12 e^{-x_j}.
\]
By induction \(M_{j-K}\le \tfrac12 e^{-16x_j}\), since \(x_{j-K}\ge16x_j\) when \(j\ge K\). If \(u_j>e^{-2x_j}\), division by \(u_j^{R_j}\) yields \(1\le e^{-2x_jR_j}+1/2<1\). Thus the new contribution \(8R_j u_j\) is at most \(e^{-x_j}/4\). The previous sum \(M_{j-1}\) is also at most \(e^{-x_j}/4\), proving the induction from the empty sum.

Sum over the eight tilings at each level through the chosen endpoint. We obtain
\begin{equation}\tag{R4}\label{eq:R4}
 \Prob(G_{j_*}^c)\le M_{j_*}\le\tfrac12\exp\!\left(-q_* n_{j_*}^\xi\right).
\end{equation}
This proves Proposition~\ref{prop:removal} subject only to the initial estimate.

\subsection{The microscopic estimate for the KS measure}\label{microscopic-estimate-for-the-ks-measure}

There is a constant \(\lambda>0\), independent of the mesh, such that
\begin{equation}\label{eq:initial-moment}
 \E e^{\lambda n_0 W(V_0)}
 \le \exp\!\big(C\mathcal N_0\log(2+n_0)\big)
\end{equation}
without any plaquette restriction. The two ingredients are a pointwise estimate on one slab and a lower bound for the full partition function. In particular we do not need a lower bound on a conditional normalizer.

Write \(E=2n_0^2\) for the number of spatial links, \(t=ch\), \(W_s\) for the spatial plaquette sum on a slice, and
\[
 D(X,Y)=\sum_e q(X_e^{-1}Y_e).
\]
By the chord triangle inequality and two incidences per link,
\[
 D(X,Y)\le 2D(X,Z)+2D(Y,Z),\qquad
 W_s(X)\le2W_s(Z)+16D(X,Z).
\]
For the second bound, compare the products around each plaquette, square, and use Cauchy--Schwarz on the four displacements. The temporal plaquettes between adjacent slices contribute exactly \(D(U_m,v_m\cdot U_{m+1})\), including at the time seam.

\paragraph{A one-link estimate.}\label{sec:radial-moment}
On one link the free semigroup \(P_u\) has generator \(\mathcal L=-GC_e/2\). Put \(y=\frac12\Tr X\), \(q=1-y\). On polynomials in \(y\), \(\mathcal L=(G/8)((1-y^2)\partial_y^2-3y\partial_y)\). For integers \(k\ge1\),
\[
 \mathcal L q^k
   =\frac{Gk}{8}q^{k-1}\big[3y+(k-1)(1+y)\big]
   \le Gk^2 q^{k-1}.
\]
Starting at the identity and integrating the generator identity gives \(P_u q^k(I)\le k!(Gu)^k\) by induction. Product factorization and translation now give
\[
 \big(P_u e^{b D(X,\cdot)}\big)(X)\le 2^E
       \quad\text{if}\quad b\ge0,\quad bGu\le1/2 .
\]

\paragraph{The size of a free row.}\label{sec:free-row}
We need only a logarithmic cost per link. Put \(J=E\log(2+n_0)\). Then
\[
 \sup_{X,Y} P_{t/2}(X,Y)\le \exp(CJ).
\]
Indeed the free operator is a product over links. For a single link integrate out the second link of the free system with one spatial site. By the fixed-lattice estimates of \secref{exact-spacetime-representation} this two-link system has an integer \(d\) such that \(\sum_j(1+\lambda_j)^{-d}<\infty\) and \(\|\psi_j\|_\infty\le C(1+\lambda_j)^d\). The inequality
\[
 e^{-u\lambda}(1+\lambda)^{2d}
       \le e^u (3d)!\,u^{-3d}(1+\lambda)^{-d}
\]
bounds its kernel at \(u=t/2=cL/(2n_0)\) by \(C n_0^{3d}\). The other link is integrated with probability measure, so this bound holds for the marginal. Taking the product proves the claim with a constant independent of the number of links.

\paragraph{Suppression at the endpoints.}\label{sec:slab-suppression}
Choose \(\rho=h^{-1}\min\{c/(2G),1/(32Gc)\}\). Split the free kernel at \(t/2\). In the integral over \(Z\), use
\[
 2 e^{2\rho D(X,Y)}
 \le e^{8\rho D(X,Z)}+e^{8\rho D(Y,Z)} .
\]
In each term integrate the weighted half kernel by the one-link estimate and bound the other half by its supremum. Since the potential is nonnegative, this gives
\[
 K_h(t;X,Y)\le P_t(X,Y)
 \le \exp(CJ) e^{-2\rho D(X,Y)} .
\]

For spatial suppression split the interacting kernel at \(t/2\) and bound its second half by the same free supremum. Set \(V=4W_s/(Gh^2)\) and \(u=t/2\). By convexity of the exponential applied to the \(m\) magnetic factors along the successive free steps,
\[
 (D_{u/m}^m 1)(X)
 \le \frac1m\sum_{i=0}^{m-1}\big(P_{iu/m}e^{-uV}\big)(X)
 \le 2^E e^{-2\rho W_s(X)}.
\]
Indeed \(4\rho\le (t/2)4/(Gh^2)\), and the comparison of spatial costs leaves a factor \(e^{32\rho D(X,Z)}\) at the sampled field \(Z\) with \(32\rho Gu\le1/2\). Passing to the limit as in \secref{geometry-and-reflection-positivity} gives the same bound for \(S_u1\). Combining the two estimates, according as \(W_s(X)\) or \(D(X,Y)\) is larger, gives
\begin{equation}\label{eq:joint-suppression}
 K_h(t;X,Y)
 \le \exp(CJ) e^{-\rho(W_s(X)+D(X,Y))}.
\end{equation}

\paragraph{A nonnegative trial function for the normalization.}\label{sec:partition-floor}
Choose an integer \(k>\max\{2,32/(GL)\}\) and put \(m=kn_0\), so \(m\ge32/(Gh)\). Set \(b(X)=1-q(X)/2\) on one link and \(F(U)=\prod_e b(U_e)^m\). Differentiation by the same radial formula gives
\[
 \frac G2 C_e b^m
 =\frac{Gm}{16} b^{m-1}\big[3-(m+2)q\big]
 \le\frac{Gm}{16}(3-mq)b^m .
\]
The inequality holds even at \(b=0\). Summing over links supplies a negative term \(-Gm^2D(I,U)F/16\), which pays for \(V(U)F\) since \(W_s(U)\le16D(I,U)\). Thus \(H_hF\le A F\) for \(A=3GmE/16\). Positivity of the semigroup, applied to the derivative of \(e^{Au}e^{-uH_h}F\), gives \(e^{-uH_h}F\ge e^{-Au}F\).

The function \(F\) need not be gauge invariant. Use the invariant unit vector \(1\) and \(0\le F\le1\) to obtain
\[
 Z_h=\Tr_{\mathcal H_h^{\rm phys}}e^{-\beta H_h}
 \ge \|e^{-\beta H_h/2}1\|_2^2
 \ge e^{-\beta A}\|F\|_2^2 .
\]
Since \(F(I)=1\) and its total degree is at most \(mE\), the point evaluation bound in \secref{exact-spacetime-representation} gives
\[
 1\le (1+mE)^{4E}\|F\|_2^2.
\]
Thus \(\log Z_h\ge-C\mathcal N_0\log(2+n_0)\), since \(\beta A=O(\mathcal N_0)\).

Finally multiply \eqref{eq:joint-suppression} over the \(\beta/t\) slabs. The product of the decay factors is \(e^{-\rho W(V_0)}\) and \(\rho/n_0>0\) is independent of the mesh. Integrating against product probability Haar measure and using the lower bound for \(Z_h\) proves \eqref{eq:initial-moment} for \(\lambda\le\rho/n_0\). This completes the proof of Proposition~\ref{prop:removal}.

\section{A periodic gauge for the terminal field}\label{a-global-small-gauge-on-the-three-dimensional-su2-torus}

The reconstruction will start on a lattice of spacing \(S\), coarser than the lattice of comparison. We need logarithms of the links there, including the temporal links. An axial gauge based at one vertex could accumulate errors all the way across the torus. We use axial gauges on smaller cells and join them in three stages.

Write \(|u-v|\) for chordal distance on the unit quaternion sphere. It is bi-invariant and \(|u-1|^2=2q(u)\).

\begin{lemma}[Periodic gauge]\label{lem:global-gauge}
Suppose the three periods are at least \(n\ge1\) and every plaquette satisfies \(|U_p-1|\le\delta\), where \(\delta\ge0\). There is a periodic vertex gauge \(g\) with
\[
   \max_{xy}|g(x)U_{xy}g(y)^{-1}-1|
        \le C(\sqrt\delta+1/n).
\]
The constant is absolute. There is no condition on the winding holonomies.
\end{lemma}

\begin{proof}
Let \(\varepsilon=\sqrt\delta+1/n\). If \(\varepsilon>1/2\), use the diameter bound. Otherwise put
\[
 \ell=\lfloor1/\varepsilon\rfloor,\qquad
 2\le\ell\le n,\qquad \ell^2\delta\le1,\qquad 1/\ell\le2\varepsilon .
\]
On the cover, divide each coordinate into intervals of length \(\ell\), adding the remainder of a period to the last interval, and repeat periodically. Nonzero cell widths are between \(\ell\) and \(2\ell\). This convention also works for one interval in a period.

For each closed cell \(Q\), let \(T_Q(x)\) be the transporter from the lower corner to \(x\), in coordinate order. Commuting a last step to its position in that order uses at most \(4\ell\) plaquettes, since at most two later coordinates occur. The chordal error per exchange is at most \(\delta\). Thus for each edge in the cell,
\begin{equation}\tag{U1}\label{eq:U1}
 |T_Q(x)U_{xy}T_Q(y)^{-1}-1|\le4/\ell.
\end{equation}
In particular, if \(f=gT_Q^{-1}\) in this cell, the difference between \(|f(x)-f(y)|\) and the transformed link error in gauge \(g\) is at most \(4/\ell\).

\paragraph{Extending boundary values.}\label{sec:boundary-extension}
For \(k=1,2,3\), suppose a map from the boundary vertices of a \(k\)-cell to \(S^3\) has error at most \(A/\ell\) on adjacent boundary vertices. It extends to the cell with neighbor differences at most \(C(A)/\ell\). We prove this directly for the grid.

In the maximum distance on sites, the boundary data are \(B/\ell\)-Lipschitz with \(B=6A+2\). Indeed two vertices on the same face can be joined there by a coordinate path of length at most three times their distance. For intersecting faces choose an intermediate vertex on their intersection by changing one coordinate of the first vertex to the corresponding coordinate of the second. Neither of the two distances increases. Opposite faces are at least \(\ell\) apart, and the target has diameter two. This last case suffices for an interval.

There is a point \(p\in S^3\) at distance at least \(1/(8m)\) from the entire image for some \(m\) depending only on \(B\). To see this, put \(K=(\lceil16B\rceil+1)m\) and take \(m\) so large that \(6(K+1)^2<m^3\). Bin the at most two free coordinates on each face in intervals of length \(2\ell/K\), allowing the far endpoint its own bin. There are at most \(6(K+1)^2\) pieces, each with image diameter at most \(2B/K\le1/(8m)\). Now take the \(m^3\) unit quaternions with positive real part and imaginary coordinates
\[
   (j_1,j_2,j_3)/(2m),\qquad 0\le j_i<m,\quad j_i\in\mathbb Z .
\]
Two distinct points are at least \(1/(2m)\) apart. At most one of them can be within \(1/(8m)\) of the image of any one piece. A remaining point gives the required \(p\).

For \(\iota(v)=v/|v|^2\), the chart \(u\mapsto\iota(p-u)\) takes the boundary data into the plane \(p\cdot z=1/2\). The identity
\[
 |\iota(v)-\iota(w)|=\frac{|v-w|}{|v||w|}
\]
bounds its Lipschitz constant on these data. Extend the four real coordinates to the cell by the Lipschitz extension formula \(\inf_y(f_j(y)+D\,|x-y|_\infty)\), using the boundary vertices \(y\), chart coordinates \(f_j\) and their common Lipschitz bound \(D\). Project onto the plane and use \(z\mapsto p-\iota(z)\) to return to the sphere. Every point of the plane has norm at least \(1/2\), so the return map has bounded Lipschitz constant. The composed map preserves the boundary values and gives the claimed extension.

\paragraph{Filling the torus.}\label{sec:periodic-fill}
Start with \(g=1\) at the coarse vertices. Fill the edges, then the faces, then the three-dimensional cells. If the current boundary link errors are at most \(A/\ell\), the values of \(gT_Q^{-1}\) on the boundary have neighbor differences at most \((A+4)/\ell\). Extend them as above and multiply on the right by \(T_Q\). By \eqref{eq:U1} the new link errors are at most \((C(A+4)+4)/\ell\). For the first stage the hypothesis on boundary links is empty.

Use the same extension for every periodic translate of a cell with its given data. A vertex is first assigned in the relative interior of its least cell and keeps that value at every later stage. Since successive cuts are at least two units apart, each fine edge lies in the least closed cell of one endpoint. Its estimate is therefore preserved as well. This construction on the cover gives a periodic gauge. Three applications of the extension bound and \(1/\ell\le2\varepsilon\) prove the lemma.
\end{proof}

\paragraph{One measurable choice.}\label{sec:gauge-selection}
Return to the physical grids in units \(L=1\). At level \(i\) the periods are \(N_0 2^i,N_0 2^i,T_0 2^i\), with \(T_0\ge1\), and \(S=1/(N_0 2^i)\). The terminal restriction is \(q(U_p)<\alpha S^{49/50}\). Lemma~\ref{lem:global-gauge} bounds each transformed chord by \(C S^{49/200}\), since we take two square roots and \(1/n\le N_0 S\) for the least period \(n\).

Increase \(C\) by one and impose this bound strictly. It holds on a nonempty open set of gauges for each retained configuration. From a fixed countable dense sequence in the finite product of vertex groups choose the first qualifying gauge, using a fixed default off the retained set. Each test is Borel by continuity on finitely many links. This makes the choice measurable without requiring any regularity of the intermediate extensions.

For sufficiently small \(S\) all the transformed links are in the logarithm chart. Use the three half-angle coordinates from \secref{sec:hamiltonian}, up to the signed permutation described in \secref{spatial-flow-observable}. Write \(S A_S(e)\) for their logarithm on edge \(e=xy\). Then
\begin{equation}\label{eq:initial-connection}
 \exp(S A_S(e))=g(x)U_e g(y)^{-1},\qquad
 \|A_S\|_\infty\le C S^{-4/5}.
\end{equation}
Indeed the logarithms are bounded by \(C S^{49/200}\le C S^{1/5}\). This is one measurable initial connection on the whole retained grid, independent of the finer cutoff.

\section{Transferring fluctuation estimates to a spatial slice}\label{transferring-fluctuation-estimates-to-a-spatial-slice}

A pointwise estimate of the error in a linear Gaussian reconstruction is too expensive at low spatial frequencies. We keep the quadratic term. Color symmetry removes its diagonal in the independent normal coordinates, and spatial averaging then gains a power of the ratio of lengths. Both estimates will be made on the full product of normal laws. We transfer their consequence for the observable to conditional histories at the end of this section.

\subsection{The estimates used by the flow}\label{a-conditional-reconstruction-lemma}

Use lengths in units of \(L\), and put \(\rho=GL\), so the coupling at mesh \(r\) is \(\rho r\). Consider the grouped history from \(h\) up to \(S\) in Section~4, with a comparison mesh \(b\) between them and only full steps from \(b\) to \(S\). Read the history backwards, from \(S\) down to \(h\). In the frames constructed below write the links at each mesh as \(\exp(r A_r)\). For now impose the initial bound \eqref{eq:initial-connection} and the step errors in \eqref{eq:T3} below. The quantitative estimates will hold simultaneously for every choice of fields satisfying these bounds with fixed constants.

Take just the two spatial directions at time zero. We use the supremum of the absolute scalar components. Write \(P_r(u)=\exp(u\Delta_r)\) for spatial lattice heat evolution with mesh denominator \(r^2\), \(L_r(u)=P_r(u)A_r\), and \(\nabla_r\) for any signed first difference divided by \(r\). Put
\[
 U=\sqrt{u+r^2},\qquad V=\sqrt{v+r^2}.
\]
Let \(Q_r\) be the quadratic part of the gauge-adjusted Wilson equation in Section~9. The property used here is that each entry is a fixed finite sum of products of a shifted scalar field and a shifted signed first difference, of distinct colors, with uniformly bounded coefficient sum.

\begin{proposition}[Heat estimates on a common normal event]\label{prop:slice}
Suppose \(h\le b\le S\), \(b\le S^3\) and \(S\) is sufficiently small. Outside a measurable set in the independent normals of probability at most \(C\exp(-S^{-1/200})\), the following estimates hold for the fields just described, with \(M=C_* S^{-12/5}\ge1\). For \(r=h,b\) and \(0\le u,v\le1\),
\begin{equation}\tag{T1}\label{eq:T1}
 \begin{aligned}
 \|\nabla_r^j L_r(u)\|_\infty&\le M U^{-0.51-j},\qquad j=0,1,\\
 \|P_r(v)Q_r(L_r(u))\|_\infty
 &\le M^2\left[ U^{-2.06}\min(1,(U/V)^{2/5})+U^{-1.64}\right].
 \end{aligned}
\end{equation}
With \(I_b\) sampling at the aligned sites on mesh \(b\),
\begin{equation}\tag{T2}\label{eq:T2}
 \|L_b(b^{1/10})-I_b L_h(b^{1/10})\|_\infty
 \le M b^{149/1000}.
\end{equation}
The constants are independent of the depth below \(b\).
\end{proposition}

\subsection{Reconstruction to second order}\label{proof-of-the-reconstruction-lemma}

\paragraph{Choosing compatible linear interpolations.}\label{sec:slice-gauge}
For \(r\le R\) in the history write \(T_{r,R}\) for the composing Gaussian lift in connection units, thus \(R/r\) times the angular lift of Section~4. It preserves constant fields. Its rows and the rows of \(R\nabla_r T_{r,R}\) have bounded absolute sums with weight \(e^{\eta d}\), where \(d\) is distance in parent cells of mesh \(R\). These statements hold for the entire ratio by \eqref{eq:G3} and \eqref{eq:G4}, including on the periodic grid by summing the lifts of each entry. The equal-mesh map is the identity.

For one step \(R\to r\) put \(B=R A_R\). First use the inverse quadratic change and the constraint solution of Section~4. Restore the reference field, insert the identity on the internal tree links and take absolute logarithms. The first derivative in \(B\) at zero equals
\[
 (r/R)T_{r,R}B+\nabla_{\rm lat} g(B)
\]
where \(\nabla_{\rm lat}\) is the forward difference without a mesh divisor. Indeed the lift to the raw constraint differs from the centered lift by the gradient correcting the connectors, followed by the gradient setting the tree to zero. The potential \(g\) is obtained by adding these corrections using paths inside one step. It is periodic and has exponentially summable rows since these paths give a finite stencil on the Gaussian lift. Make the further gauge change \(\exp(g(B))\). In the logarithm of a link the first variation of \(\exp(a)\exp(v)\exp(-d)\) is \(a+v-d\). This cancels the gradient and gives the composing linear part. Write \(\Psi_r(B,w)\) for the resulting link logarithms.

\paragraph{Uniform Taylor estimate.}\label{sec:slice-taylor}
We need the expansion of \(\Psi_r\) in both variables near zero. There are a linear noise map \(K_r\) and a symmetric bilinear map \(H_r\), determined before any draws, with the following property. For \(p=(B,w)\), proposed noise \(y\) and proposed joint input \(q\), on a fixed small ball,
\begin{equation}\label{eq:slice-substitution}
\begin{aligned}
 &\left\|\Psi_r(p)-(r/R)T_{r,R}B-K_r y-\tfrac12 H_r(q,q)\right\|_\infty\\
 &\qquad\le C\bigl[e^{-\eta/r}+\|p\|^3+\|w-y\|
                       +\|p-q\|(\|p\|+\|q\|)\bigr].
\end{aligned}
\end{equation}
The norms of the arguments are maximum norms. For each output row, the absolute sums of the coefficients of \(K_r,H_r\) with weight \(e^{\theta D}\) are uniformly bounded for a fixed \(\theta>0\), where \(D\) is the maximum distance of an input from the parent in units of \(R\).

Here are the details behind the finite-period error. On a rectangular torus with parent periods \(N,N,T\), use a cube of side \(2NT\) centered separately at each parent. Read the periodic background and the fluctuation there, retaining the fine offset of each noise coordinate within its cell. The sides are multiples of both periods. The derivative in the background is therefore exactly the periodic Gaussian lift with the tree correction above. For the other coefficients use the derivatives of these centered approximations. They need not be identified with derivatives on a different torus.

The comparison of the inverse map on boxes in \secref{sec:matching-boxes} bounds the error of the reconstructed values by an exponential in the negative of the smaller parent period, giving the first term in \eqref{eq:slice-substitution}. On cubes the argument of \secref{sec:flat-weight} applies with a small varying displacement as well as a varying background. The differentiated implicit equations give subexponential bounds on the derivatives. Comparing successive cubes and taking difference quotients gives uniform bounds through third order on a smaller ball. To see the row decay, replace the inputs outside distance \(D\) by zero. The central value changes by \(Ce^{-\eta D}\) for boxes fitting inside the periods. Interpolation gives exponential decay of the first two derivatives of the difference. For the coefficient at a particular far input one can use the centered approximating cube, taking a fixed fraction of the distance to that input. The number of one- and two-input entries at each distance is polynomial, leaving an exponential weight. Repetition of an input by periodic copying can only decrease its distance. The linear gauge correction and the Hessian of the three-factor link product preserve these bounds by the product rule. Taylor's formula, followed by subtraction of the proposed linear and quadratic terms, proves \eqref{eq:slice-substitution}.

\paragraph{Propagation of the errors.}\label{sec:slice-errors}
At each step use an independent vector \(\xi_r\) of standard normals and put \(y_r=\sqrt{\rho r}\,\xi_r\). Define
\[
 Z_S=0,\qquad Z_r=T_{r,R}Z_R+r^{-1}K_r y_r,\qquad
 q_r=(RZ_R,y_r),\qquad J_r=(2r)^{-1}H_r(q_r,q_r).
\]
Write \(e_r=A_r-T_{r,R}A_R-r^{-1}K_r y_r-J_r\). By composition, at every level \(t\),
\begin{equation}\tag{T3}\label{eq:T3}
 \begin{aligned}
 A_t-Z_t&=T_{t,S} A_S+\sum_{t\le r<S}T_{t,r}(J_r+e_r),\\
 \|e_r\|_\infty&\le C S^{-12/5}r^{47/100}.
 \end{aligned}
\end{equation}
The first line is an identity. We prove the bound for every sequence of matched draws satisfying \eqref{eq:sharp-draw} and \(\|\xi_r\|_\infty<r^{-1/200}\) at the completed steps.

For this induction put \(U_0=S^{-1/200}\), \(X=r^{-1/200}\) and \(Y=R^{-1/200}\), so \(U_0\le Y\le2^{-1/200}X\). Direct interpolation and a geometric sum bound \(Z_r\), also after propagation to any finer level, by \(C X^{101}\). We maintain, for every \(t\le r\),
\[
 \|T_{t,r}(A_r-Z_r)\|_\infty+U_0^{161}/X
 \le B_0(U_0^{160}+X^3).
\]
This holds at \(S\) by \eqref{eq:initial-connection}. At the next step the bound at \(R\) gives small link angles, so the draw is available. With \(p=(R A_R,w)\), \eqref{eq:sharp-draw} gives
\[
 \|p\|+\|q_r\|\le C r(U_0^{160}+X^{101}),\qquad
 \|p-q_r\|\le C r(U_0^{160}+X^3),\qquad
 r^{-1}\|w-y_r\|\le C U_0^{160}/X^{98}.
\]
All arguments are in the fixed ball when \(S\) is sufficiently small. First set the proposed quadratic argument to zero in \eqref{eq:slice-substitution}. After division by \(r\) the cost beyond the linear terms, including any further direct propagation, is at most \(C(U_0^{160}/X+X^2)\). This follows by squaring the first bound and using \(r=X^{-200}\), \(X\ge U_0\). The increase \(X^3-Y^3\) pays for the \(X^2\) term. The decrease \(U_0^{161}(1/Y-1/X)\) pays for the other term. Fix \(B_0\) at the initial step and then take \(U_0\) sufficiently large. This proves the induction without iteration of a one-step operator norm.

Now use \(q=q_r\) in \eqref{eq:slice-substitution}. After division by \(r\), the cubic and mixed terms are at most
\[
 C\left[r^2(U_0^{160}+X^{101})^3+
 r(U_0^{160}+X^3)(U_0^{160}+X^{101})\right]
 \le C' U_0^{480} X^{-94}.
\]
The noise and finite-period errors satisfy the same bound. This gives exactly the second line of \eqref{eq:T3}. The reasoning applies up to any completed step, an important point when we transfer estimates back to conditional histories.

\subsection{Averaging on the spatial plane}\label{sec:slice-average}

We prove Proposition~\ref{prop:slice} using the coefficients in the independent normals, including the coordinates at all time slices. Write \(t\) for the mesh of the selected spatial plane. A coefficient matrix has one row for each spatial site and one column for each normal coordinate, or each ordered pair of coordinates in the quadratic case. For a row indexed by pairs we use the Euclidean norm of all entries, equivalently the Frobenius norm.

\paragraph{Moments without a dimension factor.}\label{sec:slice-moments}
All the linear maps above commute with simultaneous color half turns. The same covariance holds for the bilinear map \(H_r\), by the local rotations of the charts and the gauge correction. These are derivatives at zero. Equivariance holds there even if the size of the neighborhood in the noise variable depends on the background. Indeed first differentiate in the noise variables at zero noise for each fixed background, then differentiate in the background. On two inputs of the same color a half turn changes the two signs together. The output of the bilinear map would therefore be fixed by all three half turns and must vanish. In particular the quadratic field has zero diagonal in the independent normals. A product of distinct colors of the linear field also has zero diagonal since a linear coefficient preserves the input color. These facts persist under spatial differences, shifts and heat averages.

If \(\xi\) is the full normal vector and \(D\) is a real matrix with zero diagonal, Gaussian integration by parts gives, for positive integers \(m\),
\[
 \E|a\cdot\xi|^{2m}\le(2m\|a\|_2^2)^m,\qquad
 \E|\xi^*D\xi|^{2m}\le(32m^2\|D\|_{\rm F}^2)^m .
\]
For the first inequality remove one linear factor, picking up \((2m-1)\|a\|_2^2\), and iterate. For the second put \(F=\xi^*D\xi\), \(B=\E F^{2m}\). Differentiating one coordinate of the first factor gives
\[
 B=(2m-1)\sum_i\E\left[(D\xi)_i((D+D^*)\xi)_i F^{2m-2}\right].
\]
The term from differentiating \((D\xi)_i\) vanishes. For \(d>0\) the linear bound gives
\[
 d\,\E[(a\cdot\xi)^2 F^{2m-2}]
 \le 2m\|a\|_2^2(B+d^m).
\]
Indeed use \(x^{m-1}y\le x^m+y^m\) with \(x=F^2\), \(y=d(a\cdot\xi)^2/(2m\|a\|_2^2)\), treating a zero row separately. Bounding cross terms by squares and summing rows and columns gives
\(d B\le16 m^2\|D\|_{\rm F}^2(B+d^m)\).
Take \(d=32m^2\|D\|_{\rm F}^2\) when \(D\ne0\). In either the linear or the quadratic estimate a coefficient norm \(C\) thus gives \(L^{2m}\) norm at most \(6m C\).

\paragraph{Rows and spatial columns.}\label{sec:spatial-columns}
Consider a shell at spacing \(p\) propagated to \(t\le p\). For each of the following matrices the absolute row sums are bounded by \(C_0\), and the absolute column sums on the plane by \(C_0(p/t)^2\), with constants in \(C_0\) enlarged for the fixed grouping.
\begin{itemize}
 \item For the part of \(Z_t\) linear in \(\xi_p\), use \(C_0=C p^{-1/2}\).
 \item For the part of \(T_{t,r}J_r\) bilinear in \(\xi_p,\xi_q\), \(p,q\ge r\ge t\), use \(C_0=C r/\sqrt{pq}\).
\end{itemize}
The row bounds follow by insertion in the Taylor maps, since an input from spacing \(p\) to \(q_r\) costs \(C r/\sqrt p\), including \(p=r\). For the column bound, dominate each fixed input column by a nonnegative function of the two spatial indices alone, uniform in time and the output label. The exponential kernel at a parent bounds its spatial sum by a constant times the row bound in parent units. Copying a parent envelope to all its children preserves the spatial sum multiplied by mesh squared. Convolution by a decaying kernel multiplies that sum by at most a constant by summation over spatial offsets. Thus the first shell has spatial sum times \(t^2\) at most \(C_0 p^2\), including the fixed factor for the parent of \(p\). For the quadratic term keep this envelope on the first input and use the uniform bound on the other. Only the one-step quadratic map and direct propagations occur, so no constant is iterated over the depth.

\paragraph{Spatial heat matrices.}\label{sec:slice-heat-kernel}
For any required word of \(j\) signed physical differences applied to \(P_t(u)\), both absolute row and column sums are at most \(H=C_j U^{-j}\) and each entry is at most \(H(t/U)^2\), \(U=\sqrt{u+t^2}\), \(0\le u\le1\). To prove the row bound, factor the heat operator into the four commuting directed walks
\[
 \exp(\lambda(T-I))=e^{-\lambda}\sum_{n\ge0}\frac{\lambda^n}{n!}T^n,\qquad
 \lambda=u/t^2 ,
\]
with \(T\) a unit shift. Each factor is a contraction. For \(\lambda>0\) the absolute sum of the differences of successive weights including the initial jump is at most \(\E|N-\lambda|/\lambda\le1/\sqrt\lambda\) for a Poisson variable of mean \(\lambda\). Use also the bound two, including at zero. After division by \(t\) this gives \(C/U\). Split the time among the differences for the higher orders. Translation gives the column bound.

For a column, bound a value on a cyclic row by the average absolute value plus the sum of absolute increments. Repeat in the other direction. This bounds the maximum by \(t^2\) times the sum of the column norms for the original kernel, the two first differences and the mixed difference, giving the asserted entry estimate. A time derivative inserts a Laplacian and thus costs two differences.

\paragraph{The gain from averaging.}\label{sec:slice-gain}
Compose a matrix with the row and column bounds of \secref{sec:spatial-columns} with a heat matrix on the left. Bound one entry either by the row estimate or by multiplying the heat entry bound by the inner column sum. The resulting absolute row sum and maximum entry are at most \(H C_0\) and \(H C_0\min(1,p/U)^2\). The sum of squares is bounded by their product, so
\begin{equation}\label{eq:slice-row}
 \|\text{averaged row}\|_2\le H C_0\min(1,p/U).
\end{equation}
Let \(a_p=p^{-1/2}\min(1,p/U)\). The spacings are separated by factors of at least two. Summing on the two sides of \(U\) gives \(\sum_p a_p\le C U^{-1/2}\), and \(\sum_{p<P}a_p\le C\sqrt P/U\). For the quadratic terms at a fixed \(r\),
\[
 r\sum_{p,q\ge r}a_p q^{-1/2}
 \le C\sqrt r\min(U^{-1/2},r^{-1/2})
 \le C(r/U)^\eta,\qquad 0<\eta\le1/2 .
\]
Summing over \(r<P\) gives a coefficient bound \(C_\eta H(P/U)^\eta\). Here \(P\) is a retained mesh, possibly \(S\). Both inputs of a quadratic term may be coarser than \(P\).

We also need a heat average at length \(V\) of a product of two shifted, already averaged Gaussian fields. Let \(H,G'\) bound the inner kernels at length \(U\), and \(B'\) the outer kernel. At each site take the ordered tensor product of the two coefficient rows. Before the outer average its maximum entry is at most
\[
 C\,\frac{H G'}{\sqrt{pq}}\min(1,p/U)^2\min(1,q/U)^2 .
\]
For a second estimate after outer averaging, replace the maximum entry of the first row by its column sum times \((t/V)^2\) and keep the second maximum. The first column sum is bounded by \(C H p^{-1/2}(p/t)^2\). Taking the better estimate, including the outer cost \(B'\), and using the row sum as in \eqref{eq:slice-row} gives a coefficient norm at most
\[
 C B'H G'\, a_p a_q \min(1,\max(U,p)/V).
\]
Since \(\sum_p a_p p^{2/5}\le C U^{-1/10}\) by splitting at \(U\), the full norm is bounded by
\begin{equation}\label{eq:slice-product}
 C B'H G' U^{-1}\min(1,(U/V)^{2/5}).
\end{equation}
This calculation uses neither spatial independence nor a bound on the number of time slices.

\subsection{All sites and all heat times}\label{sec:slice-maxima}

\paragraph{Maximal estimates.}\label{sec:space-time-maximum}
The remaining issue is uniformity as the mesh of the spatial slice tends to zero. A union bound over all its vertices would depend on the finest cutoff. We instead telescope in space and integrate in heat time.

Let \(k=2m\), \(m\ge300\). If the pointwise \(k\)-th absolute moments of \(f\), \(U\nabla_1 f\), \(U\nabla_2 f\), \(U^2\nabla_1\nabla_2 f\) are at most \(B\), then
\[
 \E\|f\|_\infty^k\le ((2+2k)/U)^2 B\qquad(0<U\le2).
\]
Indeed on each periodic line use the average of \(|f|^k\) and the sum of its absolute increments. Bound the increments by \(k\) times the increment of \(f\) in absolute value times the larger endpoint value of \(|f|^{k-1}\), and split the product into \(k\)-th powers with the indicated scale. Repeating in the second direction gives the mixed difference and the second factor.

For differentiable paths \(f(u)\) use \(U=\sqrt{u+t^2}\). Suppose the \(k\)-th moments of the maxima over the indices of \(U^a |f|\) and \(U^{a+2}|\partial_u f|\) are at most \(B U^2\) at each \(u\), where \(0\le a\le4\). The moment of the maximum of \(U^a|f|\) also over \(0\le u\le1\) is at most \((4+4k)B\). Apply the fundamental theorem of calculus to the weighted \(k\)-th power on each path, majorizing the derivative by the two maxima to that power times \(Ck/U^2\). The factor \(U^2\) in the hypotheses cancels the denominator. The functions used here are continuous on compact sets of times, with finitely many spatial sites, so the maxima are measurable.

For a one-time bound at scale \(U\), two extra spatial differences and one time derivative cost only their displayed powers. A factor \(U^{0.01}\) in the weight suffices to pay for both maxima since \(0.01 k\ge6\). Applying the moment estimates and Markov's inequality, with constants enlarged, gives the following bounds outside sets of probability \(C e^{-m}\), for \(j=0,1\) and all \(0\le u\le1\). Each row gives the sup norm after \(\nabla_t^j P_t(u)\).
\[
\begin{array}{ll}
 Z_t & C m U^{-0.51-j}\\
 \text{linear contributions from }p<P & C m\sqrt P\, U^{-1.01-j}\\
 \text{quadratic contributions from }r<P &
          C_\eta m P^\eta U^{-\eta-0.01-j}\quad(0<\eta\le1/2).
\end{array}
\]
We use only \(\eta=1/50,1/2\), and only the full sum and a single retained level per comparison.

\paragraph{The quadratic stencil.}\label{sec:slice-bracket}
For the product of two linear Gaussian fields of distinct colors, with one first difference in all, \eqref{eq:slice-product} gives the coefficient bound
\(C U^{-2}\min(1,(U/V)^{2/5})\).
Use the spatial maximum at scale \(V\) and one time derivative in each variable, including the mixed derivative. Differentiation in \(u\) costs \(C U^{-2}\) by the product rule and the heat bounds on the inner kernels. Differentiation in \(v\) costs \(C V^{-2}\) on the outer kernel. For the maxima take the weight \(U^{1.66}V^{0.4}\). The remaining factor has
\[
 \left[U^{0.06}\min(1,(V/U)^{0.4})\right]^k
 \le 2^k U^2 V^4 .
\]
This follows by separating \(V\ge U\) and \(V<U\), using \(U\le2\). The spatial maximum uses \(V^2\). Taking the two time maxima successively uses \(U^2 V^2\). This gives the branch with gain \((U/V)^{2/5}\). For the other branch use heat contraction and the two single-field bounds. Thus for any one such product the uniform bound after the outer heat evolution is
\[
 C(m+m^2) U^{-2.06}\min(1,(U/V)^{2/5})
\]
with exceptional probability at most \(C e^{-m}\).

\begin{proof}[Proof of \eqref{eq:T1}]
Use \(m=300+\lceil S^{-1/200}\rceil\). By \eqref{eq:T3} the contribution outside the linear Gaussian field, after \(j=0,1\) differences and heat evolution, is at most
\[
 C\left(m S^{1/50}+ S^{-4/5}+S^{-12/5} S^{47/100}\right)
 U^{-0.03-j}.
\]
Indeed use the quadratic bound with \(P=S,\ \eta=1/50\), the initial bound, and a geometric sum for the errors. All estimates apply to every choice of initial field and errors with the stated size. This proves the linear assertions after enlarging \(C_*\). In a stencil product subtract the product of the two linear Gaussian parts. Each remaining term has one factor with the improved exponent \(0.03\), and there is one difference in total. By heat contraction the cost is at most \(C S^{-24/5}U^{-1.54}\), covered by the second term of \eqref{eq:T1} since \(U\le2\). Apply the two-time estimate to the Gaussian product. Summing the bounded coefficients and taking the union of the finitely many exceptional events proves \eqref{eq:T1} on both meshes.
\end{proof}

\subsection{The common heat time}\label{sec:common-heat-time}

\paragraph{Comparing two heat operators.}\label{sec:sampled-heat}
For a scalar field \(f\) at \(h\), suppose all its signed first differences have sup norm at most \(D\). Then for any integral mesh ratio \(b/h\) and \(t\ge0\),
\begin{equation}\label{eq:sampled-heat}
 \|I_b P_h(t) f-P_b(t)I_b f\|_\infty\le C bD .
\end{equation}
Differentiate \(P_b(t-u) I_b P_h(u) f\) in \(u\). The difference of the two generators on the heated field is bounded by both \(C D/U\) and \(C D b^2/U^3\), with \(U=\sqrt{u+h^2}\). For the first bound, a centered coarse second difference of sampled values is the triangular average of the corresponding fine second differences. Each is bounded by \(C D/U\) by the one-difference heat estimate. For the second, pair the opposite translations in the triangular average. Their centered difference from the middle is bounded by the square of the shift length times a fourth difference. Three differences on the heat kernel and one on \(f\) give the second bound. The outer heat operator is contractive. The smaller bound is dominated by the derivative of \(8 C D b U/(b+U)\), so integration gives \eqref{eq:sampled-heat}.

\begin{proof}[Proof of \eqref{eq:T2}]
Choose the first retained mesh \(P\) going up from \(b\) with \(P\ge b^{2/5}\). It exists since \(b\le S^3\), and \(P\le s b^{2/5}\). At both \(t=h,b\), split \eqref{eq:T3} into \(T_{t,P}A_P\) and all contributions from steps strictly below \(P\). The latter still include the terms of \(J_r\) involving coarser inputs. At \(u=b^{1/10}\) they cost, in sup norm after heat evolution,
\[
 C\left[m\sqrt P\, U^{-1.01}
       +m\sqrt P\, U^{-0.51}
       +S^{-12/5}P^{0.47}\right],
 \qquad U=\sqrt{u+t^2},
\]
by the bounds in \secref{sec:slice-maxima} with \(\eta=1/2\) and the geometric sum of errors. Here \(U\ge b^{1/20}\).

For the retained part put \(v=A_P\). The aligned sample of \(T_{h,P}v\) differs from \(T_{b,P}v\) by at most \(C(b/P)\|v\|_\infty\). Indeed the centered block of the former returns the latter by composition and the right inverse identity. The sampled site and each term of that average are at most \(7b/h\) fine steps apart. Use the gradient estimate on the entire lift in \secref{sec:slice-gauge}, including temporal differences. The bound \eqref{eq:sampled-heat} with \(D=C\|v\|_\infty/P\) gives the same error after heat evolution.

On the normal event \(\|\xi_p\|_\infty<p^{-1/200}\) for all \(p\), \eqref{eq:T3} gives \(\|A_P\|_\infty\le C S^{-12/5}P^{-101/200}\). Indeed the propagated linear sum costs \(C\sum_{p\ge P}p^{-101/200}\) and each quadratic source at \(r\ge P\) costs \(C r(r^{-101/200})^2\). The initial field and errors are bounded directly. The union of the excluded normal tails has probability at most \(e^{-S^{-1/200}}\) for small \(S\), since there are at most \(C p^{-3}\) coordinates per step, the individual tails are bounded by \(2e^{-p^{-1/100}/2}\), and the spacings decrease geometrically.

The retained error is therefore at most \(C S^{-12/5} b P^{-301/200}\). After substitution of the cut and heat lengths, the four powers of \(b\) are bounded below by \(0.1495,0.1745,0.188,0.398\), respectively. Using \(m\le C S^{-1/200}\) gives \eqref{eq:T2}. The union of the exceptional sets at the two resolutions and for the finitely many components and stencil terms has the probability in Proposition~\ref{prop:slice}, proving the proposition.
\end{proof}

\subsection{Returning to the trial history}\label{sec:conditional-transfer}

It remains to use the normal event for the actual fields. We give the transfer in the form needed for a measurable failure event \(D\) of the Wilson-product comparison. Suppose a deterministic estimate excludes \(D\) whenever a completed reconstruction satisfies \eqref{eq:T1} and \eqref{eq:T2}. It suffices to exclude it in the frames constructed above, since the products at both resolutions are gauge invariant. Let \(E\) be the exceptional normal event in Proposition~\ref{prop:slice}, enlarged by the coordinate overflows. Then for sufficiently small \(S\),
\begin{equation}\label{eq:conditional-transfer}
 \Prob_{\rm trial}(D)\le\Prob_{\rm normals}(E)+C e^{-S^{-1/200}}.
\end{equation}

To prove this, at a partial history compare the conditional probability of \(D\) under the remaining trial kernels with the probability of \(E\) after integrating out the remaining normal inputs. Keep the two pasts related when the completed steps have matching tree-fixed links in the chosen frames, the required draw errors and the coordinate bounds. The initial relation holds by \eqref{eq:initial-connection}. When no completion outside \(E\) is possible, the second probability is one. Otherwise the induction for \eqref{eq:T3} gives the small frame needed at the next step. For this fixed past, \eqref{eq:sharp-draw} provides a measurable function of the next normal vector. Matching links and an input still admitting a successful completion extend the relation by \eqref{eq:slice-substitution}. At the finest level the desired probability inequality holds for the two indicator functions by hypothesis.

For clarity, the one-step rule for integrating this inequality is as follows. Suppose the two readouts have laws at total variation distance at most \(\epsilon\). If two functions \(f,g\) take values in \([0,1]\) and \(f\le g+a\) for matching readouts, for almost every first sample and every matching second sample, then
\[
 \E_{\rm first}f\le\E_{\rm second}g+a+2\epsilon\qquad(a\ge0).
\]
Disintegrate the first law over its readout, setting the integrand to zero off the indicated full-measure set and off the matching fiber. The resulting bounded function of the readout has the same integral and is bounded by \(g+a\) on the second space. Apply the total variation estimate to that function. This proof needs no joint selection of frames or quantiles as the past varies.

Apply the rule backwards, beginning with the two indicator functions. The exceptional null sets for the conditional kernels pass to earlier levels by integration. Each step adds at most twice the total variation bound following \eqref{eq:sharp-draw}. Their sum is bounded by \(C e^{-S^{-1/200}}\) by geometric separation of the spacings and the bound \(C r^{-3}\) on the coordinate count. This proves \eqref{eq:conditional-transfer}.

\section{Comparing spatial Wilson flows on two lattices}\label{a-deterministic-comparison-for-the-original-spatial-wilson-flow}

The quadratic terms in the two evolutions need only be bounded separately. Their contribution up to the first comparison time is small after further heat evolution. We then compare the two equations in integral form. At a later time, once curvature is controlled, we can compare the coarse links directly to products of fine links.

\subsection{Input and conclusion}\label{input-and-conclusion}

Take \(h=(N_0 2^i)^{-1}\), \(b=(N_0 2^j)^{-1}\), \(i\ge j\), in units of \(L\). Write \(\mathcal F_r(f)=F_{Lr}(\exp(rf))\), with the contours and flow times of Section~1. The exponential is applied to every link, in the half-angle convention of that section. Use the spatial heat operators and sampling map of Section~8. All field norms below are supremum norms over scalar entries, with quaternion lengths used for link and plaquette estimates.

\begin{proposition}[Wilson comparison]\label{prop:wilson}
There is a constant \(C\ge1\) depending only on the fixed model and observations, with the following property. Take fields \(f_h,f_b\) and \(M\ge1\). Suppose, with \(Q_r\) the quadratic term specified below, that
\begin{equation}\tag{H1}\label{eq:H1}
 \text{\eqref{eq:T1} holds at both meshes and \eqref{eq:T2} holds for }
 L_r(u)=P_r(u)f_r .
\end{equation}
Set \(K=C(1+M)\), \(\delta=b^{1/10}\). Then
\begin{equation}\tag{H2}\label{eq:H2}
 \delta K^{12001}\le1
 \quad\Longrightarrow\quad
 |\mathcal F_h(f_h)-\mathcal F_b(f_b)|
 \le \exp(K^{1000000})\,\delta^{17/100}.
\end{equation}
\end{proposition}

We prove the proposition in the rest of this section. The exponents allow us to use only two ordinary differences of the solution at positive times. In the estimates below implicit constants are independent of \(K\) and the two meshes. We take \(C\) large enough to dominate the fixed constants, with \(K\ge10^4\).

\subsection{The local equation and its quadratic term}\label{local-structure-and-heat-estimates}

\paragraph{Flux and transport.}\label{sec:wilson-velocity}
On either lattice put \(t=s/L^2\). Let \(T_i X(x)=U_i(x)X(x+e_i)U_i(x)^*\), \(T_{-i}=T_i^{-1}\), and put
\[
 P(x)=U_1(x)U_2(x+e_1)(U_2(x)U_1(x+e_2))^*,
 \qquad F=\operatorname{Im}P .
\]
Here \(P\) without a subscript is a plaquette. Varying a link in the two oriented paths gives
\[
 r^2\dot U_1=(T_{-2}F-F)U_1,\qquad
 r^2\dot U_2=(F-T_{-1}F)U_2.
\]
Indeed, the real part of \(P\) is the inner product of the two paths. Differentiation in a left tangent direction at a link pairs that direction with the imaginary part of the plaquette based there, with opposite signs for the two paths. Summing over occurrences brings the other contribution to the same base point by backward transport. This counts repeated links with multiplicity. The round gradient has precisely the speed computed from \eqref{eq:flow} in Section~1.

\paragraph{Choice of frame.}\label{sec:wilson-frame}
For a color vector \(a\) let \(\iota(a)\) be the imaginary quaternion with components \(a/2\). Use a smooth extension of the local inverse of \(a\mapsto\exp(\iota(a))\). Denote its value on each link divided by \(r\) by \(\operatorname{coord}_r\). Write \(A=\operatorname{coord}_r(g\cdot U)\), with the vertex frame satisfying
\[
 \dot g=\Omega_r(A-X)g,\qquad
 \Omega_r(f)(x)=r^{-1}\iota\left(\sum_{i=1}^2(f_i(x-e_i)-f_i(x))\right).
\]
We use \(X=0\) initially. Later \(X\) will be a continuous reference field. Starting with the identity frame, this finite system has a solution throughout any prescribed compact interval. Cut off the vector field outside a neighborhood of the compact set of parameters and unit frames. Skewness preserves the norm at each vertex. The transformation preserves every closed trace.

Differentiating \(g(x)U_i(x)g(x+e_i)^*\) adds the left velocity at \(x\) and subtracts the right velocity at \(x+e_i\). As long as the links are in the logarithm chart, the equation with \(X=0\) has the form
\[
 \partial_t A_o(x)=r^{-3} H_o(r A|_x), \qquad o=(i,\text{color}).
\]
Here \(A|_x\) lists the entries at \(x+e_j-e_k\), where either step can be omitted. The same smooth function \(H_o\) works on all lattices. It applies the differential of the extended logarithm to the sum of the flux and frame velocities, with \(r^2\) removed from their denominators. Coincident sites simply give repeated arguments.

\paragraph{Taylor expansion.}\label{sec:wilson-stencil}
The constant term vanishes. In the first derivative the transports act on fluxes vanishing at zero, and the derivative of the logarithm differential multiplies a zero velocity. The remaining curl and the two endpoint divergences cancel all mixed differences. The linear term is exactly \(\Delta_r A\). Write the equation as
\[
 \partial_t A=\Delta_r A+N_r(A),\qquad N_r=Q_r+R_r,
\]
where \(Q_r\) is the homogeneous term of degree two.

For each output color, conjugate by a half turn about a different color axis. This negates the output. On a pair of inputs of the same color the two signs multiply to one, so the corresponding second derivative is zero. Moreover \(Q_r\) vanishes on every spatially constant array. On the ray through such an array the divergence vanishes and the plaquette flux has zero first derivative. Its difference from a conjugate by one link is of order three. This gives zero second coefficient even after applying the logarithm differential.

Subtract from each product in the quadratic Taylor polynomial its value with both entries sampled at the central site. The sum of the subtractions is zero. Expand the difference of products and telescope each increment in at most two signed steps. The factor \(r^{-1}\) left by the Taylor scaling supplies the step denominator. This gives exactly the stencil used in Section~8, with a shifted value and a shifted first difference of distinct colors in each product. Its weights and their absolute sum are independent of \(r\).

For \(r\|f\|\le1\), Taylor's formula on the fixed ball of patch arguments gives
\[
 \|R_r(f)\|\lesssim\|f\|^3,\qquad
 |R_r(f)_o(x)-T_o(f|_x)|\lesssim r\|f\|^4
\]
with the same cubic polynomial \(T_o\) on both meshes. If \(\|f\|,\|g\|\le a\) and \(ra\le1\), the derivative bound for the Taylor remainder and the product rule above give
\begin{equation}\tag{H3}\label{eq:H3}
 \begin{aligned}
 \|N_r(f)-N_r(g)\|&\lesssim a\|\nabla_r(f-g)\|
       +(\|\nabla_r g\|+a^2)\|f-g\|,\\
 \|\nabla_r N_r(f)\|&\lesssim a\|\nabla_r^2 f\|
           +\|\nabla_r f\|^2+a^2\|\nabla_r f\|.
 \end{aligned}
\end{equation}
For the second inequality apply the first to translates. Difference norms take the maximum over the indicated signed steps.

\paragraph{Sampling a heat evolution.}\label{sec:wilson-heat}
Write \([f]_t=\|f\|+\sqrt t\|\nabla_r f\|\) on the mesh of \(f\). Heat evolution contracts the supremum norm and \(\|\nabla_r P_r(t)\|\le3/\sqrt t\) for \(0<t\le1\). Put \(\mathcal R(t)=I_bP_h(t)-P_b(t)I_b\). The comparison \eqref{eq:sampled-heat} also controls a coarse derivative. For a signed step let \(D_*\) be the difference over the corresponding stride on the fine lattice, divided by \(b\). Then \(D_b I_b=I_bD_*\). Setting \(u=t/2\) gives
\[
 D_b\mathcal R(t)f=\mathcal R(u)P_h(u)D_*f+D_b P_b(u)\mathcal R(u)f .
\]
Apply \eqref{eq:sampled-heat} to the first term with the derivative on the fine heat operator. A stride difference averages fine differences. In the second term differentiate the coarse heat operator. Thus, for \(0\le t\le1\),
\begin{equation}\tag{H4}\label{eq:H4}
 [\mathcal R(t)f]_t\lesssim b\|\nabla_h f\|,\qquad
 \left[\int_0^t\mathcal R(t-u)q(u)\,\dd u\right]_t
 \lesssim bt\sup_{0<u<t}\|\nabla_h q(u)\|.
\end{equation}
For continuous \(q\) the second estimate follows by integrating the first, since \(\sqrt{t/(t-u)}\) has integral \(2t\). At \(t=0\) both errors vanish.

\subsection{Starting from rough data}\label{starting-from-rough-data}

Fix one of the meshes. Suppress its subscript and denote the solution in the moving frame by \(A\). Set
\[
 L(t)=P_r(t)f_r,\qquad Y(t)=\int_0^t P_r(t-u)Q_r(L(u))\,\dd u,\qquad Z=A-L-Y .
\]
The gain in the quadratic test yields, for \(0<t\le1\),
\begin{equation}\tag{H5}\label{eq:H5}
 [L(t)]_t\lesssim M t^{-0.265},\qquad
 t^{0.03}[Y(t)]_t+r^{0.06}\|Y(t)\|\le1500 M^2.
\end{equation}
The first estimate uses a little slack in \eqref{eq:T1}. For the second, it will be useful to allow a further heat time \(w\ge0\) and put \(s=t+w\le1\). For \(0<u<t\), the test with \(v=s-u\) or \((s-u)/2\) gives
\[
 \|P_r(v)Q_r(L(u))\|\le 5M^2s^{-1/5}u^{-83/100}.
\]
Indeed \(u+v\ge s/2\), so either \(u\) is comparable to \(s\) or the minimum in \eqref{eq:T1} supplies the missing power of \(u/s\). The mesh regularization can only decrease the resulting upper bound. Reserve half the heat time for a first difference. For \(-1<p\le-1/2\), splitting the integral at its midpoint gives
\[
 \sqrt s\int_0^t ((s-u)/2)^{-1/2}u^p\,\dd u
 \le 8\,t^{p+1}/(p+1).
\]
At \(w=0\) the value and gradient estimates add up to at most \(750 M^2t^{-0.03}\). For the mesh term of \eqref{eq:H5} this suffices if \(r^2\le t\). Otherwise \eqref{eq:T1} gives the direct bound \(2M^2t r^{-2.06}\) for \(\|Y(t)\|\).

\paragraph{Staying in the chart.}\label{sec:wilson-early}
Put \(\tau=K^{-60}\). By the mesh condition in \eqref{eq:H2},
\(\delta\le\tau\) and \(K^{10}\max(\tau,b)^{1/5}\le1\).
On \(0\le t\le\tau\) consider the first possible crossing of \(K^4\) by
\[
 t^{0.03}[A(t)-L(t)]_t+r^{0.06}\|A(t)-L(t)\|.
\]
Initially this is zero. The linear bound, including \(t=0\), gives \(r\|L(t)\|\le M r^{0.49}\). Up to the crossing, the second term of the test therefore keeps \(r\|A\|\) within the fixed chart radius. More precisely, use the extended logarithm in the frame equation and choose \(K^{-1}\) inside the inverse chart. At a first exit the transformed links would still be exponentials of \(rA\) by continuity, hence strictly inside the chart. This proves the equation used up to the crossing.

On this interval \(\|A(t)\|\le K^2 t^{-0.265}\), \(\|\nabla_r A(t)\|\le K^2t^{-0.765}\). Comparing the quadratic products of \(A\) and \(L\) and using the cubic bound for \(R_r(A)\) gives
\[
 \|N_r(A(t))-Q_r(L(t))\|\le K^8 t^{-0.795}.
\]
The mixed terms have exponents \(0.265+0.53\) and \(0.03+0.765\), the same as the cubic term. Variation of constants and the weighted integral bound now give
\begin{equation}\tag{H6}\label{eq:H6}
 [Z(t)]_t\le K^9t^{0.205}.
\end{equation}
Together with \eqref{eq:H5} this improves the crossing bound strictly, since \(K^{10}\tau^{1/5}\le1\). Thus the estimates hold through \(\tau\).

One further derivative suffices. For \(0<t\le\tau\),
\begin{equation}\tag{H7}\label{eq:H7}
 \|\nabla_r^2 A(t)\|\le K^5t^{-1.265},\qquad
 \|\nabla_r N_r(A(t))\|\le K^9t^{-1.53}.
\end{equation}
Up to a first equality in the first estimate, the second follows from \eqref{eq:H3}. Restart the differentiated equation at \(t/2\) and put the other derivative on the heat operator. The two bounds after multiplication by \(t^{1.265}\) are \(O(K^2)\) from the initial gradient and \(O(K^9 t^{0.235})\) from the source. Their sum is strictly below \(K^5\). On each fixed grid the weighted second differences vanish at zero, which starts the argument.

\subsection{Comparing the two solutions at positive time}\label{comparison-through-the-first-common-positive-time}

The calculation of \eqref{eq:H5} with the additional heat time retained gives, for \(0<t\le t+w\le1\),
\begin{equation}\tag{H8}\label{eq:H8}
 (t+w)^{1/5}[P_r(w)Y(t)]_{t+w}\le750 M^2t^{17/100}.
\end{equation}
We can thus bound the nonlinear corrections to the initial gap separately at the two meshes.

Write \(v=A_b-I_bA_h\), with the two solutions in their respective frames. At a sampled point the arguments of the patches on the two grids differ by at most \(4b\|\nabla_h A_h\|\). For a differenced entry, average the fine differences along a stride and use at most one more stride to compare positions. The resulting bound is \(5b\|\nabla_h^2 A_h\|\). In the Taylor remainder compare first with the common cubic on each mesh and then compare its arguments. Thus the defect is bounded by a constant times
\[
 b\left(\|A_h\|\|\nabla_h^2 A_h\|+\|\nabla_h A_h\|^2
       +\|A_h\|^2\|\nabla_h A_h\|+\|A_h\|^4\right).
\]
In particular \eqref{eq:H7} and the preceding bounds give, for \(b\le t\le\tau\),
\begin{equation}\tag{H9}\label{eq:H9}
 \|N_b(I_bA_h(t))-I_bN_h(A_h(t))\|\le K^{10} b\,t^{-1.53}.
\end{equation}

\paragraph{Restart at \(\delta\).}\label{sec:wilson-restart}
Measure a gap \(z\) at time \(t\in[\delta,\tau]\) by \(t^{1/5}[z]_{t-\delta}\). Propagated by \(P_b(t-\delta)\), the initial gap \(v(\delta)\) has size at most \(K^{11}\delta^{17/100}\) in this norm. For the linear parts use \eqref{eq:T2} and heat smoothing. For each nonlinear correction use \eqref{eq:H8} at starting time \(\delta\) and \eqref{eq:H6} followed by heat smoothing. For the sampled correction one must also commute the sampling past the heat operator. By \eqref{eq:H4} this costs at most a constant times \(b\|\nabla_h(A_h-L_h)(\delta)\|\), which is absorbed since \(b=\delta^{10}\).

Subtract the integral equations restarted at \(\delta\). In addition to the propagated gap there are three terms.
\begin{enumerate}
\item Sampling the fine evolution costs the heat commutator applied to \(A_h(\delta)\) and the integrated commutator applied to \(N_h(A_h)\). By \eqref{eq:H4} and \eqref{eq:H7} their combined size is at most \(74K^{10}\delta^{17/100}\), using \(b=\delta^{10}\) even for the worst slope at \(\delta\).
\item Integrating \eqref{eq:H9} against coarse heat evolution costs at most \(7K^{10}\delta^{17/100}\). Here one can bound \(t^{-1.53}\) throughout by \(\delta^{-1.53}\).
\item It remains to integrate \(N_b(A_b)-N_b(I_bA_h)\). If the gap has size at most \(D\) up to \(t\), then at \(\delta+u\), \(0<u<t-\delta\), \eqref{eq:H3} bounds this source by
\[
 K D\left(K^2(u+\delta)^{-0.465}u^{-1/2}
       +K^2(u+\delta)^{-0.965}+K^4(u+\delta)^{-0.73}\right).
\]
Replace \(u+\delta\) by \(u\) here and integrate as in \eqref{eq:H5}. After applying the gap weight the result is at most
\[
 \frac{25KD}{7/200}\left(2K^2t^{47/200}+K^4t^{47/100}\right)\le D/4 .
\]
\end{enumerate}
Taking \(D=K^{13}\delta^{17/100}\) gives strict improvement at any first equality. We have proved
\begin{equation}\tag{H10}\label{eq:H10}
 t^{1/5}[A_b(t)-I_bA_h(t)]_{t-\delta}
 \le K^{13}\delta^{17/100}\qquad(\delta\le t\le\tau).
\end{equation}

\subsection{Propagation to the observation times}\label{propagation-to-the-fixed-flow-times}

We now use the original fine Wilson equation in a fixed frame. The task is to control the error made by treating the product of fine links along each coarse bond as a solution of the coarse equation. The estimate will use two covariant differences of curvature.

\paragraph{The curvature equation.}\label{sec:curvature-equation}
Write \(D_{\pm i}=h^{-1}(T_{\pm i}-1)\), \(\Delta_U=h^{-2}\sum_i(T_i+T_{-i}-2)\), and put
\[
 R=h^{-2}(P-1),\qquad Z=\operatorname{Im}R,\qquad
 B_-=T_{-2}+T_1-2,\qquad B_+=T_{-1}+T_2-2 .
\]
Differentiating the two paths around the square gives
\[
 h^2\dot P=(B_- F)P+P(B_+ F).
\]
Thus a bound \(\|P-1\|\le k\le1\) persists. Indeed, in the hemisphere \(\operatorname{Re}P\ge0\), a maximum of the chord also maximizes \(|F|\). At this site the real part of the right hand side is nonnegative, since each of the four inner products with a transported flux is at most \(|F|^2\). The finite maximum principle applied to \(1-\operatorname{Re}P\) up to a first exit keeps the solution in this hemisphere.

Unitarity gives \(Z=R+\tfrac12 h^2 RR^*\). Substituting in the preceding identity gives
\[
 (\partial_t-\Delta_U)R=Y_0,\qquad
 Y_0=\tfrac12 h^2\Delta_U(RR^*)+(B_- Z)R+R(B_+ Z).
\]
To differentiate this equation one must account for the variation of the transports. With \(V_i=h^{-1}\dot U_i U_i^*\) and \(C_{ij}=h^{-2}[T_i,T_j]\), the identities needed are
\begin{align*}
 C_{12}X&=R(T_2T_1X)-(T_1T_2 X)R,\\
 [D_i,\Delta_U]X&=-\sum_j\{D_{-j}(C_{ij}X)+T_{-j}C_{ij}(D_{-j}X)\},\\
 (\partial_t-\Delta_U)D_i X&=D_iY+[D_i,\Delta_U]X+[V_i,T_i X]
 \quad\text{if }(\partial_t-\Delta_U)X=Y .
\end{align*}
The first compares the two paths around a square. In the second, pairing \(T_j\) with its inverse removes the apparent factor \(h^{-1}\). The final bracket comes from differentiating the conjugation. In particular \(V_1=D_{-2}Z\), \(V_2=-D_{-1}Z\).

\paragraph{Bounds on differentiated sources.}\label{sec:curvature-source}
Let \(A,H,J\) bound \(\|R\|,\max_i\|D_iR\|,\max_{i,j}\|D_jD_iR\|\), with forward indices. Let \(Y_i,Y_{ij}\) be the right hand sides after one and two differentiations. The preceding identities give
\[
 \begin{aligned}
 \|Y_0\|&\le12A^2,\\
 \|Y_i\|&\le28A^3+38AH,\\
 \|Y_{ij}\|&\le44H^2+244A^2H+268A^4+46AJ .
 \end{aligned}
\]
To verify the coefficients, use \(D_i(XY)=(D_iX)T_iY+X D_iY\), \(D_{-i}=-T_{-i}D_i\), and the square identity to interchange steps. A commutator \(C_{ij}\) costs at most \(2A\) in operator norm. The three terms of \(Y_0\) give first and second difference bounds
\[
 24AH+12A^3,\qquad 24AJ+24H^2+84A^2H+92A^4 .
\]
For \(X=R\) the sum of the two commutator terms in the differentiated equation costs \(14AH+16A^3\), and its first difference costs \(14AJ+14H^2+144A^2H+176A^4\). For \(X=D_iR\) the corresponding undifferentiated cost is \(6H^2+8AJ+16A^2H\). Adding gives the displayed estimates. At each order the bounds use only differences through that order.

\paragraph{Smoothing on short intervals.}\label{sec:curvature-window}
For a finite family of equations \((\partial_t-\Delta_U)X=Y\), suppose the fields and sources have bounds \(a,d\). Suppose also that the differentiated sources are bounded by \(q+c\max_{i,X}\|D_iX\|\). On an interval beginning at \(u\) use
\[
 W_X(x,t)=|X(x,t)|^2+(t-u)\sum_i |D_iX(x,t)|^2 .
\]
Subtracting the scalar lattice Laplacian from the time derivative of \(|X|^2\) gives \(2\langle X,Y\rangle\) minus the sum of squares of all forward and backward covariant differences. The forward squares absorb differentiation of the factor \(t-u\). At a maximum over sites and the family, with \(W\) the maximum value and \(0\le t-u\le1\), Cauchy's inequality gives
\[
 \partial_t W_X\le 2ad+4q^2+(2+4c^2)W .
\]
Consequently at the end of an interval of length \(\ell\le1\) with \((2+4c^2)\ell\le1/2\), all first differences are bounded by
\[
 \mathcal B(a,d,q)/\ell,\qquad \mathcal B(a,d,q)=2(1+a^2+2ad+4q^2).
\]
Indeed, bound the right hand side by its value at a first crossing of \(\mathcal B\) and integrate. The bound on \(W\) gives the stated, slightly enlarged, difference bound.

From time \(\tau/2\) suppose \(\|R\|\le A\) initially and \(h^2A\le1\). The maximum principle propagates it. Apply the preceding estimate first to \(R\) and then simultaneously to \(D_1R,D_2R\), using \(c=46A\) for both. On intervals ending at any time at least \(2\ell\) after \(\tau/2\) this gives bounds
\[
 H=\mathcal B(A,12A^2,28A^3)/\ell,\quad
 J=\mathcal B(H,28A^3+38AH,44H^2+244A^2H+268A^4)/\ell .
\]

\paragraph{Fixing the frames.}\label{sec:wilson-cut}
On \([\tau/2,\tau]\) the early estimates give physical logarithms and first differences bounded by \(K^{64}\). The link chords to the identity and between parallel neighbors are therefore bounded by \(hK^{66}\) and \(h^2K^{66}\) in the fine moving frame. For bounds \(ha,h^2d\) of this kind, \(\|R\|\le2d+2a^2\). Replace the two translated links at the corners by the links at the base point and bound their commutator using their distances to the identity. Curvature norm is gauge invariant. Thus one can take
\[
 A=K^{140},\qquad \ell=K^{-300},\qquad
 H\le K^{1150},\qquad J\le K^{4950}.
\]
The mesh condition ensures \(h^2 A\le1\), and the two smoothing intervals fit between \(\tau/2\) and \(\tau\).

Fix both vertex frames at their values at \(\tau\), and from now on evolve the links by the original equation in these frames. For a duration \(T\le K-\tau\) the fine link constants may be taken to be
\[
 a'=a+HT,\qquad d'=d+(J+2AH+2a'H)T.
\]
Indeed \(\|V_i\|\le H\) and its forward covariant differences cost at most \(J+2AH\). Passing to ordinary differences adds \(2a'H\). Differentiating the relative product of neighboring links and integrating the velocity difference gives the bound for \(d'\).

\paragraph{Blocking the fine path.}\label{sec:wilson-block}
Put \(m=b/h\) and let \(W_i\) be the ordered product of the \(m\) links along each coarse edge. The same constants \(a',d'\) work for \(W\) at spacing \(b\), by telescoping along the path and across the stride. Differentiating this product gives a sum of transported velocities. Since each successive covariant increment costs at most \(h(J+2AH)\),
\[
 |\dot W_i W_i^*-b V_i(x)|\le b^2(J+2AH)
\]
at the starting fine vertex \(x\).

For the curvature \(R_b(W)\) of the blocked path, compare with the average over the square,
\[
 \left|R_b(W)(x)-m^{-2}\sum_{p,q=0}^{m-1}T_1^p T_2^q R(x)\right|
 \le b^2 A^2 .
\]
Extend a rectangle by successive strips, then each strip by a square. Extension to the right multiplies by a transported strip on the left, and extension upwards multiplies on the right. Each unitary factor contributes at most \(h^2A\) to the chord. Replacing the increment of a product by the sum of its increments costs at most the product of the chord bounds at each split. The total error before division by \(b^2\) is at most \((m^2 h^2 A)^2\).

To take a forward difference of the average, expand a transported field along the two segments in a summand and along the three segments obtained by prepending a coarse step. Each segment contributes its length times its forward covariant difference at the starting point. Telescoping the differences along earlier steps costs at most \(b^2J\) per pair of segments, including each segment paired with itself. The errors for two and three segments are thus \(3b^2J\) and \(6b^2J\). The two common linear terms cancel. Together with the curvature error at both endpoints this bounds the error in the forward difference by \(b(2A^2+9J)\). Transporting back and comparing the fine steps at the two ends costs at most \(2bJ\) more for the backward difference. Taking imaginary parts gives the coarse velocity \(V_{b,i}(W)\) up to this last error. Combining with the differentiated product gives
\begin{equation}\tag{H11}\label{eq:H11}
 |\dot W_i-b V_{b,i}(W)W_i|\le b^2(2A^2+12J+2AH).
\end{equation}
The calculation uses the ordered paths themselves and permits any number of windings around the torus.

\paragraph{Relative stability.}\label{sec:wilson-late}
Set \(B=K^{6000}\) and \(X=\operatorname{coord}_b W\). The estimates just proved, with the fixed chart bounds, give \(\|X\|,\|\nabla_b X\|\le B\) and a coefficient at most \(B\) on the right of \eqref{eq:H11} after removing \(b^2\). The mesh condition gives \(2bB\le B^{-1}\), so the link bounds keep \(W\) in the chart. At \(\tau\) the exponential of the sampled field on a coarse bond is the \(m\)-th power of its first fine link. Replacing this power by the exact product costs at most \(b^2 K\|\nabla_h A_h(\tau)\|\) in chord, by the exponential derivative bound and telescoping. Conversion to physical logarithms costs at most \(K/b\). Thus \eqref{eq:H10} gives an initial log discrepancy bounded by
\[
 E=K^{80}\delta^{17/100}\ge b .
\]

Use the moving frame of \secref{sec:wilson-frame} for the coarse solution with reference \(X\), starting at \(\tau\). Write \(v=A_b-X\) in this frame. Its equation is the heat equation with three source terms. The first is \(N_b(A_b)-N_b(X)\). The second comes from subtracting the gauge velocities generated by the same \(\Omega_b(X)\) on the two paths. If the chart derivatives are bounded by \(B\), this term has norm at most \(24 B^2\|\nabla_b X\|\|v\|\). Indeed each endpoint velocity is bounded by \(6\|\nabla_b X\|\), the difference of the links by \(bB\|v\|\), and the logarithm differential and its Lipschitz constant by \(B\). The third term is the defect \eqref{eq:H11} passed through the logarithm, of norm at most \(bB^2\).

Restart at \(d\) on intervals of length at most \(B^{-12}\). Suppose \(b\le D\le1\) and \(8\|v(d)\|\le D\). Up to a first crossing \([v(t)]_{t-d}=D\), the chart persists as before, and \eqref{eq:H3} and the two other bounds give a total source at most \(B^5D/\sqrt{t-d}\). Heat evolution of the initial gap costs at most \(4\|v(d)\|\) in this norm. The weighted integral estimate costs \(O(B^5D\sqrt{t-d})\), giving strict improvement. Only the value of the gap passes from one interval to the next.

\subsection{From links to the observable}\label{one-explicit-choice-of-the-stability-exponent}

Take \(C\) large enough that every \(s_i/L^2\) lies in \([\tau,K]\) and twice the sum of initial perimeters divided by \(N_0\) is at most \(K\). Put
\[
 G_*=\exp(8((K-\tau)B^{12}+1)).
\]
If \(G_*E\le1\), at most \(\lceil(K-\tau)B^{12}\rceil\) intervals suffice. Increasing the gap bound by a factor of eight at each step keeps it below \(G_*E\). Thus there are frames in which the error per coarse link is at most \(b B G_* E\) throughout this time interval.

Each blocked rectangle is exactly the corresponding fine rectangle. Telescope around the four sides, using unitarity also for the reversed links, and then over the product of normalized traces. The factor \(b\) cancels subdivision of the sides, leaving an error at most \(K^{6001}G_* E\). When \(G_* E>1\) the same bound follows from the trivial error bound two. Finally
\[
 K^{6001}G_* E\le\exp(K^{1000000})\,\delta^{17/100}.
\]
This proves \eqref{eq:H2} for the original Wilson flow.

\section{Proof of the equal-time refinement theorem}\label{the-quantitative-cauchy-bound}

We return to \eqref{eq:A}. The proof uses two different coarse lengths. The laws are compared at \(b\). We continue the blocking from \(b\) to \(S\) only to control the fluctuations that enter the observable. In particular no loop at spacing \(S\) enters the comparison.

\subsection{One common lattice for all finer cutoffs}\label{sec:common-grid}

Use units \(L=1\) until the end of the proof. Fix a sufficiently short aspect with integral initial time count. Choose the grouping \(s=2^k\) large enough for the estimates of Sections~3--6. Put \(d=k\log 2\). For any \(n'\ge n\) write
\[
 n'-n=\ell+kj,\qquad 0\le\ell<k,\qquad a/h=2^\ell s^j .
\]
If \(\ell>0\), the fine trajectory starts with a step of ratio \(2^\ell\). After that step, \(j\) full groups take it to \(a\). The bounds for the finitely many possible preliminary steps admit common constants. From \(a\) onwards both trajectories use exactly the same grids and blocking maps.

Write \(x=\log(1/a)\) and \(y=\log(1/b)\). Choose \(b\) by full groups from \(a\), with
\begin{equation}\tag{L0}\label{eq:L0}
      x/64\le y<x/64+d\le x/48 .
\end{equation}
For large \(n\), subtracting \(d\lfloor(x-x/64)/d\rfloor\) from \(x\) gives such a \(y\). This directly constructs an allowed level \(i\) with \(n-i\) divisible by \(k\). Since \(i\to\infty\), the side counts are eventually divisible by 32 in all three directions, whatever the initial counts. In particular, the choice of \(b\) precedes the choice of \(n'\).

Now apply \eqref{eq:18} at \(b\). That estimate compares the two laws conditioned on their respective tests. At the common spacings the microscopic ratios differ by the factor \(2^{\ell+kj}\). The uniformity in this factor in \eqref{eq:assigned-rate} is what permits the use of \eqref{eq:18} here. Removing both restrictions adds at most the two failure probabilities in \eqref{eq:R4}. We use the weaker exponent \(1/200\) for all exceptional probabilities in this section. Thus for fixed \(B,C,q>0\) and all sufficiently large \(n\),
\begin{equation}\tag{L1}\label{eq:L1}
\begin{aligned}
 d_{\TV}(\mu_{a,b},\mu_{h,b})
 &\le C\left(b^2+b^{-4}(a/b)^{1/8}+e^{-q b^{-1/200}}\right)\\
 &\le B e^{-x/32}.
\end{aligned}
\end{equation}
Indeed \(2y\ge x/32\) and \(4y-(x-y)/8\le-x/32\) by \eqref{eq:L0}. Also \(q e^{y/200}\ge x/32\) eventually. None of these inequalities depends on \(n'\).

\subsection{Comparison of the observables}\label{sec:common-observable}

Continue by full groups from \(b\) to \(S\) and put \(z=\log(1/S)\). We choose \(z\to\infty\) with \(z=O(\log x)\) below. In particular \(y\ge3z\) eventually, as required for Proposition~\ref{prop:slice}. The following argument applies to either \(r=a\) or \(r=h\). Write
\[
 D_r=|F_r-F_b(B_{r,b})|\le2 .
\]
For use with \eqref{eq:conditional-transfer} we first bound this error for all reconstructions allowed by the common normal event of Section~8.

\paragraph{A deterministic threshold.}\label{sec:threshold}
Write \(C_0\) for the constant of Proposition~\ref{prop:wilson}. Choose \(A\ge2\) sufficiently large, in particular \(A\ge C_0^{1000000}\). The bound \(M=C_* S^{-12/5}\) of Proposition~\ref{prop:slice} satisfies \(1\le M\le A e^{10z}\). At the restart time \(\delta=e^{-y/10}\), uniformly in this range,
\[
 \log\big(\delta(1+M)^{1000000}\big)
 \le -y/10+10^6\log(1+A)+10^7z .
\]
Since \(y\ge x/64\), the right hand side eventually lies below \(-12001\log C_0\). This implies the mesh condition of \eqref{eq:H2} for \(K=C_0(1+M)\). Define
\[
 H=A(1+A)^{1000000}+1,\qquad
 D_*(y,z)=(A+3)\exp\!\left(H e^{10^7z}-17y/1000\right).
\]
Then \eqref{eq:H2} gives \(D_r\le D_*(y,z)\) on every such reconstruction. Indeed \(\delta^{17/100}=e^{-17y/1000}\) and \(1+M\le(1+A)e^{10z}\). Gauge invariance identifies both products with the physical ones on matching histories.

\paragraph{Returning to the physical measure.}\label{sec:physical-errors}
Apply \eqref{eq:conditional-transfer} to the measurable event \(D_r>D_*(y,z)\). Start the trial reconstruction at the exact terminal law conditioned on regularity through \(S\), with the initial frame from \eqref{eq:initial-connection}. The normal exception in Proposition~\ref{prop:slice} and the errors of the successive conditional comparisons give
\[
 \Prob_{\rm trial}(D_r>D_*(y,z))\le A\exp(-q e^{z/200}).
\]
Here we have enlarged \(A\) and decreased \(q>0\) if necessary, keeping both fixed before choosing the levels. Enlarging \(A\) only raises the threshold.

For the same event, \eqref{eq:history-ratio} bounds the conditional physical probability by \(e^{C'S^2}\) times the trial probability. This factor is at most \(A\) for large \(z\). The probability of failure of the physical tests through \(S\) is at most \(\exp(-q e^{z/200})\) by \eqref{eq:R4}. Bounding the error by two on these exceptions gives
\begin{equation}\tag{L2}\label{eq:L2}
 \E_r D_r\le
 (A+3)\exp\!\left(H e^{10^7z}-17y/1000\right)
 +2(1+A^2)\exp\!\left(-q e^{z/200}\right).
\end{equation}
In particular the likelihood ratio multiplies only an exceptional probability. Both bounds are uniform in the finer endpoint.

\Needspace{17\baselineskip}
\subsection{Balancing stability and probability}\label{sec:balance}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Round \(10^{-8}\log x\) upwards to the first allowed \(z\) on the hierarchy through \(y\). More explicitly, subtract \(d\lfloor(y-10^{-8}\log x)/d\rfloor\) from \(y\). For large \(x\),
\[
 10^{-8}\log x\le z<10^{-8}\log x+d\le2\cdot10^{-8}\log x .
\]
The terminal level also tends to infinity and is independent of the finer endpoint. The lower bound gives \(e^{z/200}\ge x^{10^{-11}}\), while the upper one gives
\[
 H e^{10^7z}-17y/1000\le Hx^{1/5}-17x/64000 .
\]
For large \(x\), each of \(Hx^{1/5}\) and \(q x^{10^{-11}}\) is at most \(x/10000\). Hence the right hand side is at most \(-q x^{10^{-11}}\). The law error in \eqref{eq:L1} satisfies the same exponential bound up to its fixed prefactor. Insert \eqref{eq:L1} and the two instances of \eqref{eq:L2} in \eqref{eq:A}. Restoring \(x=\log(L/a)\) gives \eqref{eq:P} for every \(n'\ge n\) beyond one fixed \(n_0\), with \(\kappa=10^{-11}\). The Cauchy argument in \secref{spatial-convergence} gives \eqref{eq:Plimit}.
\end{proof}

\section{Euclidean correlations at several times}\label{sec:euclidean-times}

For a single loop, the expectation of its square at time zero gives the total weight of its energy transitions. It says little about how much weight can move to high frequencies as the mesh is refined. We need two estimates on the time circle. One compares different lattices at common Euclidean times. The other controls the change of a loop over a short Euclidean interval on a single lattice. We derive both from the preceding sections.

\subsection{The trace on the full time circle}\label{sec:euclidean-trace}

Fix a sufficiently large positive initial slab count \(T_0\) as in \secref{sec:common-grid}. At mesh \(r=a_n\) the step is \(\Delta_r=\beta/(T_0 2^n)=c_0r\). Write \(U_\tau\) for the spatial configuration at Euclidean time \(\tau\) modulo \(\beta\) under \eqref{eq:slab-law}. Choose \(k\ge1\) loops from the family, allowing repetitions. Write \(E_r(\boldsymbol\tau)\) for the expectation of their product at any tuple of grid times. To express it as a trace, list the insertions in cyclic order starting at time zero. For nonnegative multiples \(d_j\) of \(\Delta_r\), put \(\tau_1=0\), \(\tau_{j+1}=\tau_j+d_j\) and \(\sigma=\tau_k\le\beta\). Then
\begin{equation}\label{eq:euclidean-product}
\begin{aligned}
 E_r(\boldsymbol\tau)
  &=\E_r\prod_{j=1}^k f_{j,r}(U_{\tau_j})\\
  &=Z_r^{-1}\Tr\!\left(e^{-(\beta-\sigma)H_r}
       A_{1,r} e^{-d_1H_r} A_{2,r}\cdots e^{-d_{k-1}H_r} A_{k,r}\right).
\end{aligned}
\end{equation}
For \(k=1\) there are no intermediate heat factors. The formula includes coincident insertions and \(\sigma=\beta\), when the last and first insertions share a slice. A common shift preserves the law. For the empty product set \(E_r=1\).

To verify the formula, integrate the temporal links as in \secref{sec:temporal-projection}. Each positive step has projected kernel \(J_{\Delta_r}\). An insertion multiplies at the indicated vertex of the cycle, and several insertions there give the product of their multipliers. Cut one positive step into two half steps. Each half has a continuous kernel on a compact space and is Hilbert--Schmidt. Put the other steps and the bounded multipliers between the two halves. The trace of the resulting product of two Hilbert--Schmidt operators is the integral of their kernels with the arguments interchanged, by Parseval. Integrating out the new vertex recomposes the original step by \secref{sec:half-heat} and the heat semigroup identity. Thus the trace is the original cyclic integral with the loop factors inserted. Composing the unmarked steps gives \eqref{eq:euclidean-product}. This argument always has a positive step to split, even if the closing gap vanishes. It also proves convergence and basis independence of the numerator diagonal.

\subsection{Comparison at common Euclidean times}\label{sec:euclidean-grid}

Take \(a=a_n\), \(h=a_{n'}\) and \(x=\log(L/a)\). Use the mesh \(b\) of \eqref{eq:L0}, chosen before \(n'\ge n\), and write \(\Delta=c_0b\). Every multiple of \(\Delta\) is a time on both fine grids. For \(r=a,h\) set
\[
  F_{j,r}(\tau)=f_{j,r}(U_\tau),\qquad
  G_{j,r}(\tau)=f_{j,b}\big((B_{r,b}U)_\tau\big),
\]
where \(U\) now denotes the full spacetime configuration. A shift by one retained time step commutes with blocking. Indeed the same paths and averages are used at each translate by one parent cell, and the statement composes along the hierarchy. Shift invariance of the fine law therefore identifies \(\E_r|F_{j,r}(\tau)-G_{j,r}(\tau)|\) with the error at zero for every retained \(\tau\). We can use \eqref{eq:L2} for the individual loop \(j\).

Telescope the product on each lattice and use \eqref{eq:L1} once for the common bounded function of all the retained links. For any \(k\le m\) and any common grid locations,
\begin{equation}\label{eq:euclidean-comparison}
\begin{aligned}
 |E_a(\boldsymbol\tau)-E_h(\boldsymbol\tau)|
 &\le 2d_{\TV}(\mu_{a,b},\mu_{h,b})
      +\sum_{r=a,h}\sum_{j=1}^k
        \E_r |F_{j,r}(\tau_j)-G_{j,r}(\tau_j)|\\
 &\le C_m\exp(-c_m x^\kappa)=:\epsilon_a .
\end{aligned}
\end{equation}
Here and below \(\kappa=10^{-11}\). The last step uses the balance of \secref{sec:balance} for the finite family. This argument works directly on the circle, including times read in opposite directions from one origin. Its cost depends on the number of factors, with no sum over possible time tuples. Also \(\Delta=c_0 L e^{-\log(L/b)}\le e^{-x/128}\) for all large \(x\) in fixed time units.

\subsection{Two fine slices in one spacetime gauge}\label{sec:time-regularity}

\begin{proposition}[Euclidean increments]\label{prop:increments}
For every sufficiently large \(T_0\) there are \(c>0\) and \(0<u_0\le\beta\) such that at every level \(n\), for every loop in the fixed family and every starting slice \(\tau\),
\begin{equation}\label{eq:increment}
 \E_r |f_{j,r}(U_{\tau+u})-f_{j,r}(U_\tau)|
 \le \omega(u):=2\exp\!\left[-c\{\log(\beta/u)\}^\kappa\right]
\end{equation}
whenever \(r=a_n\) and \(0<u\le u_0\) is a multiple of \(\Delta_r\).
\end{proposition}

\begin{proof}
By translation take \(\tau=0\). We compare both fine slices to the \emph{same} coarse slice at time zero. The coarse cell for this purpose is chosen from \(u\), independently of the common grid in \eqref{eq:euclidean-comparison}.

\paragraph{Choosing a cell that contains the displacement.}\label{sec:offset-cell}
Use spatial lengths in units of \(L\) and let \(\ell_i=\log(N_0 2^i)\). Write \(u=p\Delta_r\) with \(p\ge1\), and \(X=\log(\beta/u)\). Since \(X\le\log(T_0 2^n)\), for large \(X\) we can choose an auxiliary level \(k\le n\) with
\[
 X/2\le x_*:=\ell_k<X/2+\log 2 .
\]
Apply the scale choices of \secref{the-quantitative-cauchy-bound} with \(x_*\) in place of \(x\). They give a comparison level \(i\le k\) and a terminal mesh \(S\) with
\[
 b_*=e^{-\ell_i},\quad x_*/64\le y:=\ell_i\le x_*/48,\qquad
 10^{-8}\log x_*\le z:=\log(1/S)\le 2\cdot10^{-8}\log x_* .
\]
There are only full groups from \(b_*\) to \(S\), and \(b_*\le S^3\) eventually. The initial segment from \(n\) down to \(i\) can include the short first step of \secref{sec:common-grid}. Since \(\log(T_0 2^i)=y+\log(T_0/N_0)\le X\) eventually, \(u\le\beta/(T_0 2^i)\), or equivalently \(p\le 2^{n-i}\). We need no alignment of the second slice with an intermediate grid.

\paragraph{Fluctuations below the cut.}\label{sec:offset-fluctuations}
In the notation of Section~\ref{transferring-fluctuation-estimates-to-a-spatial-slice}, let \(r\) now denote the fine mesh in units of \(L\). Use one reconstruction from \(S\) to \(r\). Let \(A_r[\nu]\) be its spatial connection on the fine slice with index \(\nu=0,p\), in the same spacetime representative. For \(\delta=b_*^{1/10}\) let \(U_*=\sqrt{\delta+r^2}\). Choose the first mesh \(P\ge b_*^{2/5}\) on the way up from \(b_*\), so \(P\asymp b_*^{2/5}\). Split at \(P\) as in the proof of \eqref{eq:T2}. For either \(\nu\),
\begin{equation}\label{eq:offset-tail}
 \big\|P_r(\delta)(A_r-T_{r,P}A_P)[\nu]\big\|_\infty
 \le C S^{-12/5}\!
 \left(\sqrt P\,U_*^{-1.01}+\sqrt P\,U_*^{-0.51}+P^{0.47}\right).
\end{equation}

Indeed the column sums of \secref{sec:spatial-columns} use an envelope uniform in the time coordinate. Restriction to a plane with any fixed offset gives the same spatial sum. The color cancellations are unchanged. Hence the spatial maximum estimates of \secref{sec:slice-maxima} give the first two terms by summing the linear and quadratic shells below \(P\), including quadratic terms with coarser inputs. The moment order \(300+\lceil S^{-1/200}\rceil\) is absorbed in \(C S^{-12/5}\). The last term sums the remainders of \eqref{eq:T3}. The same restriction gives both tests in \eqref{eq:T1} for the shifted slice. We take the union of the required exceptions for these two fine slices and the time-zero coarse slice under the original product of normal laws, before restricting to successful histories. Its probability is at most \(C\exp(-S^{-1/200})\). The set may depend on \(p\), but the bound is uniform in \(p\).

\paragraph{The retained field.}\label{sec:offset-retained}
A single fine step in the time direction changes \(T_{r,P}A_P\) by at most \(C(r/P)\|A_P\|_\infty\) by the spacetime first-difference bound of \secref{sec:slice-gauge}. Since \(pr\le b_*\), heat contraction and the bound on \(A_P\) in the proof of \eqref{eq:T2} give
\[
 \big\|P_r(\delta)\big((T_{r,P}A_P)[p]-(T_{r,P}A_P)[0]\big)\big\|_\infty
 \le C S^{-12/5} b_* P^{-301/200}.
\]
With \(U_*\ge b_*^{1/20}\), the three powers in \eqref{eq:offset-tail} and this last one are \(0.1495,0.1745,0.188,0.398\). Thus
\begin{equation}\label{eq:offset-match}
 \|P_r(\delta)(A_r[p]-A_r[0])\|_\infty
       \le C S^{-12/5} b_*^{149/1000}.
\end{equation}
This is where using a common gauge matters. Independent changes of frame on the two slices would invalidate the telescoping estimate.

\paragraph{Nonlinear flow and the physical expectation.}\label{sec:offset-flow}
Apply the contractive sampling map \(I_{b_*}\) to \eqref{eq:offset-match} and add the time-zero discrepancy \eqref{eq:T2}. This gives the required mismatch between the shifted fine field and \(A_{b_*}[0]\). With the bounds in \eqref{eq:T1}, both pairs of fields satisfy \eqref{eq:H1} after enlarging the fixed factor in \(M=C_* S^{-12/5}\). Consequently \eqref{eq:H2} compares each of the two flowed loops with the same flowed loop on the blocked field at time zero.

For either offset, use \eqref{eq:conditional-transfer} on the event that this scalar comparison exceeds its deterministic threshold. Gauge invariance identifies the readouts on matching histories. The likelihood ratio and discarded histories in \secref{sec:physical-errors} give the bound \eqref{eq:L2} with \(y,z\) as above and enlarged fixed constants. The mesh condition follows as in \secref{sec:threshold}. Since \(e^{10^7 z}\le x_*^{1/5}\) and \(e^{z/200}\ge x_*^{5\cdot10^{-11}}\), each mean error is at most \(\exp(-x_*^\kappa)\) for large \(x_*\). The triangle inequality gives twice this error. Now \(x_*\ge X/2\). Restoring units and taking a common threshold for the finite family proves \eqref{eq:increment}.
\end{proof}

\Needspace{12\baselineskip}
\section{Real-time comparison for ordered products}\label{sec:real-products}

We first explain how \eqref{eq:euclidean-comparison} and \eqref{eq:increment} work together for two insertions. We then give the proof for general \(m\). The essential step is to approximate the two ends of an ordered product by the same linear combinations of Euclidean samples on both lattices. All times in this section are in physical units.

At fixed mesh \(r\) the product \(Q=A_{1,r}(t_1)\cdots A_{m,r}(t_m)\) is a contraction. By Proposition~\ref{prop:fixed}, \(e^{-\beta H_r}\) is trace class on the physical space. Thus \(e^{-\beta H_r}Q\) is trace class as well. Both diagonal sums in \eqref{eq:CT} converge absolutely in any orthonormal bases, with the same positive denominator \(Z_r\) as at equal time.

\subsection{Two insertions and the boundary of the thermal strip}\label{sec:two-point}

At one mesh \(r\) write \(A,B\) for two loop multipliers. In a physical energy basis let \(p_j=e^{-\beta E_j}/Z_r\), \(A_{jk}=\langle\phi_j,A\phi_k\rangle\) and \(\lambda_{kj}=E_k-E_j\). For \(0\le\Re z\le\beta\) set
\begin{equation}\label{eq:thermal-strip}
 \begin{aligned}
 F_{AB,r}(z)
 &= Z_r^{-1}\Tr\!\left(e^{-(\beta-z)H_r}A e^{-zH_r}B\right)\\
 &=\sum_{j,k}p_j e^{-z\lambda_{kj}} A_{jk}B_{kj}.
 \end{aligned}
\end{equation}
At least one of the two heat times has positive real part, so splitting that factor and expanding in the energy basis gives the trace even on the boundary. At \(\Re z=0\) Cauchy--Schwarz and contractivity bound the sum of the absolute values by one. At \(\Re z=\beta\) interchange \(j,k\). Convexity of the real exponential gives the same bound between them, and the sum of the two endpoint majorants gives uniform absolute convergence. Thus \(F_{AB,r}\) is continuous on the closed strip, analytic in its interior and bounded by one. Its grid values are \eqref{eq:euclidean-product}, and \(F_{AB,r}(i(t_1-t_2))=\mathcal C_r(t_1,t_2)\).

\paragraph{Controlling energy transfers.}\label{sec:energy-transfers}
Suppress the mesh in \(F\). Pair the two signs of each energy transfer in \(D_A(u)=F_{AA}(0)-F_{AA}(u)\). Equal energies cancel. Since \(p_k=p_j e^{-\beta\lambda_{kj}}\),
\begin{equation}\label{eq:spectral-deficit}
 D_A(u)=\sum_{E_k>E_j} p_j |A_{jk}|^2
 (1-e^{-u\lambda_{kj}})(1-e^{-(\beta-u)\lambda_{kj}}).
\end{equation}
Each summand is nonnegative on \([0,\beta]\) and increasing up to \(\beta/2\). For a short positive grid time \(u\), stationarity and \eqref{eq:euclidean-product} give
\[
 D_A(u)=\tfrac12\E_r |f(U_u)-f(U_0)|^2
       \le \E_r |f(U_u)-f(U_0)|\le\omega(u),\qquad A=M_f .
\]
For \(0\le u\le\beta/2\) and \(0\le\Re z\le\beta-u\) we claim
\begin{equation}\label{eq:strip-displacement}
 |F_{AB}(z+u)-F_{AB}(z)|\le 2\sqrt{D_A(u)} .
\end{equation}
Indeed, for \(\lambda_{kj}>0\) the two terms in the paired difference each cost at most
\(p_j|A_{jk}B_{kj}|(1-e^{-u\lambda_{kj}})\).
For the reverse transition this follows by writing its exponential with \(\beta-z-u\) in place of \(z\) and using self-adjointness. Apply Cauchy--Schwarz, using \(\sum_{j,k}p_j|B_{kj}|^2\le1\) and \(1-e^{-u\lambda}\le1-e^{-(\beta-u)\lambda}\) for \(\lambda>0\).

\paragraph{From a grid to an interior line.}\label{sec:strip-rectangle}
Here is the scalar estimate we will also use for longer products. Suppose \(f\) is analytic and bounded by \(M>0\) on \(0<\Re z<2D\), and \(0<u\le D\). If \(|f|\le M e^{-\xi}\) on the real interval \([u/2,u/2+D]\), \(\xi\ge0\), then for \(|t|\le T\),
\begin{equation}\label{eq:rectangle}
 |f(u+it)|\le M e^{-g u \xi},\qquad
 g=\frac{\sinh(\pi/D)}{D\sinh(\pi(T+1)/D)}>0 .
\end{equation}
Take a rectangle with this interval as base and height \(T+1\). On it the harmonic function
\[
 p(v,w)=\sin\!\left(\frac{\pi(v-u/2)}D\right)
    \frac{\sinh(\pi(T+1-w)/D)}{\sinh(\pi(T+1)/D)}
\]
vanishes on the sides and top and lies in \([0,1]\) on the base. The maximum principle gives \(\log(|f(v+iw)|/M)\le-\xi p(v,w)\). At \(v=u\), \(\sin(\pi u/(2D))\ge u/D\). Reflect the rectangle for negative \(t\). This proves \eqref{eq:rectangle}.

It suffices to know \(|f|\le M e^{-2\xi}\) at the interior real grid points when \(\xi\ge1\) and \(16\Delta\le u e^{-\xi}\). For each base point \(v\), its disk of radius \(u/4\) is inside the strip. Schwarz's lemma applied to \(f-f(v)\) bounds the difference to the grid point immediately below \(v\) by \(8M\Delta/u\). Adding \(M e^{-2\xi}\) gives at most \(M e^{-\xi}\).

\paragraph{A two-point comparison.}\label{sec:two-point-bound}
For the difference on the two lattices take \(D=\beta/2\), \(T=2H\), \(M=2\) and \(\xi=c_m x^\kappa/4\), where \(x=\log(L/a)\). Round \(x^{-\kappa/4}\) up to a multiple \(u\) of \(\Delta\). Since \(\Delta\le e^{-x/128}\), the grid condition holds eventually and \(u\asymp x^{-\kappa/4}\). The bound \eqref{eq:euclidean-comparison} is eventually at most \(M e^{-2\xi}\). Apply \eqref{eq:rectangle}, then remove \(u\) by \eqref{eq:strip-displacement} on each lattice. This yields
\begin{equation}\label{eq:two-point-rate}
 \sup_{|t|\le 2H}|F_{AB,a}(it)-F_{AB,h}(it)|
 \le 4\sqrt{\omega(u)}+2e^{-g u \xi}
 \le C_H e^{-c_H(\log x)^\kappa}.
\end{equation}
The loss of one logarithm comes from the short-time modulus at \(u\). The estimate controls the imaginary as well as the real part of the correlation.

\subsection{The two ends of an ordered product}\label{sec:ordered-ends}

For a longer product an estimate on \(A\) acting on the thermal state need not control \(A\) acting after other operators. We will control a whole sequence of insertions at each end. The part in the middle will enter only by its operator norm.

\paragraph{Signed gaps.}\label{sec:signed-gaps}
Work on the Hilbert space of Hilbert--Schmidt operators on the physical space, with \(\langle X,Y\rangle=\Tr(X^*Y)\). Equivalently these are square-summable columns in the energy basis. Write \(\Omega=Z_r^{-1/2}e^{-\beta H_r/2}\), a unit vector, and let \(A_j=A_{j,r}\) act by left multiplication. On matrix units \(|\phi_j\rangle\langle\phi_k|\) let \(\mathcal L\) have eigenvalue \(E_j-E_k\). Thus
\[
 \mathsf U(t)X=e^{-it\mathcal L}X=e^{-itH_r}X e^{itH_r},
 \qquad \mathsf U(t)\Omega=\Omega .
\]
Moving the outer unitaries onto \(\Omega\) in \eqref{eq:CT} and combining successive ones gives, for \(m\ge1\),
\begin{equation}\label{eq:ordered-gaps}
 \mathcal C_r(\mathbf t)
 =\langle\Omega,A_1\mathsf U(d_1)A_2\cdots
             \mathsf U(d_{m-1}) A_m\Omega\rangle,\qquad d_j=t_j-t_{j+1}.
\end{equation}
In particular, for three loops the expression is
\(\langle\mathsf U(-d_1)A_1\Omega,A_2\mathsf U(d_2)A_3\Omega\rangle\).
The two vectors can be approximated together, leaving \(A_2\) in place. Both signs of every gap are allowed.

\paragraph{Domains and reflected products.}\label{sec:reflected-products}
Fix \(m\ge2\). Choose \(D>0\) so that \(4mD<\beta\) and \(2D\) is a grid time on every sufficiently fine common grid. For instance, use one step at a sufficiently large fixed level for \(2D\). Every finer time subdivision contains that step. For \(1\le k\le m\) consider
\[
 v=B_1e^{-s'_1\mathcal L}B_2\cdots e^{-s'_{k-1}\mathcal L} B_k\Omega,
 \qquad \sigma=\sum_{j<k}s'_j ,
\]
where each \(B_j\) is a loop multiplier and each \(s'_j\) is a common grid time in \([0,2D]\). These Euclidean evolutions can be unbounded, since energy differences have both signs. To check their domains put \(X=B_1 e^{-s'_1 H_r} B_2\cdots e^{-s'_{k-1} H_r} B_k\). For \(0\le y\le 2D\),
\begin{equation}\label{eq:word-domain}
 e^{-y\mathcal L}v
 =Z_r^{-1/2} e^{-y H_r} X e^{-(\beta/2-\sigma-y)H_r}.
\end{equation}
Indeed the rightmost heat time is strictly positive, so its columns have summable squared norms. All preceding factors are contractions. Multiplying a matrix entry by \(e^{-y(E_j-E_k)}\) gives exactly the indicated action on its row and column. The same argument starting at the right applies at every intermediate step.

The scalar \(g_v(y)=\langle v,e^{-y\mathcal L}v\rangle\) is therefore
\begin{equation}\label{eq:word-reflection}
 g_v(y)=Z_r^{-1}\Tr\!\left(e^{-(\beta-2\sigma-y)H_r}
                   X^*e^{-yH_r}X\right).
\end{equation}
At a grid time the two lists of multipliers in \eqref{eq:euclidean-product} are \(B_k,\ldots,B_1\) followed by \(B_1,\ldots,B_k\), with the first gaps reversed and central gap \(y\). More generally the inner product of any two such Euclidean vectors, each possibly preceded by one more heat evolution of duration at most \(2D\), reads one list backwards from the origin and the other forwards. The sum of the two durations is at most \(4mD<\beta\). This follows by multiplying the two expressions in \eqref{eq:word-domain} and combining the two outer heat factors in the trace. In particular, taking both vectors equal gives
\[
 \|e^{-y\mathcal L}v\|\le1\qquad (0\le y\le 2D,\ y\text{ on the grid})
\]
since every factor has modulus at most one under the Euclidean probability law.

\paragraph{Moving one half of the product.}\label{sec:word-increment}
Increasing the central gap in \eqref{eq:word-reflection} from zero to \(u\) shifts just the second list by \(u\) under the same law. Telescope those \(k\) bounded factors and apply Proposition~\ref{prop:increments} at their respective starting slices. Thus \(|g_v(u)-g_v(0)|\le k\omega(u)\). For \(0<u\le D\) on the grid with \(2u\le u_0\), self-adjointness gives
\begin{equation}\label{eq:word-displacement}
 \|v-e^{-u\mathcal L}v\|^2
 =g_v(0)-2g_v(u)+g_v(2u)
 \le 2k\omega(u)+k\omega(2u).
\end{equation}
Unitarity gives the same error on replacing \(\mathsf U(t)v\) by \(e^{-(u+it)\mathcal L}v\) for any real \(t\). This argument uses up to \(2m\) factors on one lattice. We will compare at most \(m\) factors between lattices.

Finally, \(v\) and \(e^{-2D\mathcal L}v\) both have norm at most one. On \(0<\Re z<2D\), each entry of \(e^{-z\mathcal L}v\) is bounded in absolute value by the sum of the absolute values of the corresponding entries at \(0\) and \(2D\). Hence \(\|e^{-z\mathcal L}v\|\le2\). Pairing with any fixed vector gives a holomorphic function by the summable majorant obtained from Cauchy--Schwarz.

\subsection{A common approximation by Euclidean samples}\label{sec:common-samples}

We need coefficients chosen before either Hilbert space or end vector. Otherwise a comparison of the scalar grid values would not suffice. The next lemma constructs such coefficients by first considering all bounded analytic functions in a strip.

\begin{lemma}[Common Euclidean samples]\label{lem:common-samples}
For all sufficiently large integers \(N\) with \(N\Delta\le\min(D/6,1)\), there are \(N\) common grid times \(y_j\in[D/3,2D/3]\) separated by at least \(D/(6N)\). For each \(|t|\le 2H\) there are complex coefficients \(c_j(t)\) such that
\begin{equation}\label{eq:endpoint-samples}
 \begin{aligned}
 \sum_{j=1}^N |c_j(t)|&\le e^{41N},\\
 \left\|\mathsf U(t)v-\sum_{j=1}^N c_j(t)e^{-y_j\mathcal L}v\right\|
    &\le C e^{-c(\log N)^\kappa}=:\eta_N .
 \end{aligned}
\end{equation}
The same nodes and coefficients work for every end vector of \secref{sec:ordered-ends} on both lattices, uniformly in its previous Euclidean gaps.
\end{lemma}

\begin{proof}
Put \(\rho=D/32\) and round \(D/3+jD/(3N)\), \(1\le j\le N\), down to the grid. The rounding error is less than \(\Delta\). The nodes are in the stated interval and satisfy \(|y_i-y_j|\ge |i-j|D/(6N)\).

\paragraph{Small values at the nodes.}\label{sec:sample-disk}
Let \(f\) be analytic and bounded by \(M\) on \(0<\Re z<2D\). First assume \(|f(y_j)|\le M e^{-38N}\) for every \(j\). We claim that
\[
 |f(z)|\le 3M(7/8)^N \qquad (|z-16\rho|\le\rho).
\]
All nodes are within \(6\rho\) of the center. On the disk of radius \(15\rho\) the \(i\)-th Lagrange cardinal polynomial satisfies
\[
 \left|\prod_{j\ne i}\frac{z-y_j}{y_i-y_j}\right|
 \le\prod_{j\ne i}\frac{18N}{|i-j|}
 \le\left(\frac{(18N)^N}{N!}\right)^2\le e^{36N}.
\]
For the second inequality complete the two products on opposite sides of \(i\) up to \(N\), then use the exponential series. Thus the interpolating polynomial has modulus at most \(N M e^{-2N}\le M e^{-N}\). Subtract it from \(f\) and divide out all \(N\) zeros. On the outer circle each divisor has modulus at least \(8\rho\), while on the inner disk each has modulus at most \(7\rho\). The maximum principle bounds the remainder there by \(2M(7/8)^N\). Adding back the interpolant proves the claim.

\paragraph{Reaching a point near the boundary.}\label{sec:sample-propagation}
For \(|t|\le2H\) set \(z_0=16\rho+it\). On the disk \(|z-z_0|\le\rho/2\) we have
\[
 |f(z)|\le 3M e^{-\alpha N}
\]
with \(\alpha>0\) fixed by \(D,H\). Indeed, for each such \(z\) take the real interval of length \(\rho\) centered at \(\Re z\). It lies in the small disk just treated. Translate \eqref{eq:rectangle} horizontally and use width parameter \(\rho\), evaluation abscissa \(\rho\) in the translated coordinates, height parameter \(2H+\rho\) and \(\xi=N\log(8/7)\). The translated strip lies inside the original strip.

For \(0<u\le\rho\), put \(R=16\rho-u/2\) and \(l=\lfloor\alpha N/32\rfloor\). The closed disk of radius \(R\) about \(z_0\) is interior to the strip. On the annulus of radii \(\rho/2,R\) apply the maximum principle to \(f(z)(R/(z-z_0))^l\). On the inner circle the extra factor costs at most \(32^l\le e^{\alpha N}\). Since \(l\ge\alpha N/64\) for large \(N\), at distance \(16\rho-u\) we obtain
\begin{equation}\label{eq:sample-smallness}
 |f(u+it)|\le 3M\left(\frac{16\rho-u}{16\rho-u/2}\right)^l
       \le 3M e^{-c_*Nu}
\end{equation}
with \(c_*>0\) independent of \(N,\Delta,u,t\).

\paragraph{Choosing the coefficients.}\label{sec:sample-extension}
Write \(A=e^{38N}\), \(\varepsilon=3e^{-c_*Nu}\), and let \(S_D\) denote the open strip. On the graph
\[
 \big\{\big(f,(A f(y_j))_{j=1}^N\big): f\text{ bounded and analytic on }S_D\big\}
 \ \subset\ C_b(S_D)\times\mathbb C^N
\]
use the maximum of the two supremum norms. Evaluation at \(u+it\) has norm at most \(\varepsilon\) on this graph. Indeed for a graph element of norm \(M\), the sample bounds assumed above are automatic. Extend the functional to the product space by complex Hahn--Banach with the same norm bound. If the extension is \(\Lambda\), put \(c_j(t)=\Lambda(0,A e_j)\), with \(e_j\) the coordinate vectors. By linearity, for every bounded analytic \(f\),
\[
 \left|f(u+it)-\sum_j c_j(t) f(y_j)\right|
   =|\Lambda(f,0)|\le\varepsilon\|f\|_\infty,\qquad
 \sum_j |c_j(t)|\le N\varepsilon A\le e^{41N}.
\]
The smallness assumption at the nodes has disappeared.

\paragraph{Returning to vectors.}\label{sec:sample-vectors}
Take \(f(z)=\langle w,e^{-z\mathcal L}v\rangle\), bounded by \(2\|w\|\). Testing with the vector error itself gives
\[
 \left\|e^{-(u+it)\mathcal L}v-\sum_j c_j(t)e^{-y_j\mathcal L}v\right\|
 \le 6e^{-c_*Nu}.
\]
Round \(N^{-1/2}\) up to a grid time \(u\) before choosing the coefficients. Since \(N\Delta\le1\), we have \(N^{-1/2}\le u\le2N^{-1/2}\), so \(u\le\rho\) and \(2u\le u_0\) eventually. The last bound decays at least as fast as \(6e^{-c_*\sqrt N}\). Also \(\log(\beta/(2u))\ge(\log N)/4\) eventually. Removing \(u\) by \eqref{eq:word-displacement} proves \eqref{eq:endpoint-samples}.
\end{proof}

\subsection{Replacing two outer insertions at a time}\label{sec:paired-comparison}

At each stage consider an inner product with a Euclidean list at each end and an ordered product of real-time factors in the middle. The total number of loop insertions is still \(m\). Initially both lists are empty and their vectors are \(\Omega\). When the middle contains at least two insertions, move its first loop and the adjacent unitary to the left and let its last loop and adjacent unitary act on the right. The scalar takes the form
\[
 \left\langle \mathsf U(-d_L)v_L,\,Y\mathsf U(d_R)v_R\right\rangle,
 \qquad \|Y\|\le1,\qquad |d_L|,|d_R|\le2H ,
\]
where \(v_L,v_R\) have the form used in Lemma~\ref{lem:common-samples}. The left list is read in reverse order because the inner product is conjugate linear in its first variable. When two insertions remain, split their single gap \(t_j-t_{j+1}\) at time zero, taking \(d_L=t_j\), \(d_R=-t_{j+1}\) and \(Y=1\).

Apply \eqref{eq:endpoint-samples} at both ends with \(N\) nodes. Before expanding either sum, the error at one mesh is at most
\(\eta_N+(1+\eta_N)\eta_N\), since the original vectors have norm at most one. Now expand. The coefficient of the pair \(i,j\) is \(\overline{c_i(-d_L)}c_j(d_R)\). Its absolute sum over both indices is at most \(e^{82N}\). In every term, the two outer loops have joined the Euclidean lists with gaps in \([D/3,2D/3]\). The order of the remaining factors is unchanged.

After \(q=\lfloor m/2\rfloor\) rounds the middle is empty or contains one loop. In the latter case put that loop at the origin, keeping the sampled gaps on both sides. For example, with three loops each resulting term before weighting is
\[
 \langle e^{-y_i\mathcal L}A_1\Omega,\, A_2 e^{-y_j\mathcal L}A_3\Omega\rangle
 = \E_r\!\left[f_{1,r}(U_{-y_i}) f_{2,r}(U_0) f_{3,r}(U_{y_j})\right].
\]
In either case \secref{sec:reflected-products} gives a Euclidean expectation with exactly \(m\) insertions. Thus \eqref{eq:euclidean-comparison} bounds the difference between lattices for each final term. With degrees \(N_1,\ldots,N_q\) from the outside in, and all \(\eta_{N_j}\le1\), we obtain
\begin{equation}\label{eq:sample-total}
 |\mathcal C_a(\mathbf t)-\mathcal C_h(\mathbf t)|
 \le 6\sum_{j=1}^q \exp\!\left(82\sum_{i<j} N_i\right)\eta_{N_j}
       +\exp\!\left(82\sum_{i=1}^q N_i\right)\epsilon_a .
\end{equation}
The factor six covers both lattices. Each new approximation error is multiplied only by the coefficient sums of earlier rounds. Expanding the two ends separately before estimating the error would lose this property.

\paragraph{Choosing the degrees from the inside out.}\label{sec:sample-degrees}
For \(q\ge1\), choose
\[
 N_q=\lfloor x^{\kappa/2}\rfloor,\qquad
 N_{j-1}=\lfloor(\log N_j)^{\kappa/2}\rfloor\quad (j=q,\ldots,2).
\]
For fixed \(q\), every degree tends to infinity. Eventually the largest is \(N_q\), so \(N_j\Delta\le\min(D/6,1)\) by exponential decay of the grid spacing. The amplification of \(\epsilon_a\) is harmless since \(\sum_i N_i\le q x^{\kappa/2}=o(x^\kappa)\). For \(j\ge2\) we have
\[
  \sum_{i<j}N_i\le q(\log N_j)^{\kappa/2}=o((\log N_j)^\kappa).
\]
Thus the right side of \eqref{eq:sample-total} is bounded by \(C\exp[-c(\log N_1)^\kappa]\). Since \(\log\lfloor y^{\kappa/2}\rfloor=(\kappa/2)\log y+o(1)\) as \(y\to\infty\), iteration gives \(\log N_1\asymp\log^{\circ q}x\). Recalling \(x=\log(L/a)\) proves the comparison with every finer mesh in \eqref{eq:RT}. For \(q=0\) the equal-time bound suffices.

\paragraph{A direct scalar alternative.}\label{sec:scalar-alternative}
One can also perform the induction without coefficients. Suppose the comparison for a shorter middle product, uniformly in its two Euclidean lists, is \(C e^{-c X^\kappa}\). On each lattice consider
\[
  (z,w)\longmapsto
  \langle e^{-\bar z\mathcal L}v_L,\,Y e^{-w\mathcal L}v_R\rangle .
\]
The difference is separately analytic and bounded by eight on the product of strips. At two interior real grid arguments the shorter comparison applies. Take \(\xi=c X^\kappa/4\) and round \(X^{-\kappa/4}\) up to a grid time \(u\). As in \secref{sec:two-point-bound}, apply the grid version of \eqref{eq:rectangle} to the first variable for each grid value of the second. Keep the first variable at \(u+id_L\), inside the strip. Apply the same estimate to the second variable with \(\xi'=gu\xi/2\), which eventually satisfies \(1\le \xi'\le \xi\). The difference at \(u+id_L,u+id_R\) is at most \(8e^{-g^2u^2 \xi/2}\). Remove both regulators by \eqref{eq:word-displacement}. Since \(u^2 \xi\asymp X^{\kappa/2}\), the new comparison is \(C'e^{-c'(\log X)^\kappa}\). Starting from \eqref{eq:euclidean-comparison} with \(X=x\), each of the \(q\) steps replaces \(X\) by \(\log X\). The original grid remains sufficiently fine since \(X\le x\) at every step for large \(x\).

\subsection{One limit for all real times}\label{sec:real-limit}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:real-time}]
The empty product gives the constant one. For \(m\ge1\), at fixed mesh the unitaries are strongly continuous by dominated convergence in the energy basis. Since they have norm one, successive application in \eqref{eq:ordered-gaps} gives joint continuity in the times and \(|\mathcal C_r|\le1\). The comparison just proved makes the sequence Cauchy at each tuple. Define \(\mathcal C_\infty\) by this pointwise limit, independently of any horizon. It is bounded by one.

Fix \(H\) and \(n\ge n_0\). For each tuple in the box let \(n'\to\infty\) in the comparison, whose right side is independent of \(n'\) and the tuple. Taking the supremum gives the second bound in \eqref{eq:RT} with exactly the same constants. No summation of the iterated-logarithmic errors is required. The convergence is uniform on each box, so the limit is continuous everywhere. Stationarity and the diagonal identification now follow by passage to the limit in the finite-lattice identities of \secref{spatial-convergence}.
\end{proof}

\begingroup
\small
\phantomsection
\section*{Verification and context}\label{context-and-priority-checks}
\markboth{Notes}{Notes}
\addcontentsline{toc}{section}{Verification and context}

\paragraph{Related work.}\label{sec:context}
We use the Hamiltonian of \cite{KS} and Wilson flow \cite{Luscher}. The separation of the first nonlinear correction from the linear heat flow has a parallel in \cite{CCHS}. The Euclidean construction in \cite{AL}, described by Hexagon as primarily AI-generated, uses an odd refinement factor and three-dimensional flow. Our proof uses exact temporal kernels, dyadic refinements and flow on a spatial slice. It uses no continuum theorem from \cite{AL}.

For analytic continuation, Grabovsky and Hovsepyan~\cite{GH} give sharp error bounds for Hardy functions from data on a curve. Lawrence~\cite{Lawrence} uses spectral positivity to bound smeared real-time observables from Euclidean data. Here the grid comparison and the increment estimate in \secref{sec:euclidean-times} give control at individual real times, uniformly on bounded intervals.

\paragraph{Verification.}\label{where-to-check-the-argument}
In Lean 4.37.1, \texttt{KS.Paper.theorem\_P} gives the trace sums in \eqref{eq:correlation} and both bounds of Theorem~\ref{thm:main}. The ordered trace in \eqref{eq:CT} is expanded in \texttt{KS.RealTime.timeTrace\_formula}. Theorem~\ref{thm:real-time} is \texttt{KS.RealTime.theorem\_real\_time}. Its proof derives the Euclidean estimates from the physical data and uses Lemma~\ref{lem:common-samples}. The separate results \texttt{direct\_refinement} and \texttt{twoPoint\_bound} in the same namespace verify the direct scalar argument and the two-point argument, respectively. The sources include a statement index, audits of the physical definitions and reports on kernel checks. Proofs for product densities, Gaussian integration by parts and the pairing recursion adapt \cite{YM}, with attribution and licenses in the distribution.

\phantomsection

\endgroup
\end{document}